\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[letterpaper,textwidth=6.15in,textheight=8.72in,centering]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Practical shifted primes under the Elliott-Halberstam conjecture},
  pdfauthor={Wren Aquila},pdfsubject={Practical numbers, shifted primes, Elliott-Halberstam conjecture, asymptotic sieve, Liouville function}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\newcommand{\B}{\mathcal B}
\newcommand{\eu}{\mathrm e}
\newcommand{\Sing}{\mathfrak S}
\newcommand{\cE}{\mathcal E}
\newcommand{\cP}{\mathcal P}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cS}{\mathcal S}
\newcommand{\cM}{\mathcal M}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cU}{\mathcal U}
\newcommand{\cT}{\mathcal T}
\newcommand{\cX}{\mathcal X}
\newcommand{\cG}{\mathcal G}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cA}{\mathcal A}
\newcommand{\cL}{\mathcal L}
\newcommand{\fA}{\mathfrak A}
\newcommand{\bA}{\mathbb A}
\newcommand{\bk}{\mathbf k}
\newcommand{\bj}{\mathbf j}
\newcommand{\tL}{\widetilde\Lambda}
\newcommand{\tf}{\widetilde f}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\li}{li}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Rem}{Rem}
\renewcommand{\Re}{\operatorname{Re}}

\title{Practical shifted primes under the\\Elliott--Halberstam conjecture}
\author{Wren Aquila}
\date{17 December 2026}

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
Let \(h\) be a fixed odd integer and let \(S_h(x)\) be the number of primes
\(p\le x\) for which \(p-h\) is a practical number. We prove that the
Elliott--Halberstam conjecture implies
\[
 S_h(x)\sim\frac{C_hx}{(\log x)^2}\qquad(x\to\infty),
\]
where \(C_h\) is the constant of an earlier paper, in which this asymptotic
formula was stated as a conjecture and the upper limit of
\(S_h(x)(\log x)^2/x\) was shown to be at most \(2C_h\) on the same
hypothesis. No rate of convergence is obtained. The proof has two parts.
The first, which is conditional on the conjecture, is a transfer theorem
in the manner of Bombieri's asymptotic sieve, for a family of
sequences. Let \(0<\varepsilon\le1/100\), let \(\sigma\) be the sum of
divisors function, and let \(s\le x^{\sqrt\varepsilon}\) be a practical
number coprime to \(h\) and composed of primes up to \(x^{\varepsilon}\)
with \(\sigma(s)+1\ge x^{\varepsilon}\). Consider the
primes \(p\) for which \(p-h\) lies in an interval \((x2^{-j-1},x2^{-j}]\)
with \(2^{j+1}\le x^{\sqrt\varepsilon}\) and is a practical number whose
part
composed of primes up to \(x^{\varepsilon}\) is \(s\). For every fixed
\(\varpi>0\), their number differs from its prediction by at most
\(1+\varpi\) times the modulus of a signed sum, namely the sum of the
prediction against the Liouville function over the same practical numbers,
plus \(\varpi\) times a normalisation supplied by the sieve, plus
remainders which are small on average over \(s\) and \(j\). The second
part is unconditional.
Let \(w\ge2\). For a practical number \(s\) composed of primes up to
\(w\), let
\(D_{s,w}(X)\) be the sum of the Liouville function over the integers up to
\(X\) which are free of prime factors up to \(w\) and complete \(s\) to a
practical number. If \(s=1\) or \(\sigma(s)+1<w\), the only such integer
is \(1\). For \(s\ge2\) and \(\sigma(s)+1\ge w\) we prove a formula for
\(D_{s,w}(X)\) with one oscillating
term and with absolute constants. It gives
\(|D_{s,w}(X)|\ll(X/\log\sigma(s))\,(\log\sigma(s)/\log(\sigma(s)X))^{1.99646\ldots}\)
for \(X\ge\sigma(s)\ge w-1\), uniformly in \(s\) and \(w\). For
\(2\le w\le x\), the sum of \(|D_{s,w}(x/s)|\) over all practical numbers
\(s\le x\) composed of primes up to \(w\) is at
most a constant times \((\log w/\log x)^{0.99646\ldots}\) times the number of
practical numbers up to \(x\). The exponent \(0.99646\ldots\) is
\(-1-\Re\rho_1\) for the zero \(\rho_1\) of the entire function which
governs the Liouville function on the practical numbers.
\end{abstract}
\begin{center}\small
\textit{2020 Mathematics Subject Classification.} Primary 11N25.
Secondary 11N35, 11N36, 11N37, 11N13.
\end{center}

\section{Introduction and results}\label{sec:intro}

\subsection{Practical shifted primes}
A positive integer \(n\) is \emph{practical} if every integer from \(1\)
to \(n\) is a sum of distinct positive divisors of \(n\). Write \(\B\) for
the set of practical numbers, which contains \(1\), and \(B(x)\) for the
number of them up to \(x\). Let \(\sigma(n)\) be the sum of the positive
divisors of \(n\) and put \(\theta(n)=\sigma(n)+1\). By the criterion of
Stewart and Sierpi\'nski \cite{Stewart,Sierpinski}, an integer
\(n=p_1^{a_1}\cdots p_k^{a_k}\) with primes \(p_1<\cdots<p_k\) is practical
precisely when
\begin{equation}\label{eq:criterion}
 p_j\le\theta\bigl(p_1^{a_1}\cdots p_{j-1}^{a_{j-1}}\bigr)
 \qquad(1\le j\le k).
\end{equation}
The empty product is \(1\). Every practical number greater than \(1\) is
even. For a fixed odd integer \(h\) put
\[
 S_h(x)=\#\{p\le x:\ p\text{ prime},\ p-h\in\B\}.
\]
Guo and Weingartner \cite[p.~2]{GW} expected \(S_1(x)\) to be asymptotic to
\(Cx/(\log x)^2\) for some positive constant \(C\). Pomerance and
Weingartner \cite[Theorem 1 and Corollary 1]{PW} proved the upper bound
\(S_h(x)\ll_hx/(\log x)^2\), together with a lower bound in which the
exponent \(2\) is replaced by \(3.1648\). Weingartner
\cite[Corollary 4]{W22} improved this exponent to \(3.01712\), and the
lower bound \(S_h(x)\gg_hx/(\log x)^2\) is proved in the preprint
\cite[Theorem 1]{Aq}. The paper
\cite{AqI}, to which the present paper is a sequel, determined the constant
which the independence heuristic predicts. Let
\(C_2=\prod_{p>2}p(p-2)/(p-1)^2\) be the twin prime constant, and for an
odd integer \(h\) and a positive integer \(n\) put
\begin{equation}\label{eq:sing}
 \Sing_h(n)=
 \begin{cases}
 2C_2\displaystyle\prod_{p>2,\ p\mid nh}\frac{p-1}{p-2}
   & \text{if \(n\) is even and }\gcd(n,h)=1,\\[2pt]
 0 & \text{otherwise.}
 \end{cases}
\end{equation}
For even \(n\) this is the weight of \cite[(1.4)]{AqI}. By
\cite[Theorem 2]{AqI} the limit
\begin{equation}\label{eq:Ch}
 C_h=\lim_{y\to\infty}\frac{\log y}{y}
 \sum_{b\in\B,\ 2\le b\le y}\Sing_h(b)
\end{equation}
exists and is positive, and it is given there as an absolutely convergent
series in the constant \(c_0\) of the asymptotic formula
\(B(x)\sim c_0x/\log x\) proved by Weingartner \cite{W15,W20} and in the
relative
densities of the practical numbers divisible by a given integer, which
exist by a theorem of Weingartner
\cite[Corollary 3 and the display preceding it]{WSW}. In
\cite[Conjecture 1.4]{AqI} it was
conjectured that \(S_h(x)\sim C_hx/(\log x)^2\) for every fixed odd \(h\).
The purpose of this paper is to prove this under the Elliott--Halberstam
conjecture.

Let \(\pi(x,k,c)\) be the number of primes \(p\le x\) with
\(p\equiv c\pmod k\), and \(\li(x)=\int_2^x\dd t/\log t\). We use the
Elliott--Halberstam conjecture in the following form.

\medskip\noindent\textbf{Hypothesis EH.} \emph{For every \(\vartheta\) with
\(0<\vartheta<1\) and every \(A>0\) we have, for \(x\ge2\),}
\begin{equation}\label{eq:EH}
 \sum_{k\le x^{\vartheta}}\ \max_{2\le y\le x}\ \max_{\gcd(c,k)=1}
 \Bigl|\pi(y,k,c)-\frac{\li(y)}{\varphi(k)}\Bigr|
 \ll_{\vartheta,A}\frac{x}{(\log x)^{A}} .
\end{equation}

\medskip
This is the conjecture as stated in \cite[Remark 18.10]{Kouk}, namely the
estimate \cite[(18.11)]{Kouk} of the Bombieri--Vinogradov theorem for all
moduli up to \(x^{1-\eta}\), for every fixed \(\eta>0\). The
maximum over the endpoint \(y\) is part of that estimate, and we use it,
because we count primes in intervals. Nothing is assumed at
\(\vartheta=1\), where the corresponding statement is false
\cite[Remark 8.5]{AqI}.

\begin{theorem}\label{thm:main}
Assume Hypothesis EH. Then for every fixed odd integer \(h\), as
\(x\to\infty\),
\[
 S_h(x)\sim\frac{C_hx}{(\log x)^2},
\]
where \(C_h\) is the constant \eqref{eq:Ch}.
\end{theorem}

The proof gives no rate of convergence, for reasons explained after
Theorem~\ref{thm:transfer}. It uses \eqref{eq:EH} only for the residue
class \(c\equiv h\pmod k\), for the moduli \(k\) coprime to \(h\)
(Lemma~\ref{lem:EH}). Hypothesis EH implies the hypothesis
\(\mathsf H(\vartheta)\) of \cite[(1.7)]{AqI} for every \(\vartheta<1\), so
by \cite[Theorem 3]{AqI} it implies that the upper limit of
\(S_h(x)(\log x)^2/x\) is at most \(2C_h\). Theorem~\ref{thm:main} replaces
this bound by the asymptotic formula. Unconditionally the same theorem of
\cite{AqI} shows that this upper limit is at most \(4C_h\), and the method
of the present
paper does not give the asymptotic formula at any fixed level
\(\vartheta<1\) (Remark~\ref{rem:level}). Pomerance and Weingartner mention the
Elliott--Halberstam conjecture in connection with a different problem,
lower bounds for the number of \(k\)-tuples of practical numbers
\cite[\S1]{PW}.

For comparison, the corresponding statement for smooth shifted primes is a
known consequence of the Elliott--Halberstam conjecture. Granville
\cite[\S5.3]{Granville} remarks that the expected asymptotic formula
\(\pi(x)\rho(u)\), with Dickman's function \(\rho\), for the number of
primes \(p\le x\) such that \(p-1\) has no prime factor greater than
\(x^{1/u}\) follows for all \(u\ge1\) from a weak form of the conjecture.
A proof for a fixed nonzero shift and fixed \(u\ge1\) is given by Wang
\cite[Lemme 4.1]{Wang}. The indicator function of the integers up to
\(x\) without prime factors greater than \(x^{1/u}\) is, by inclusion and
exclusion, a combination of divisibility conditions by integers composed
of large primes. Practicality is a chain of conditions which involve all
the prime factors, and our proof takes a different route.

\subsection{The transfer theorem}
Let \(h\) be a fixed odd integer. For integers \(n\ge1\) define
\begin{equation}\label{eq:aa}
 a(n)=\begin{cases}1&\text{if \(n+h\) is prime and }n+h\ge3,\\
 0&\text{otherwise,}\end{cases}\qquad
 a^{\circ}(n)=\begin{cases}\dfrac{\Sing_h(n)}{\log(n+h)}
 &\text{if }n+h\ge3,\\[4pt] 0&\text{otherwise.}\end{cases}
\end{equation}
We call \(a^\circ\) the \emph{model} of the sequence \(a\). With the
prediction
\begin{equation}\label{eq:Ph}
 P_h(x)=\sum_{\substack{n\in\B,\ n>1\\2\le n+h\le x}}
 \frac{\Sing_h(n)}{\log(n+h)}
\end{equation}
of \cite[(1.6)]{AqI} we have
\begin{equation}\label{eq:SP}
 \sum_{n\in\B,\ n\le x}a(n)=S_h(x+h)+O(1),\qquad
 \sum_{n\in\B,\ n\le x}a^\circ(n)=P_h(x+h).
\end{equation}
Indeed the first sum counts the primes \(p\) with \(3\le p\le x+h\) and
\(p-h\in\B\), and the prime \(2\) contributes at most \(1\) to
\(S_h(x+h)\). In the second sum \(a^\circ(1)=0\), and \(n+h\ge3\) for the
even \(n\) with \(n+h\ge2\). By \cite[Lemma 7.1]{AqI},
\(P_h(x)\sim C_hx/(\log x)^2\). So Theorem~\ref{thm:main} is the statement
that the sums of \(a\) and of \(a^\circ\) over the practical numbers up to
\(x\) are asymptotically equal.

Let \(0<\varepsilon\le1/100\) and put \(w=x^{\varepsilon}\). Every positive
integer factors uniquely as \(n=sm\), where all prime factors of \(s\) are
at most \(w\) and all prime factors of \(m\) exceed \(w\). We call \(s\)
the \emph{\(w\)-smooth part} of \(n\). The \(w\)-smooth part of a practical
number is practical (Lemma~\ref{lem:base}). The \emph{bases} are the
elements of
\begin{equation}\label{eq:bases}
 \cS=\cS(x,\varepsilon)=\bigl\{s\in\B:\ P^+(s)\le w,\ \gcd(s,h)=1,\
 s\le x^{\sqrt{\varepsilon}},\ \sigma(s)+1\ge w\bigr\}.
\end{equation}
If \(w\ge3\), every base is even, because \(\sigma(s)+1\ge w\) excludes
\(s=1\). The \emph{shells} are the
intervals
\[
 J_j=(x_{j+1},x_j],\qquad x_j=x2^{-j},\qquad
 0\le j<j_0:=\Bigl\lfloor\frac{\sqrt{\varepsilon}\,\log x}{\log2}\Bigr\rfloor .
\]
For \(s\in\cS\) and \(j<j_0\) let
\[
 I_{s,j}=\{m:\ sm\in J_j\}=(X/2,X],\qquad
 X=X_{s,j}=\frac{x_j}{s}\ge x^{1-2\sqrt{\varepsilon}},
\]
and for an integer \(m\ge1\) let
\[
 f_s(m)=\begin{cases}1&\text{if }P^-(m)>w\text{ and }sm\in\B,\\
 0&\text{otherwise.}\end{cases}
\]
So \(f_s\) is the indicator function of the integers which complete the
base \(s\) to a practical number with \(w\)-smooth part \(s\). Let
\(\lambda\) be the Liouville function. We define the signed model mass of
the completions of \(s\) in the shell \(J_j\), and the \emph{parity
functional},
\begin{equation}\label{eq:PF}
 \cD_{s,j}=\sum_{m\in I_{s,j}}a^\circ(sm)\,\lambda(m)\,f_s(m),\qquad
 \cD(x,\varepsilon)=\sum_{s\in\cS}\ \sum_{j<j_0}\bigl|\cD_{s,j}\bigr| .
\end{equation}
The parity functional is defined by the model alone and does not involve
primes in arithmetic progressions. Finally let
\begin{equation}\label{eq:Amb}
 \fA_{s,j}=m_s(I_{s,j})\,V_s(w),\qquad
 m_s(I)=\frac{1}{\varphi(s)}\int_{sI}\frac{\dd t}{\log(t+h)},\qquad
 V_s(w)=\prod_{p\mid s}\Bigl(1-\frac1p\Bigr)
 \prod_{\substack{p\le w\\p\nmid sh}}\frac{p-2}{p-1},
\end{equation}
where \(sI\) is the interval \(\{st:\ t\in I\}\). The number \(\fA_{s,j}\)
is the normalisation which the sieve attaches to the integers
\(m\in I_{s,j}\) free of prime factors up to \(w\). It is in general not
equal to
their model mass \(\sum a^\circ(sm)\), and only its definition is used in
the proofs.

\begin{theorem}[Transfer theorem]\label{thm:transfer}
Assume Hypothesis EH. Let \(h\) be an odd integer, \(0<\varepsilon\le1/100\)
and \(0<\varpi\le1\). There is a number \(x_0=x_0(h,\varepsilon,\varpi)\)
such that for every \(x\ge x_0\) there are numbers \(R_{s,j}\ge0\), for
\(s\in\cS\) and \(j<j_0\), with
\[
 \sum_{s\in\cS}\ \sum_{j<j_0}R_{s,j}\le\frac{x}{(\log x)^3}
\]
and
\begin{equation}\label{eq:transfer}
 \Bigl|\sum_{m\in I_{s,j}}\bigl(a(sm)-a^\circ(sm)\bigr)f_s(m)\Bigr|
 \le(1+\varpi)\,\bigl|\cD_{s,j}\bigr|+\varpi\,\fA_{s,j}+R_{s,j}
 \qquad(s\in\cS,\ j<j_0).
\end{equation}
Consequently, for \(x\ge x_0\),
\begin{equation}\label{eq:transfersum}
 \Bigl|\sum_{s\in\cS}\ \sum_{j<j_0}\ \sum_{m\in I_{s,j}}
 \bigl(a(sm)-a^\circ(sm)\bigr)f_s(m)\Bigr|
 \le(1+\varpi)\,\cD(x,\varepsilon)
 +K_h\,\frac{\varpi}{\varepsilon}\,\frac{x}{(\log x)^2}
 +\frac{x}{(\log x)^3},
\end{equation}
where \(K_h\) depends only on \(h\).
\end{theorem}

The inequality \eqref{eq:transfer} holds for every base and every shell
with the same \(\varpi\), and \(x_0\) does not depend on \(s\) or \(j\).
The theorem gives no rate. The number \(x_0\) depends on \(\varepsilon\)
and \(\varpi\) through an application of Weierstrass' approximation
theorem and through the unspecified dependence on \(\vartheta\) of the
constant in \eqref{eq:EH}. The bases with \(s>x^{\sqrt\varepsilon}\) are
not covered by the theorem. They are treated in
Proposition~\ref{prop:exceptional}.

Theorem~\ref{thm:transfer} is a form of Bombieri's asymptotic sieve
\cite{Bombieri1,Bombieri2} for the sequences \(m\mapsto a(sm)\) attached
to the bases. For this sieve
we refer also to Friedlander and Iwaniec \cite{FI78},
\cite[Chapters 3 and 16]{Opera} and to the notes of Tao \cite{Tao}. A
different proof of Bombieri's asymptotic formula for the functions
\(\Lambda_k\), \(k\ge2\), was given by Friedlander and Iwaniec \cite{FI96}
(see \cite[p.~1664]{Ford}). In the description of Ford
\cite[p.~1664]{Ford}, Bombieri showed essentially that a level of
distribution \(x^{\nu}\) for all \(\nu<1\), and no other information about
a sequence \((a_n)\), implies an asymptotic formula for
\(\sum_{n\le x}a_nf(n)\) if and only if \(f\) gives equal weight to
numbers with an even number of prime factors and to numbers with an odd
number of prime factors. For the twin prime problem, and under the
Elliott--Halberstam conjecture, the notes \cite{Tao} describe the outcome
as follows. For weights of the form
\(g_r(\log p_1/\log n,\ldots,\log p_r/\log n)\) on the products
\(n=p_1\cdots p_r\) of \(r\) primes, with \(g_r\) continuous and vanishing
suitably at the boundary, the sum against \(\Lambda(n+2)\) is determined
up to one unknown scalar \(\delta_x\in[0,2]\), which enters through the
factor \(\delta_x\) for odd \(r\) and \(2-\delta_x\) for even \(r\). In
\eqref{eq:transfer} the factor \(1+\varpi\) has this origin. It comes from
the upper bound of the
linear sieve at a level \(x^{1-o(1)}\), which exceeds the expected count
of the primes in question by a factor close to \(2\).

Theorem~\ref{thm:transfer} is to be compared with two earlier results.
The first is Bombieri's own. In \cite[p.~177]{Bombieri1} he considers the
sums \(\sum_{n\le x}\Lambda(n+2)\Lambda_k(n)\) and obtains their asymptotic
behaviour for \(k\ge2\), assuming a conjecture of Halberstam and Richert
on the
distribution of primes in arithmetic progressions. The main theorem of
\cite[pp.~243--246]{Bombieri2} is for sequences \(a_n\ge0\) which satisfy
five conditions \((A_1)\) to \((A_5)\). The condition \((A_2)\) is a level
of distribution \(x^{1-\eta}\) for every \(\eta>0\), with remainders whose
sum is small against the mass \(\sum_{n\le x}a_n\) of the sequence. The
theorem attaches the factor \(\delta_x\) to the squarefree products
\(n=p_1\cdots p_r\) of an odd number \(r\) of primes and the factor
\(2-\delta_x\) to those of an even number, where \(0\le\delta_x\le2\). Its
corollary \cite[p.~246]{Bombieri2} is for the following test functions.
Fix \(R\). The test function is supported on the squarefree products of
at most \(R\) primes. On the primes it has a constant value \(G_1\), and
on the products \(n=p_1\cdots p_r\) of \(2\le r\le R\) primes it is given
by a function \(G_r\) of the numbers \(u_i=\log p_i/\log n\), piecewise
continuous with compact support on the set \(T_r\) of the
\((u_1,\ldots,u_r)\) with \(0<u_1\le\cdots\le u_r<1\) and
\(u_1+\cdots+u_r=1\). The corollary states that the sum of \(a_n\)
against such
a test function lies between \((G^+-|G^-|+o(1))\,HA(x)/\log x\) and
\((G^++|G^-|+o(1))\,HA(x)/\log x\), where \(A(x)=\sum_{n\le x}a_n\),
\(H\) is a constant, \(G^+\) is the sum over \(1\le r\le R\) of
integrals of the \(G_r\), with the value \(G_1\) for \(r=1\), and
\(G^-\) is the alternating sum of the same integrals. So the
bound of a discrepancy by the
imbalance of the test function between the two parities is Bombieri's,
for one sequence and a fixed test function.

The second is the work of Friedlander and Iwaniec \cite{FI78}. In their
setting \cite[Section 1, pp.~719--721]{FI78} the coefficients of the
sequence may depend on the parameter \(X\), and the multiplicative
function which gives the local densities may vary with \(X\) and with
the exceptional prime factors of a parameter \(N\), under
assumptions A1 to A6 with uniform constants. Their Example 1 is a shifted
von Mangoldt sequence, and their Example 3 is an arithmetic progression
with a modulus \(q<X^{\alpha}\), for which the level is \(1-\alpha\).
Their Theorem 1 (Bombieri) \cite[p.~722]{FI78} gives a full-level
asymptotic formula for the sum weighted by
\(\Lambda_{k_1}*\cdots*\Lambda_{k_r}\), for a fixed tuple with
\(\max_\nu k_\nu\ge2\), under A1 to A5 with, in their notation,
\(\theta_0=N=1\), \(K=\mathbb Q\) and \(\beta(x)\to0\). Their Theorem 2,
on the same page, gives a quantitative estimate under its stated
hypotheses, with a constant which is independent of the tuple, of its
length and of \(N\). So neither uniformity in a parameter nor
local densities which vary with the sequence are new in
Theorem~\ref{thm:transfer}. Ramar\'e \cite[Section 8.3]{Ramare} treats a
weighted form of Goldbach's problem by a sieve of this type, namely the
representations of an even integer as \(n+m\) counted with the weight
\(\Lambda(n)\) and with weights of von Mangoldt type on \(m\), and he
notes there that Friedlander and Iwaniec handled the uniformity which
this problem requires.

In the theorems of Bombieri and of Friedlander and Iwaniec the
distribution hypothesis is imposed on the single sequence under
consideration, at
the scale of its own mass. In Theorem~\ref{thm:transfer} the hypothesis
is the one estimate \eqref{eq:EH}, for all the sequences
\(m\mapsto a(sm)\) together. For a base \(s\) the number \(m_s(I_{s,0})\)
is of order \(x/(\varphi(s)\log x)\), and \eqref{eq:EH}, whose right side
is \(x/(\log x)^{A}\), need not give remainders which are small against
this number for every base \(s\le x^{\sqrt\varepsilon}\) separately. For
this reason \eqref{eq:transfer} contains the numbers \(R_{s,j}\ge0\),
which allow exceptional pairs \((s,j)\), and only their sum is bounded.
Moreover the test function \(f_s\) depends on the base through
\(\sigma(s)\), the boundaries of its region move with the base and the
shell, and the integers which are divisible by the square of a prime
have to be treated separately. Neither of these theorems, as stated,
supplies an inequality
with the right side of \eqref{eq:transfer} and with
\(\sum R_{s,j}\le x/(\log x)^3\).

Two features of
Theorem~\ref{thm:transfer} are
needed for Theorem~\ref{thm:main}. First, the theorem treats all the
sequences \(m\mapsto a(sm)\), \(s\in\cS\), at once. The density of the
sequence attached to \(s\) at a prime \(p\) depends on whether \(p\) divides
\(s\). Local densities which vary with exceptional primes are allowed in
the framework of \cite{FI78}. What is needed beyond
the statements quoted above is that the remainders of all bases and
shells are summed
in the original modulus \(sd\) under the one estimate \eqref{eq:EH},
and that the discrepancy of each base is paired with its own signed model
sum
\(\cD_{s,j}\). Second, the test function \(f_s\) is not balanced exactly.
The theorem bounds the discrepancy by the size of its imbalance, and the
second part of the paper shows that the total imbalance
\(\cD(x,\varepsilon)\) is small when \(\varepsilon\) is small. The algebra
of the generalised von Mangoldt functions in
Section~\ref{sec:vonmangoldt} follows the presentation in \cite{Tao}.
We have not found an asymptotic formula for \(S_h(x)\),
conditional or unconditional, in the literature.

\subsection{The Liouville function over the completions of a base}
For real numbers \(w\ge2\) and \(T\ge1\) let \(\cC(w,T)\) be the set which
consists of \(1\) and of all integers \(t=p_1^{a_1}\cdots p_k^{a_k}\) with
primes \(w<p_1<\cdots<p_k\) such that
\begin{equation}\label{eq:Cset}
 p_j\le T\,\sigma\bigl(p_1^{a_1}\cdots p_{j-1}^{a_{j-1}}\bigr)+1
 \qquad(1\le j\le k).
\end{equation}
For \(j=1\) the condition is \(p_1\le T+1\). Put
\[
 D_{w,T}(X)=\sum_{t\in\cC(w,T),\ t\le X}\lambda(t),\qquad
 N_{w,T}(X)=\#\{t\in\cC(w,T):\ t\le X\}.
\]
If \(s\) is a practical number with \(P^+(s)\le w\), the integers \(t\)
with \(P^-(t)>w\) for which \(st\) is practical are exactly the elements
of \(\cC(w,\sigma(s))\) (Lemma~\ref{lem:base}). We call them the
\emph{completions} of \(s\) and write
\[
 \cC_w(s)=\cC(w,\sigma(s)),\qquad D_{s,w}=D_{w,\sigma(s)},\qquad
 N_{s,w}=N_{w,\sigma(s)} .
\]
So the base enters only through the number \(T=\sigma(s)\), and the
function \(f_s\) of Theorem~\ref{thm:transfer} is the indicator function
of \(\cC_w(s)\).

For \(X\ge1\) and \(y\ge2\) let
\[
 \Phi(X,y)=\sum_{r\le X,\ P^-(r)>y}\lambda(r),
\]
where the term \(r=1\) is included. Let \(\rho\) be Dickman's function and
\[
 F(s)=1-\int_0^\infty\rho(u)\,(u+2)^{-s-1}\,\frac{\dd u}{u+1},
\]
the entire function of \cite[(1.3)]{AqI}. By \cite[Proposition 1.1]{AqI}
its zeros in the half-plane \(\Re s\ge-5/2\) are \(-1\), \(\rho_1\) and
\(\overline{\rho_1}\), all simple, where
\[
 \rho_1=-1.99646752084009200233\ldots+6.25979879844795548712\ldots\,i .
\]
Throughout the paper
\begin{equation}\label{eq:kappa}
 \kappa=-1-\Re\rho_1=0.99646752084009200233\ldots,
 \qquad 1-\kappa=2+\Re\rho_1=0.0035324791599\ldots .
\end{equation}

\begin{theorem}\label{thm:completions}
There is an absolute constant \(K_0\) with the following property. Let
\(w\ge2\) and \(T\ge2\) be real numbers with \(T+1\ge w\), and for \(X\ge1\)
write \(L=\log T\) and \(\cL=\log(TX)\). Then there is a complex number
\(c=c_{w,T}\) with \(|c|\le K_0/L\) such that
\begin{enumerate}
\item[\textup{(i)}] \(D_{w,T}(X)=\Phi(X,w)\) for \(1\le X\le T+1\),
\item[\textup{(ii)}] for all \(X\ge1\),
\[
 D_{w,T}(X)=\Phi(X,w)+X\,\Re\Bigl[c\Bigl(\frac{\cL}{L}\Bigr)^{\rho_1}\Bigr]
 +R(X),\qquad|R(X)|\le K_0\,\frac{XL}{\cL^{2}},
\]
\item[\textup{(iii)}] for all \(X\ge T\) we have
\(|\Phi(X,w)|\le K_0XL/\cL^{2}\), so that
\(D_{w,T}(X)=X\,\Re[c\,(\cL/L)^{\rho_1}]+O(XL/\cL^{2})\) with an absolute
implied constant, and
\[
 \bigl|D_{w,T}(X)\bigr|\le K_0\,\frac{X}{\log T}
 \Bigl(\frac{\log T}{\log(TX)}\Bigr)^{1+\kappa}.
\]
\end{enumerate}
If \(T+1<w\), or if \(1\le T<2\), then \(\cC(w,T)=\{1\}\) and
\(D_{w,T}(X)=1\) for all \(X\ge1\). Consequently, if \(s\ge2\) is a
practical number with \(P^+(s)\le w\) and \(\sigma(s)+1\ge w\), then
\textup{(i)}, \textup{(ii)} and \textup{(iii)} hold for \(D_{s,w}\) with
\(T=\sigma(s)\), and if \(s=1\) or \(\sigma(s)+1<w\), then
\(\cC_w(s)=\{1\}\).
\end{theorem}

In (iii) the exponent is \(1+\kappa=-\Re\rho_1=1.99646\ldots\), and the
modulus of the main term of (ii) decays at the same rate. The term
\(\Phi(X,w)\) in (ii) cannot be omitted. For \(1\le X<w\) we have
\(D_{w,T}(X)=1\), whereas the other two terms on the right of (ii) are
together at most \(2K_0X/\log T\) in modulus, which is less than \(1\) at
\(X=1\) when \(T\) is large. The proof gives
\(c=2\widehat Y(\rho_1)/F'(\rho_1)\), where \(\widehat Y\) is the Laplace
transform of the forcing term of the integral equation \eqref{eq:volterra}.
The method does not compute \(c\), and we do not prove that \(c\ne0\) for
any pair \((w,T)\). Theorem~\ref{thm:completions} is the analogue, uniform
in the base, of the theorem on the practical numbers themselves
\cite[Theorem 1]{AqI}, and its proof follows the same steps. The
uniformity in \(T\) rests on an estimate of Pomerance and Weingartner
\cite[Corollary 4]{PW}, which is uniform in the corresponding parameter
(Lemma~\ref{lem:B}).

\begin{theorem}\label{thm:summed}
There is an absolute constant \(K_0'\) such that for all real numbers
\(2\le w\le x\)
\begin{equation}\label{eq:summed}
 \sum_{\substack{s\in\B,\ s\le x\\P^+(s)\le w}}
 \bigl|D_{s,w}(x/s)\bigr|
 \le K_0'\,\frac{x\,(\log w)^{\kappa}}{(\log x)^{1+\kappa}} .
\end{equation}
\end{theorem}

Since \(B(x)\) has exact order \(x/\log x\) by a theorem of Saias
\cite{Saias}, the right side of \eqref{eq:summed} is of the order of
\((\log w/\log x)^{\kappa}B(x)\).
The left side is at most \(B(x)\), because the practical numbers up to
\(x\) are the products \(st\) with \(s\) as in the sum and
\(t\in\cC_w(s)\), \(t\le x/s\). So the theorem says that the numbers of
completions with an even and with an odd number of prime factors are
nearly equal on average over the bases when \(\log w/\log x\) is small,
and for \(w>\sqrt x\) it says no more than the trivial bound.
Theorems~\ref{thm:completions} and~\ref{thm:summed} are unconditional.

\subsection{From the transfer theorem to Theorem~\ref{thm:main}}
The parity functional of Theorem~\ref{thm:transfer} is bounded by means
of Theorem~\ref{thm:summed}. On a shell the weight \(a^\circ(sm)\) is
nearly constant on the completions \(m\) of \(s\), and \(\cD_{s,j}\) is
close to a multiple of \(D_{s,w}(X)-D_{s,w}(X/2)\). The Cauchy--Schwarz
inequality and the statement of Theorem~\ref{thm:summed} at the two ends
of each shell then give (Proposition~\ref{prop:parity})
\[
 \cD(x,\varepsilon)\le K_h\,\varepsilon^{\kappa/2}\,\frac{x}{(\log x)^2}
 \qquad(x\ge x_0(h,\varepsilon)).
\]
The practical numbers \(n\le x\) which are not of the form \(n=sm\) with
\(s\in\cS\), \(m\in I_{s,j}\) for some \(j<j_0\) and \(P^-(m)>w\) are few.
The sum of
\(a(n)+a^\circ(n)\) over them is at most
\[
 K_h\Bigl(\eu^{-1/(21\varepsilon)}
 +\varepsilon^{-3/2}\eu^{-1/(12\sqrt{\varepsilon})}\Bigr)\frac{x}{(\log x)^2}
 +K_h\,\frac{x}{(\log x)^3}
\]
for large \(x\), unconditionally (Proposition~\ref{prop:exceptional}). The
proof of this follows the proof of the upper bound of Pomerance and
Weingartner \cite[Theorem 1]{PW}. With \eqref{eq:SP} and
\eqref{eq:transfersum} these two estimates give
\[
 \limsup_{x\to\infty}\frac{|S_h(x)-P_h(x)|\,(\log x)^2}{x}
 \le K_h\Bigl((1+\varpi)\varepsilon^{\kappa/2}+\frac{\varpi}{\varepsilon}
 +\eu^{-1/(21\varepsilon)}
 +\varepsilon^{-3/2}\eu^{-1/(12\sqrt{\varepsilon})}\Bigr)
\]
for all admissible \(\varepsilon\) and \(\varpi\), and
Theorem~\ref{thm:main} follows on taking \(\varpi=\varepsilon^2\) and
letting \(\varepsilon\to0\).

The proof of Theorem~\ref{thm:transfer} has two layers. The first is a
general inequality, the sandwich principle of
Proposition~\ref{prop:sandwich}. Fix a base \(s\) and a dyadic interval
\(I=(X/2,X]\), and let \(\tL=\Lambda/\log X\) be the normalised von
Mangoldt function on \(I\). Suppose that a function \(f\) on \(I\) is
written as \(f=c\,\tL+V+\Delta\), where \(c\) is a real number, \(V\) is a
combination of divisor sums with divisors \(d\) such that \(sd\) is at
most a fixed power \(x^{\vartheta}\), \(\vartheta<1\), and
\(|\Delta|\le V^+\) for a nonnegative function \(V^+\) of the same kind.
On average over the bases and shells, the functions \(V\) and \(V^+\) do
not distinguish \(a\) from \(a^\circ\),
by Hypothesis EH. The contribution of \(c\,\tL\) is controlled, up to the
factor \(1+\varpi\), by the linear sieve, and the unknown constant \(c\)
is eliminated by means of the same decomposition in the model, taken
against the Liouville function, which has the value \(-1\) at the primes.
The result is a
bound for the discrepancy of \(f\) by \((1+\varpi)\) times the modulus of
its signed model sum, plus a multiple of the model mass of \(V^+\), plus
the modulus of the signed model sum of \(V\), plus terms which are
controlled by the hypotheses on the reference function and by Hypothesis
EH. The second layer is the construction of such a decomposition for \(f=f_s\)
with a function \(V^+\) of small mass, uniformly in \(s\). On a dyadic
interval and apart from thin layers, \(f_s(m)\) is a function of the
numbers \(\log p/\log X\) for the primes \(p\mid m\)
(Lemma~\ref{lem:offlayers}). This function is approximated by polynomials
which vanish to the second order at the boundary, the polynomials are
expressed by convolutions of the generalised von Mangoldt functions
\(\Lambda_k=\mu*\log^k\), and for \(k\ge2\) a convolution which ends in
\(\Lambda_k\) is a divisor sum of the required kind up to a small
majorant (Lemma~\ref{lem:rough}). For \(k=1\) this fails, which is the
parity phenomenon, and \(\Lambda\) itself remains as the reference
function.

\subsection{Organisation and notation}
Section~\ref{sec:prelim} collects the facts on practical numbers, on the
functions of \cite{AqI}, on primes and on sieves that we use.
Sections~\ref{sec:volterra} and~\ref{sec:solution} prove
Theorems~\ref{thm:completions} and~\ref{thm:summed}.
Section~\ref{sec:typeI} sets up the information on the sequences \(a\) and
\(a^\circ\) in arithmetic progressions, Section~\ref{sec:sandwich} proves
the sandwich principle, Sections~\ref{sec:vonmangoldt}
and~\ref{sec:region} construct the decomposition of \(f_s\), and
Section~\ref{sec:transfer} proves Theorem~\ref{thm:transfer}.
Section~\ref{sec:main} bounds the parity functional and the exceptional
set and proves Theorem~\ref{thm:main}. Section~\ref{sec:remarks} contains
remarks and open problems.

Throughout, \(p\) and \(q\) denote primes, logarithms are natural and
\(\gamma\) is Euler's constant. We write \(P^-(n)\) and \(P^+(n)\) for the
least and the largest prime factor of \(n\), with \(P^-(1)=\infty\) and
\(P^+(1)=1\). Further \(\varphi\) is Euler's function, \(\mu\) the
M\"obius function, \(\Lambda\) the von Mangoldt function, \(\tau(n)\) the
number of divisors of \(n\), \(\nu(n)\) the number of distinct prime
factors of \(n\) and \(\Omega(n)\) the number of prime factors counted
with multiplicity, so that \(\lambda(n)=(-1)^{\Omega(n)}\). The Dirichlet
convolution of arithmetic functions is denoted by \(*\), and \(\log\)
also stands for the arithmetic function \(n\mapsto\log n\). The symbol
\(\rad(h)\) is the product of the primes dividing \(h\), and
\(\varphi_2(e)=\prod_{p\mid e}(p-2)\). An interval \(I\) of real numbers
is also used for the set of integers in it, and \(sI=\{st:\ t\in I\}\).

The letters \(K,K_0,K_1,\ldots\) denote positive constants, and the value
of \(K\) without index may change from one occurrence to the next. In
Sections~\ref{sec:prelim} to~\ref{sec:solution} these constants and the
constants implied by \(O\) and \(\ll\) are absolute unless a dependence is
indicated by a subscript. From Section~\ref{sec:typeI} on, \(h\) is a
fixed odd integer, and all these constants may depend on \(h\). Further
dependences are indicated by subscripts. The letters \(c\) and \(c'\) in
exponents stand for positive absolute constants.

\section{Preliminaries}\label{sec:prelim}

\subsection{Practical numbers and completions}
We use the following elementary inequalities for the sum of divisors, for
all positive integers \(m\) and \(n\),
\begin{equation}\label{eq:sigma}
 \sigma(mn)\le\sigma(m)\sigma(n),\qquad
 n\le\sigma(n)\le n(1+\log n)\le n^2\quad(n\ge2),\qquad\sigma(1)=1 .
\end{equation}
The second follows from \(\sigma(n)/n=\sum_{d\mid n}1/d\le\sum_{d\le n}1/d\).
For practical \(n\) we have \(\sigma(n)\ge2n-1\)
\cite[proof of Lemma 2.1]{AqI}. Every practical number greater than \(1\)
is even, and removing one copy of the largest prime factor from a
practical number leaves a practical number, by \eqref{eq:criterion}.

The next lemma says that the practical numbers with a given \(w\)-smooth
part \(s\) are described by the sets \(\cC(w,T)\) of \eqref{eq:Cset} with
\(T=\sigma(s)\).

\begin{lemma}\label{lem:base}
Let \(w\ge2\) be real, let \(s\) be a positive integer with \(P^+(s)\le w\)
and \(t\) a positive integer with \(P^-(t)>w\). Then \(st\) is practical
if and only if \(s\) is practical and \(t\in\cC(w,\sigma(s))\).
Consequently
\begin{enumerate}
\item[\textup{(a)}] the \(w\)-smooth part of a practical number is
practical,
\item[\textup{(b)}] if \(s\) is practical and \(P^+(s)\le w\), then
\(\{t\ge1:\ P^-(t)>w,\ st\in\B\}=\cC(w,\sigma(s))\),
\item[\textup{(c)}] for \(x\ge1\) the sum of \(N_{s,w}(x/s)\) over the
practical numbers \(s\le x\) with \(P^+(s)\le w\) equals \(B(x)\).
\end{enumerate}
If \(T+1<w\), or if \(1\le T<2\), then \(\cC(w,T)=\{1\}\).
\end{lemma}
\begin{proof}
Let \(t=p_1^{a_1}\cdots p_k^{a_k}\) with \(w<p_1<\cdots<p_k\), and put
\(t_j=p_1^{a_1}\cdots p_j^{a_j}\). The primes of \(st\) in increasing order
are those of \(s\) followed by \(p_1,\ldots,p_k\). By \eqref{eq:criterion},
\(st\) is practical if and only if the conditions of the criterion hold for
the primes of \(s\), which means that \(s\) is practical, and
\[
 p_j\le1+\sigma(st_{j-1})=1+\sigma(s)\sigma(t_{j-1})\qquad(1\le j\le k).
\]
The last condition is the definition of \(\cC(w,\sigma(s))\). This proves
the first assertion, and (a) and (b) follow. For (c), every practical
\(n\le x\) is \(st\) with \(s\) its \(w\)-smooth part, which is practical
by (a), and with \(t\in\cC_w(s)\), \(t\le x/s\), by (b). Conversely every
such product is a practical number up to \(x\), and the factorisation is
unique. Finally, the least prime \(p_1\) of an element \(t>1\) of
\(\cC(w,T)\) satisfies \(w<p_1\le T+1\), which is impossible if \(T+1<w\),
and also if \(T<2\), since then \(p_1\ge3>T+1\).
\end{proof}

\subsection{Estimates of Pomerance and Weingartner}
For a real number \(z\ge1\) let \(\B_{z\theta}\) be the set of integers
defined by \eqref{eq:criterion} with \(z\theta\) in place of \(\theta\). So
\(\B_\theta=\B\). The following estimates are proved in \cite{PW} for
general functions \(\theta\) under two hypotheses. The first is the
inequality \(\theta(mn)\le Cm^A\theta(n)\), which is verified there for
\(\theta=\sigma+1\) with \(A=2\) and \(C=1\) \cite[(2)]{PW}. The second is
a growth condition which holds because \(\sigma(n)\le n(1+\log n)\). By
\cite[Proposition 1]{PW},
\begin{equation}\label{eq:PWprop}
 \#\{n\le x:\ n\in\B_{z\theta},\ P^+(n)\le y\}
 \ll\frac{x\log(2z)}{\log x}\exp\Bigl(-\frac{\log x}{3\log y}\Bigr)
 \qquad(x\ge2,\ y\ge2,\ z\ge1),
\end{equation}
and by \cite[Corollary 4]{PW}, for every real \(\alpha\),
\begin{equation}\label{eq:PWcor}
 \sum_{\substack{n\le x,\ n\in\B_{z\theta}\\P^+(n)\le y}}
 \Bigl(\frac{\sigma(n)}{n}\Bigr)^{\alpha}
 \ll_\alpha\frac{x\log(2z)}{\log(2x)}\exp\Bigl(-\frac{\log x}{3\log y}\Bigr)
 \qquad(x\ge1,\ y\ge2,\ z\ge1).
\end{equation}
The implied constants do not depend on \(z\). This uniformity is what
makes Theorems~\ref{thm:completions} and~\ref{thm:summed} uniform in the
base. With \(z=1\) we write
\[
 B(x,y)=\#\{n\le x:\ n\in\B,\ P^+(n)\le y\},
\]
so that \eqref{eq:PWprop} and \eqref{eq:PWcor} give, for \(y\ge2\),
\begin{equation}\label{eq:PWsmooth}
\begin{aligned}
 B(x,y)&\ll\frac{x}{\log x}\exp\Bigl(-\frac{\log x}{3\log y}\Bigr)
 &&(x\ge2),\\
 \sum_{\substack{n\le x,\ n\in\B\\P^+(n)\le y}}
 \Bigl(\frac{\sigma(n)}{n}\Bigr)^{\alpha}
 &\ll_\alpha\frac{x}{\log(2x)}\exp\Bigl(-\frac{\log x}{3\log y}\Bigr)
 &&(x\ge1).
\end{aligned}
\end{equation}
With \(y=x\) these contain the bounds
\begin{equation}\label{eq:PWall}
 B(x)\ll\frac{x}{\log x},\qquad
 \sum_{n\le x,\ n\in\B}\Bigl(\frac{\sigma(n)}{n}\Bigr)^{\alpha}
 \ll_\alpha\frac{x}{\log x}\qquad(x\ge2).
\end{equation}
We also use the following consequence of \eqref{eq:PWsmooth} and partial
summation. For \(y\ge2\), \(y_0\ge2\) and real \(\alpha\),
\begin{equation}\label{eq:PWtail}
 \sum_{\substack{n>y_0,\ n\in\B\\P^+(n)\le y}}
 \frac1n\Bigl(\frac{\sigma(n)}{n}\Bigr)^{\alpha}
 \ll_\alpha\int_{y_0}^{\infty}\exp\Bigl(-\frac{\log t}{3\log y}\Bigr)
 \frac{\dd t}{t\log t}
 \le\frac{3\log y}{\log y_0}\exp\Bigl(-\frac{\log y_0}{3\log y}\Bigr).
\end{equation}
The integral is also equal to \(\int_{v_0}^\infty\eu^{-v/3}\dd v/v\) with
\(v_0=\log y_0/\log y\), which is bounded when \(v_0\) is bounded below.
Finally, by \cite[Lemma 1]{PW} there is an absolute constant \(K\) such
that for all integers \(a\ge1\) and \(b\ne0\) and all \(x>1\)
\begin{equation}\label{eq:PWpairs}
 \#\{m\le x:\ m\text{ and }am+b\text{ are both prime}\}
 \le K\,\frac{a|b|}{\varphi(a|b|)}\cdot\frac{x}{\log^2x}.
\end{equation}

\subsection{The kernel, sifted Liouville sums and the resolvent}
We quote four facts from \cite{AqI}. Let \(\omega\) be the function on the
real line with \(\omega(u)=0\) for \(u<1\) and
\[
 \omega(u)=-\frac{\rho(u-1)}{u}\qquad(u\ge1).
\]
By \cite[Lemma 3.1]{AqI}, \(\omega\) is continuous and negative on
\([1,\infty)\) with \(\omega(1)=-1\), it is continuously differentiable on
\((1,2)\) and on \((2,\infty)\) with \(\omega'\ge0\), and there is an
absolute constant \(K_\omega\) such that
\begin{equation}\label{eq:omegadecay}
 |\omega(u)|\le\frac1u,\qquad
 |\omega(u)|+u\,|\omega'(u)|\le K_\omega u^{-4}\qquad(u\ge1),
\end{equation}
where at \(u=1\) the derivative is the right derivative and at \(u=2\)
it is either of the one-sided derivatives. By \cite[Lemma 3.2]{AqI}, for \(2\le y\le X\) and
\(u=\log X/\log y\),
\begin{equation}\label{eq:sifted}
 \Phi(X,y)-1=\frac{X\,\omega(u)}{\log y}
 +O\Bigl(\frac{y}{\log y}+\frac{X}{u^4\log^2y}
 +\frac{X}{\log^{10}(3X)}\Bigr).
\end{equation}
For \(1\le X<y\) we have \(\Phi(X,y)=1\).

Let \(M(x)=\omega(\eu^x-1)\) for \(x\ge0\). Then \(|M|\le1\), and \(M\)
vanishes on \([0,\log2)\). For locally bounded measurable functions on
\([0,\infty)\) write \((f*g)(x)=\int_0^xf(u)g(x-u)\dd u\). Here
and in Sections~\ref{sec:volterra} and~\ref{sec:solution} the symbol
\(*\) has this meaning when it is applied to functions of a real
variable. By
\cite[\S5.2]{AqI} the series \(H=\sum_{k\ge1}(-1)^{k-1}M^{*k}\) converges,
\(|H(x)|\le\eu^x\), and \(H\) is a locally bounded solution of
\(H=M-H*M\). Let \(Y\) be a locally bounded measurable function on
\([0,\infty)\). Then the equation
\begin{equation}\label{eq:resolvent}
 G=Y-G*M\qquad\text{has the unique locally bounded solution}\qquad
 G=Y-Y*H .
\end{equation}
Indeed \(Y-(Y-Y*H)*M=Y-Y*M+Y*(H*M)\) and \(H*M=M-H\), so \(Y-Y*H\) is a
solution. The difference \(G_0\) of two locally bounded solutions satisfies
\(G_0=-G_0*M\), and since \(M\) vanishes on \([0,\log2)\) this gives
\(G_0=0\) on successive intervals of length \(\log2\). This argument is
that of \cite[\S5.2]{AqI}, where it is written for a particular function
\(Y\). By \cite[Lemma 5.1]{AqI} and \(F'(-1)=1\) there is an absolute
constant \(K_H\) such that
\begin{equation}\label{eq:H}
 H(x)=-\eu^{-x}-2\Re\Bigl[\frac{\eu^{\rho_1x}}{F'(\rho_1)}\Bigr]+H_2(x),
 \qquad|H_2(x)|\le K_H\,\eu^{-5x/2}\qquad(x\ge0).
\end{equation}
Here \(F'(\rho_1)\ne0\), because \(\rho_1\) is a simple zero of \(F\).

Finally, for every odd integer \(h\) the constant \(C_h\) of \eqref{eq:Ch}
is positive and the prediction \eqref{eq:Ph} satisfies
\begin{equation}\label{eq:PhCh}
 P_h(x)\sim\frac{C_hx}{(\log x)^2}\qquad(x\to\infty),
\end{equation}
by \cite[Theorem 2 and Lemma 7.1]{AqI}.

\subsection{Primes}
We use Mertens' estimates \cite[Theorem 3.4]{Kouk} in the following
forms, for \(t\ge2\),
\begin{equation}\label{eq:mertens}
 \sum_{p\le t}\frac{\log p}{p}=\log t+O(1),\quad
 \sum_{p\le t}\frac1p=\log\log t+b+O\Bigl(\frac1{\log t}\Bigr),\quad
 \prod_{p\le t}\Bigl(1-\frac1p\Bigr)
 =\frac{\eu^{-\gamma}}{\log t}\Bigl(1+O\Bigl(\frac1{\log t}\Bigr)\Bigr),
\end{equation}
where \(b\) is a constant. In particular
\(\sum_{y<p\le y'}1/p\le\log(\log y'/\log y)+K/\log y\) for
\(2\le y\le y'\), and \(\prod_{y<p\le y'}(1-1/p)^{-1}\ll\log y'/\log y\).
As in the proof of \cite[Lemma 8.2]{AqI}, the third estimate gives, for
\(z\ge3\),
\begin{equation}\label{eq:twinproduct}
 \prod_{2<p\le z}\frac{p-2}{p-1}
 =\frac{2C_2\,\eu^{-\gamma}}{\log z}
 \Bigl(1+O\Bigl(\frac{1}{\log z}\Bigr)\Bigr).
\end{equation}
We use the prime number theorem with the classical error term
\cite[Theorem 8.1]{Kouk} and the corresponding bound for the Liouville
function \cite[proof of Lemma 3.2]{AqI},
\begin{equation}\label{eq:pnt}
 \pi(x)=\li(x)+O\bigl(x\,\eu^{-c\sqrt{\log x}}\bigr)\quad(x\ge2),\qquad
 \sum_{m\le t}\lambda(m)\ll t\,\eu^{-c\sqrt{\log2t}}\quad(t\ge1).
\end{equation}

\subsection{Monotone weights}
\begin{lemma}\label{lem:abel}
Let \(I\) be a bounded interval, let \(c_n\) be real numbers for the
integers \(n\in I\), and let \(\psi_1,\ldots,\psi_k\) be functions from
\(I\) to \([0,1]\), each of which is nondecreasing or nonincreasing. Then
\[
 \Bigl|\sum_{n\in I}c_n\,\psi_1(n)\cdots\psi_k(n)\Bigr|
 \le\sup_{I'}\Bigl|\sum_{n\in I'}c_n\Bigr|,
\]
where \(I'\) runs over the subintervals of \(I\).
\end{lemma}
\begin{proof}
We have \(\psi_i(n)=\int_0^1\ind[\psi_i(n)>t_i]\dd t_i\). For fixed
\(t_1,\ldots,t_k\) the set of \(n\in I\) with \(\psi_i(n)>t_i\) for all
\(i\) is an intersection of intervals, hence an interval \(I'\). So the
sum is the integral over \([0,1]^k\) of sums of \(c_n\) over intervals
\(I'\).
\end{proof}

\subsection{Sieve estimates}
The first estimate is the fundamental lemma of sieve theory in the form
of Koukoulopoulos \cite[Theorem 19.1]{Kouk}, which we state in dimension
one. Let \(C\ge1\). There is a number \(D_0=D_0(C)\) with the following
property. Let \(y\ge1\), let \(\cP\) be a set of primes \(p\le y\), let
\(u\ge4\), and suppose that \(D=y^u\ge D_0\). Then there are two arithmetic
functions \(\xi^+\) and \(\xi^-\) such that
\begin{enumerate}
\item[\textup{(a)}] \(\xi^\pm(1)=1\), \(|\xi^\pm|\le1\), and \(\xi^\pm\) is
supported on the squarefree integers \(d\le D\) composed of primes of
\(\cP\),
\item[\textup{(b)}] for all positive integers \(n\),
\[
 (1*\xi^-)(n)\le\ind\bigl[p\nmid n\text{ for all }p\in\cP\bigr]
 \le(1*\xi^+)(n),
\]
\item[\textup{(c)}] if \(g\) is a multiplicative function with
\(0\le g(p)<1\) for all \(p\in\cP\) and
\begin{equation}\label{eq:axiom2}
 \prod_{p\in\cP,\ y_1<p\le y_2}(1-g(p))^{-1}
 \le\Bigl(1+\frac{C}{\log y_1}\Bigr)\frac{\log y_2}{\log y_1}
 \qquad(3/2\le y_1\le y_2\le y),
\end{equation}
then
\begin{equation}\label{eq:FL}
 \sum_d\xi^+(d)g(d)\le4.9\prod_{p\in\cP}(1-g(p)),\qquad
 \sum_d\xi^\pm(d)g(d)
 =\bigl(1+O_C(u^{-u/2})\bigr)\prod_{p\in\cP}(1-g(p)).
\end{equation}
\end{enumerate}
In \cite{Kouk} the statement is for a sifting dimension \(\kappa>0\), with
\(u\ge1+2/(\eu^{0.53/\kappa}-1)\), and the condition \eqref{eq:axiom2} is
Axiom 2 there for the function \(pg(p)\), with the exponent \(\kappa\) on
the last factor. For dimension one the lower limit for \(u\) is
\(3.86\ldots\). By (a) and (b), if \(n\) has no prime factor in \(\cP\),
then \((1*\xi^\pm)(n)=1\), and otherwise
\((1*\xi^-)(n)\le0\le(1*\xi^+)(n)\).

The second estimate is the upper bound of the sieve of dimension one in
the form of Iwaniec \cite[Theorem 1]{Iwaniec}, as it is stated in
\cite[(8.5) and (8.6)]{AqI}. Let \(\cA\) be a finite list of positive
integers, \(\cP\) a set of primes, \(X_0>0\), and \(g\) a multiplicative
function with \(0<g(p)<1\) for \(p\in\cP\) such that the number of
elements of \(\cA\) divisible by \(d\) is \(X_0g(d)+r_d\) for every
squarefree \(d\) composed of primes of \(\cP\). Suppose that, for some
\(K\ge2\),
\begin{equation}\label{eq:iw13}
 \prod_{p\in\cP,\ z_1\le p<z_2}(1-g(p))^{-1}
 <\frac{\log z_2}{\log z_1}\Bigl(1+\frac{K}{\log z_1}\Bigr)
 \qquad(z_2>z_1\ge2).
\end{equation}
Then for all \(y\ge z\ge2\), with \(s=\log y/\log z\), the number
\(S^{<}(\cA,z)\) of elements of \(\cA\) divisible by no prime \(p<z\) of
\(\cP\) satisfies
\begin{equation}\label{eq:iwupper}
 S^{<}(\cA,z)<X_0\prod_{p\in\cP,\ p<z}(1-g(p))
 \bigl\{F_1(s)+\eu^{\sqrt K}Q(s)(\log y)^{-1/3}\bigr\}
 +\sum_{d<y}|r_d|,
\end{equation}
where \(d\) runs over the squarefree integers composed of primes \(p<z\)
of \(\cP\). Here \(Q\) is bounded on \([1,\infty)\), and \(F_1\) is the
upper function of the sieve of dimension one, for which
\(F_1(s)=2\eu^{\gamma}/s\) for \(0<s\le3\) \cite[(8.8)]{AqI}. We use
\eqref{eq:iwupper} only with \(s=2\), where \(F_1(2)=\eu^{\gamma}\).

\section{Completions of a base: the integral equation}\label{sec:volterra}
In this section and the next we prove Theorems~\ref{thm:completions}
and~\ref{thm:summed}. All constants are absolute unless a dependence is
indicated. Let \(w\ge2\) and \(T\ge1\) be real numbers. We write
\(\cC=\cC(w,T)\), \(D=D_{w,T}\) and \(N=N_{w,T}\), and for integers
\(t\ge1\)
\[
 \theta_t=T\sigma(t)+1,\qquad b_t=\frac{\sigma(t)}{t},\qquad
 \ell_t=\log\theta_t,\qquad\ell_t^0=\log(Tt).
\]
Note that \(\theta_t\) is not the number \(\theta(t)=\sigma(t)+1\). If
\(T\ge2\), then for every integer \(t\ge1\) we have
\(1\le b_t\le1+\log t\) by \eqref{eq:sigma}, and
\(Tt<\theta_t\le Tt(b_t+\tfrac12)\) because \(1\le Tt/2\). Hence
\begin{equation}\label{eq:elem}
 0<\ell_t-\ell_t^0\le\log\bigl(b_t+\tfrac12\bigr)\le b_t,\qquad
 \ell_t\le3\ell_t^0,\qquad\theta_t\le\tfrac32\,T\sigma(t)
 \qquad(T\ge2,\ t\ge1).
\end{equation}
The second inequality holds because \(\tfrac32+\log t\le4t^2\le(Tt)^2\),
and the third because \(T\sigma(t)\ge2\). From \eqref{eq:sifted} we get,
for a constant \(K_1\),
\begin{equation}\label{eq:Phitrivial}
 |\Phi(X,w)|\le K_1\,\frac{X}{\log w}\quad(X\ge w\ge2),\qquad
 \Phi(X,w)=1\quad(1\le X<w).
\end{equation}
Indeed, for \(X\ge w\ge2\) each of the five terms \(1\),
\(X|\omega(u)|/\log w\), \(w/\log w\), \(X/(u^4\log^2w)\) and
\(X/\log^{10}(3X)\) is at most \(X/(\log2\cdot\log w)\).

\subsection{The factorisation}
The following lemma is the analogue for the sets \(\cC(w,T)\) of the
factorisation of an integer into its practical part and a cofactor
\cite[Lemma 2.1]{AqI} (see also the proof of \cite[Lemma 3.1]{TW}).

\begin{lemma}\label{lem:A}
Let \(w\ge2\) and \(T\ge1\) with \(T+1\ge w\). Every integer \(m\ge1\) with
\(P^-(m)>w\) has a unique factorisation \(m=tr\) with \(t\in\cC(w,T)\) and
either \(r=1\) or \(P^-(r)>\theta_t\). Conversely every such product
satisfies \(P^-(tr)>w\). Hence, for \(X\ge1\),
\begin{equation}\label{eq:factor}
 \Phi(X,w)=\sum_{t\in\cC,\ t\le X}\lambda(t)\,\Phi(X/t,\theta_t).
\end{equation}
\end{lemma}
\begin{proof}
Write \(m=p_1^{a_1}\cdots p_k^{a_k}\) with \(w<p_1<\cdots<p_k\) and put
\(m_i=p_1^{a_1}\cdots p_i^{a_i}\) for \(0\le i\le k\). By definition
\(m_i\in\cC\) if and only if \(p_l\le\theta_{m_{l-1}}\) for all \(l\le i\).
So the indices \(i\) with \(m_i\in\cC\) form an initial segment
\(\{0,\ldots,j\}\). Put \(t=m_j\) and \(r=m/m_j\). Then \(r=1\), or
\(P^-(r)=p_{j+1}>\theta_{m_j}=\theta_t\), since otherwise \(m_{j+1}\) would
be in \(\cC\). For the uniqueness let \(m=tr\) be a factorisation of the
stated kind. The primes of \(r\) exceed \(\theta_t>t\ge P^+(t)\), so
\(t=m_i\) for some \(i\), and \(i\le j\) because \(t\in\cC\). If \(i<j\),
then \(p_{i+1}\) divides \(r\) and \(p_{i+1}\le\theta_{m_i}=\theta_t\),
because \(m_{i+1}\in\cC\). This contradicts \(P^-(r)>\theta_t\). Conversely,
if \(t\in\cC\) and \(r=1\) or \(P^-(r)>\theta_t\), then the primes of \(r\)
exceed \(\theta_t\ge T+1\ge w\). Finally
\(\lambda(tr)=\lambda(t)\lambda(r)\), which gives \eqref{eq:factor}.
\end{proof}

If \(\theta_t\ge X/t\ge1\), then \(\Phi(X/t,\theta_t)=1\), since only
\(r=1\) occurs. So \eqref{eq:factor} reads
\begin{equation}\label{eq:functional}
 D(X)=\Phi(X,w)-\sum_{t\in\cC,\ t\theta_t\le X}\lambda(t)
 \bigl(\Phi(X/t,\theta_t)-1\bigr)\qquad(X\ge1).
\end{equation}
The terms with \(t\theta_t=X\) vanish. They are kept because
\eqref{eq:sifted}, applied with \(u=1\), turns each of them into the
corresponding term of \eqref{eq:beta1} below plus an admissible error. In
the sum we have \(Tt^2<t\theta_t\le X\), and the sum is empty unless
\(X\ge\theta_1=T+1\).

\begin{proof}[Proof of Theorem~\ref{thm:completions}\textup{(i)}]
For \(X<T+1\) the sum in \eqref{eq:functional} is empty. For \(X=T+1\) its
only possible term is \(t=1\), and \(\Phi(T+1,T+1)-1=0\).
\end{proof}

\subsection{Counting completions}
The next lemma is the only place where uniformity in the base is needed.

\begin{lemma}\label{lem:B}
There is a constant \(K_2\ge4\) such that for all \(T\ge2\), \(w\ge2\) and
\(y\ge1\), with \(L=\log T\),
\begin{equation}\label{eq:B}
 S(y):=\sum_{t\in\cC(w,T),\ t\le y}\frac{\sigma(t)}{t}
 \le K_2\,\frac{yL}{L+\log y}.
\end{equation}
\end{lemma}
\begin{proof}
If \(t=p_1^{a_1}\cdots p_k^{a_k}\in\cC(w,T)\) and
\(t_j=p_1^{a_1}\cdots p_j^{a_j}\), then
\(p_j\le T\sigma(t_{j-1})+1\le T\theta(t_{j-1})\) for all \(j\). So \(t\)
belongs to the set \(\B_{T\theta}\) of \eqref{eq:PWcor}. We apply that
estimate with \(\alpha=1\) and \(z=T\), with the present \(y\) as the
bound for \(n\) and with \(\max(y,2)\) as the bound for the largest prime
factor, which is no restriction. It gives
\(S(y)\ll y\log(2T)/\log(2y)\). Trivially
\[
 S(y)\le\sum_{n\le y}\frac{\sigma(n)}{n}
 =\sum_{d\le y}\frac1d\Bigl\lfloor\frac yd\Bigr\rfloor\le\zeta(2)\,y .
\]
Since \(\min(1,a/b)\le2a/(a+b)\) for \(a,b>0\), and since
\(\log(2T)\le2L\) and \(\log(4Ty)\ge L+\log y\), the lemma follows.
\end{proof}

The condition \(P^-(t)>w\) is not used in this proof, so the bound
\eqref{eq:B} does not reflect the fact that the elements of \(\cC(w,T)\)
have no prime factors up to \(w\). This is harmless for upper bounds in
the normalisation \(1/\log T\). Since \(b_t\ge1\), the numbers \(N(y)\) and \(|D(y)|\) are at
most \(S(y)\). For \(T\ge2\), \(w\ge2\) and \(y\ge1\) we have, with a
constant \(K_3\),
\begin{align}
 |D(y)|\le N(y)&\le K_2\,\frac{yL}{L+\log y},\label{eq:B2}\\
 \sum_{t\in\cC,\ t\le y}\frac{\sigma(t)}{\log(Tt)}
 &\le K_2\,\frac{y^2L}{(L+\log y)^2},\label{eq:B3}\\
 \sum_{t\in\cC,\ t\le y}\frac{b_t\log^2(Tt)}{t}
 &\le K_3\,L\,(L+\log y)^2 .\label{eq:B4}
\end{align}
For \eqref{eq:B3} write \(\sigma(t)/\log(Tt)=b_t\,g(t)\) with
\(g(t)=t/\log(Tt)\). Let \(y\ge2\). We have \(g(1)\le g(2)\), which is the
inequality \(T\ge2\), and \(g\) is increasing on \([2,\infty)\), because
\(g'(t)\ge0\) when \(Tt\ge\eu\). So \(g(t)\le g(y)\) for the integers
\(t\le y\), and the sum is at most \(g(y)S(y)\). For \(1\le y<2\) the sum
is its term \(t=1\), which equals
\(1/L\le4L/(L+\log2)^2\le4y^2L/(L+\log y)^2\). For \eqref{eq:B4} put
\(h(t)=\log^2(Tt)/t\). Then \(-h'(t)\le\log^2(Tt)/t^2\), and by partial
summation the sum equals
\begin{align*}
 S(y)h(y)-\int_1^yS(v)h'(v)\dd v
 &\le K_2L(L+\log y)+K_2L\int_1^y(L+\log v)\frac{\dd v}{v}\\
 &\le K_2L(L+\log y)+K_2L(L+\log y)^2 .
\end{align*}
Since \(L+\log y\ge\log2\), this gives \eqref{eq:B4}.

\subsection{Inserting the sifted sums}
From now on let \(T\ge2\) and \(T+1\ge w\ge2\). For \(X\ge1\) put
\[
 \beta(X)=\frac{D(X)}{X},\qquad L=\log T,\qquad\cL=\log(TX),\qquad
 Z=\sqrt{X/T}.
\]
For the \(t\) in the sum of \eqref{eq:functional} we have \(Tt^2<X\), so
\(t<Z\) and \(X/t>\sqrt{TX}\). Thus
\begin{equation}\label{eq:Z}
 \log(X/t)>\tfrac12\cL\quad(t<Z),\qquad L+\log Z=\tfrac12\cL,\qquad
 TZ^2=X .
\end{equation}
For \(t\in\cC\) with \(t\theta_t\le X\) we apply \eqref{eq:sifted} with
\(X/t\) in place of \(X\) and with \(y=\theta_t\). The condition
\(2\le\theta_t\le X/t\) holds, and
\(u_t:=\log(X/t)/\ell_t\ge1\), where the value \(u_t=1\) is allowed. This
gives
\[
 \Phi(X/t,\theta_t)-1=\frac{X}{t}\cdot\frac{\omega(u_t)}{\ell_t}
 +O\Bigl(\frac{\theta_t}{\ell_t}
 +\frac Xt\cdot\frac{\ell_t^2}{\log^4(X/t)}
 +\frac{X/t}{\log^{10}(3X/t)}\Bigr).
\]
If \(X<T+1\), there is no such \(t\), because
\(t\theta_t\ge\theta_1=T+1\) for all \(t\ge1\). Let \(X\ge T+1\). Then
\(Z\ge1\), so that \eqref{eq:B3} and \eqref{eq:B4} apply with \(y=Z\), and
\(\sum_{t\le Z}1/t\le1+\log Z\).
We sum the three error terms over these \(t\) and divide by \(X\). First,
by \eqref{eq:elem}, \eqref{eq:B3} and \eqref{eq:Z},
\[
 \frac1X\sum_t\frac{\theta_t}{\ell_t}
 \le\frac{3T}{2X}\sum_{t\in\cC,\ t\le Z}\frac{\sigma(t)}{\log(Tt)}
 \le\frac{3T}{2X}\cdot\frac{K_2Z^2L}{(\cL/2)^2}=\frac{6K_2L}{\cL^2}.
\]
Second, by \eqref{eq:elem}, \eqref{eq:Z}, \eqref{eq:B4} and \(b_t\ge1\),
\[
 \sum_t\frac{\ell_t^2}{t\log^4(X/t)}
 \le\frac{144}{\cL^4}\sum_{t\in\cC,\ t\le Z}\frac{\log^2(Tt)}{t}
 \le\frac{36K_3L}{\cL^2}.
\]
Third, since \(\cL\ge L\ge\log2\),
\[
 \sum_t\frac{1}{t\log^{10}(3X/t)}
 \le\Bigl(\frac{2}{\cL}\Bigr)^{10}(1+\log Z)\le\frac{2^{11}}{\cL^{9}}
 \le\frac{2^{11}}{(\log2)^{8}}\cdot\frac{L}{\cL^2}.
\]
Since \(\omega(u)=0\) for \(u<1\), the equation \eqref{eq:functional}
becomes, for all \(X\ge1\),
\begin{equation}\label{eq:beta1}
 \beta(X)=\frac{\Phi(X,w)}{X}-\sum_{t\in\cC}\frac{\lambda(t)}{t\,\ell_t}\,
 \omega\Bigl(\frac{\log(X/t)}{\ell_t}\Bigr)
 +O\Bigl(\frac{L}{\cL^2}\Bigr).
\end{equation}
For \(X<T+1\) the sum and the \(O\)-term are absent.

\subsection{Replacing \texorpdfstring{\(\theta_t\)}{theta} by
\texorpdfstring{\(Tt\)}{Tt}}
Write \(\xi_t=\log(X/t)\). We compare
\[
 \omega_t=\frac{\omega(\xi_t/\ell_t)}{\ell_t}\qquad\text{with}\qquad
 \omega_t^0=\frac{\omega(\xi_t/\ell_t^0)}{\ell_t^0},
\]
recalling that \(\ell_t^0<\ell_t\le\ell_t^0+b_t\) by \eqref{eq:elem}.

\emph{Case A:} \(\xi_t\ge\ell_t\). The function
\(\ell\mapsto\omega(\xi_t/\ell)/\ell\) is continuous and piecewise
continuously differentiable on \([\ell_t^0,\ell_t]\), where
\(\xi_t/\ell\ge1\). If the corner \(\xi_t/\ell=2\) lies in this interval,
we integrate the derivative across it. The derivative is
\(-(u\omega'(u)+\omega(u))/\ell^2\) with \(u=\xi_t/\ell\), and by
\eqref{eq:omegadecay} its modulus is at most
\(K_\omega u^{-4}/\ell^2=K_\omega\ell^2/\xi_t^4\le K_\omega\ell_t^2/\xi_t^4\).
In this case \(X/t\ge\theta_t>Tt\), so \(t<Z\) and \eqref{eq:Z} applies.
With \eqref{eq:elem} we get
\[
 |\omega_t-\omega_t^0|\le\frac{144K_\omega\,b_t\log^2(Tt)}{\cL^4},
\]
and by \eqref{eq:B4} the sum of \(|\omega_t-\omega_t^0|/t\) over the \(t\)
of this case is at most \(36K_\omega K_3L/\cL^2\).

\emph{Case B:} \(\xi_t<\ell_t^0\). Then \(\omega_t=\omega_t^0=0\).

\emph{Case C:} \(\ell_t^0\le\xi_t<\ell_t\). Then \(\omega_t=0\) and
\(|\omega_t^0|\le1/\ell_t^0\). The two inequalities say that \(t\le Z\) and
that \(X<t\theta_t\le\tfrac32Tt\sigma(t)\). So
\(1/t<\tfrac32T\sigma(t)/X\), and by \eqref{eq:B3} and \eqref{eq:Z}
\[
 \sum_{t\text{ in Case C}}\frac{1}{t\,\ell_t^0}
 \le\frac{3T}{2X}\sum_{t\in\cC,\ t\le Z}\frac{\sigma(t)}{\log(Tt)}
 \le\frac{6K_2L}{\cL^2}.
\]
The \(t\) of Case C are those for which \(\theta_t\) lies just above
\(X/t\). They are few because their weight \(\sigma(t)/X\) is summed by
Lemma~\ref{lem:B}.

Therefore, with
\[
 v(t)=\frac{\cL}{\log(Tt)}-1=\frac{\log(X/t)}{\log(Tt)},\qquad
 g_X(t)=\frac{\omega(v(t))}{t\log(Tt)},
\]
we have, for all \(X\ge1\),
\begin{equation}\label{eq:beta2}
 \beta(X)=\frac{\Phi(X,w)}{X}-\sum_{t\in\cC}\lambda(t)\,g_X(t)
 +O\Bigl(\frac{L}{\cL^2}\Bigr).
\end{equation}

\subsection{Summation by parts}
If \(X<T\), then \(v(t)<1\) for all \(t\ge1\), and the sum in
\eqref{eq:beta2} is empty. Let \(X\ge T\). The function \(g_X\) vanishes
for \(t>Z\), it is continuous and piecewise continuously differentiable on
\([1,Z]\), and \(g_X(Z)=\omega(1)/(Z\cL/2)=-2/(Z\cL)\). So
\[
 \sum_{t\in\cC}\lambda(t)\,g_X(t)=D(Z)\,g_X(Z)-\int_1^ZD(t)\,g_X'(t)\dd t .
\]
By \eqref{eq:B2} and \eqref{eq:Z}, \(|D(Z)g_X(Z)|\le4K_2L/\cL^2\). Write
\(\ell=\log(Tt)=\cL/(v+1)\) with \(v=v(t)\). Since
\(v'(t)=-(v+1)/(t\ell)\),
\[
 g_X'(t)=-\frac{1}{t^2\ell}
 \Bigl[\omega(v)\Bigl(1+\frac1\ell\Bigr)
 +\frac{(v+1)\,\omega'(v)}{\ell}\Bigr].
\]
By \eqref{eq:B2} we have \(|\beta(t)|\le K_2L/\ell\). By
\eqref{eq:omegadecay} and \(v\ge(v+1)/2\),
\[
 |\omega(v)|+(v+1)|\omega'(v)|\le2K_\omega v^{-4}
 \le32K_\omega\Bigl(\frac{\ell}{\cL}\Bigr)^4 .
\]
So the terms of \(-\int_1^ZD\,g_X'\) which carry the factor \(1/\ell\)
contribute at most
\[
 \int_1^Z\frac{K_2L}{\ell}\cdot32K_\omega\Bigl(\frac{\ell}{\cL}\Bigr)^4
 \frac{\dd t}{t\,\ell^2}
 \le32K_2K_\omega\,\frac{L}{\cL^4}\cdot\frac{\cL}{2}\,\log Z
 \le\frac{8K_2K_\omega L}{\cL^2}.
\]
Hence, for all \(X\ge1\),
\begin{equation}\label{eq:beta3}
 \beta(X)=\frac{\Phi(X,w)}{X}-\int_1^\infty\beta(t)\,
 \omega\Bigl(\frac{\cL}{\log(Tt)}-1\Bigr)\frac{\dd t}{t\log(Tt)}
 +O\Bigl(\frac{L}{\cL^2}\Bigr).
\end{equation}
For \(X<T\) the integrand vanishes, and \eqref{eq:beta3} is contained in
part (i) of Theorem~\ref{thm:completions}.

\subsection{The equation on a logarithmic scale}
Define the variables \(W\ge0\) and \(U\ge0\) by
\[
 \eu^W=\frac{\cL}{L}=\frac{\log(TX)}{\log T},\qquad
 \eu^U=\frac{\log(Tt)}{\log T}.
\]
So \(W\ge0\) corresponds to \(X\ge1\), with \(X=T^{\eu^W-1}\). Then
\(\dd t/(t\log(Tt))=\dd U\) and \(\cL/\log(Tt)-1=\eu^{W-U}-1\). Put
\[
 G(W)=\beta(X),\qquad Y_0(W)=\frac{\Phi(X,w)}{X},
\]
and recall \(M(x)=\omega(\eu^x-1)\), which vanishes on \([0,\log2)\).
Since \(L/\cL^2=\eu^{-2W}/L\), the equation \eqref{eq:beta3} reads
\begin{equation}\label{eq:volterra}
 G(W)=Y_0(W)-\int_0^WG(U)\,M(W-U)\dd U+E(W)\qquad(W\ge0),
\end{equation}
where the function \(E\) is defined by this equation and satisfies, for a
constant \(K_4\),
\begin{equation}\label{eq:Ebound}
 |E(W)|\le\frac{K_4\,\eu^{-2W}}{L}\quad(W\ge0),\qquad
 E(W)=0\quad(0\le W<\log2).
\end{equation}
The second assertion holds because \(W<\log2\) means \(X<T\). The
functions \(G\), \(Y_0\) and \(E\) are bounded and measurable, and
\(|G|\le1\) and \(|Y_0|\le1\). The equation \eqref{eq:volterra} has the
kernel of the equation \cite[(4.7)]{AqI} for the practical numbers. It
differs from that equation by the driving term \(Y_0\) and by the size
\(1/L=1/\log T\) of the error term. The constant \(K_4\) is built from
\(K_2\), \(K_3\), \(K_\omega\) and the constant of \eqref{eq:sifted}.

\section{Completions of a base: solution of the equation}\label{sec:solution}
We keep the notation of Section~\ref{sec:volterra}, with \(T\ge2\) and
\(T+1\ge w\ge2\).

\subsection{The driving term}
We show that, for a constant \(K_5\),
\begin{equation}\label{eq:driving}
 \int_0^\infty|Y_0(W)|\,\eu^{2W}\dd W
 =\frac{1}{L^2}\int_1^\infty|\Phi(X,w)|\,(L+\log X)\,\frac{\dd X}{X^2}
 \le\frac{K_5}{L}.
\end{equation}
The equality holds because \(\dd W=\dd X/(X\cL)\) and
\(\eu^{2W}=\cL^2/L^2\). On \(1\le X<w\) we have \(\Phi=1\), and
\(\int_1^w(L+\log X)\dd X/X^2\le L+1\). On \(X\ge w\) we use
\eqref{eq:sifted} with \(y=w\) and \(u=\log X/\log w\),
\[
 |\Phi(X,w)|\le1+\frac{X|\omega(u)|}{\log w}
 +K\Bigl(\frac{w}{\log w}+\frac{X}{u^4\log^2w}
 +\frac{X}{\log^{10}(3X)}\Bigr).
\]
We integrate term by term, using \(\log w\le\log(T+1)\le2L\) and
\(1\le L/\log2\). First,
\[
 \int_w^\infty\Bigl(1+\frac{Kw}{\log w}\Bigr)(L+\log X)\frac{\dd X}{X^2}
 =\Bigl(1+\frac{Kw}{\log w}\Bigr)\frac{L+\log w+1}{w}\ll L .
\]
Second, with \(\dd X/X=\log w\dd u\),
\[
 \int_w^\infty\frac{|\omega(u)|}{\log w}\,(L+\log X)\frac{\dd X}{X}
 =\int_1^\infty|\omega(u)|\,(L+u\log w)\dd u\ll L,
\]
because \(\int_1^\infty(1+u)|\omega(u)|\dd u\) is finite by
\eqref{eq:omegadecay}. Third,
\[
 \int_w^\infty\frac{L+\log X}{u^4\log^2w}\cdot\frac{\dd X}{X}
 =\frac{1}{\log w}\int_1^\infty\frac{L+u\log w}{u^4}\dd u\ll L,
 \qquad
 \int_w^\infty\frac{L+\log X}{\log^{10}(3X)}\cdot\frac{\dd X}{X}\ll L .
\]
This proves \eqref{eq:driving}. The range \(1\le X<w\), where
\(\Phi(X,w)=1\), contributes \(L+1-(L+\log w+1)/w\ge L/2\) to the integral
on the right of \eqref{eq:driving}. So the bound \(K_5/L\) is of the right
order.

\subsection{The expansion}
Let \(Y=Y_0+E\). By \eqref{eq:resolvent} the solution of
\eqref{eq:volterra} is \(G=Y-Y*H\). For \(z=-1\) and \(z=\rho_1\) put
\[
 \widehat Y(z)=\int_0^\infty Y(U)\,\eu^{-zU}\dd U .
\]
Both integrals converge absolutely, by \eqref{eq:driving} and
\eqref{eq:Ebound}. For \(z=\rho_1\) note that
\(|\eu^{-\rho_1U}|=\eu^{(1+\kappa)U}\) and \(1+\kappa<2\), and that the
contribution of \(E\) is at most
\((K_4/L)\int_0^\infty\eu^{-(1-\kappa)U}\dd U=K_4/((1-\kappa)L)\). Here
\(1/(1-\kappa)=283.08\ldots\) by \eqref{eq:kappa}. Inserting \eqref{eq:H}
into \(G=Y-Y*H\) and using that \(Y\) is real, we obtain
\begin{equation}\label{eq:Gexp}
 G(W)=Y_0(W)+\beta_1\,\eu^{-W}+\Re\bigl[c\,\eu^{\rho_1W}\bigr]+R_1(W),
 \qquad\beta_1:=\widehat Y(-1),\quad
 c:=\frac{2\widehat Y(\rho_1)}{F'(\rho_1)},
\end{equation}
where
\begin{align*}
 R_1(W)=E(W)&-\eu^{-W}\int_W^\infty Y(U)\,\eu^{U}\dd U
 -2\Re\Bigl[\frac{\eu^{\rho_1W}}{F'(\rho_1)}
 \int_W^\infty Y(U)\,\eu^{-\rho_1U}\dd U\Bigr]\\
 &-\int_0^WY(U)\,H_2(W-U)\dd U .
\end{align*}
We bound \(R_1\). Consider first the part \(Y_0\) of \(Y\). For
\(U\ge W\) we have \(\eu^{U-W}\le\eu^{2(U-W)}\) and
\(|\eu^{\rho_1(W-U)}|=\eu^{(1+\kappa)(U-W)}\le\eu^{2(U-W)}\). So by
\eqref{eq:driving} the two tail terms are together at most
\[
 \Bigl(1+\frac{2}{|F'(\rho_1)|}\Bigr)\eu^{-2W}
 \int_W^\infty|Y_0(U)|\,\eu^{2U}\dd U
 \le\Bigl(1+\frac{2}{|F'(\rho_1)|}\Bigr)\frac{K_5\,\eu^{-2W}}{L},
\]
and by \eqref{eq:H}
\[
 \int_0^W|Y_0(U)|\,|H_2(W-U)|\dd U
 \le K_H\,\eu^{-5W/2}\,\eu^{W/2}\int_0^W|Y_0(U)|\,\eu^{2U}\dd U
 \le\frac{K_HK_5\,\eu^{-2W}}{L}.
\]
For the part \(E\) of \(Y\) we use \eqref{eq:Ebound},
\begin{align*}
 \eu^{-W}\int_W^\infty|E(U)|\,\eu^{U}\dd U
 &\le\frac{K_4\,\eu^{-2W}}{L},\qquad
 \eu^{-(1+\kappa)W}\int_W^\infty|E(U)|\,\eu^{(1+\kappa)U}\dd U
 \le\frac{K_4\,\eu^{-2W}}{(1-\kappa)L},\\
 \int_0^W|E(U)|\,|H_2(W-U)|\dd U
 &\le\frac{2K_HK_4\,\eu^{-2W}}{L}.
\end{align*}
Altogether, with a constant \(K_6\),
\begin{equation}\label{eq:R1}
 |R_1(W)|\le\frac{K_6\,\eu^{-2W}}{L}\quad(W\ge0),\qquad
 |c|\le\frac{2}{|F'(\rho_1)|}\Bigl(K_5+\frac{K_4}{1-\kappa}\Bigr)\frac1L,
 \qquad|\beta_1|\le\frac{K_5+K_4}{L}.
\end{equation}
The small number \(1-\kappa\) enters only through the absolute constant
\(1/(1-\kappa)\), as in \cite[Proposition 5.2]{AqI}.

\subsection{The coefficient \texorpdfstring{\(\beta_1\)}{beta1} vanishes}
\begin{proposition}\label{prop:beta1}
For every pair \((w,T)\) with \(T\ge2\) and \(T+1\ge w\ge2\) we have
\(\beta_1=0\).
\end{proposition}
\begin{proof}
Fix \(w\) and \(T\). In this proof the implied constants may depend on
\(w\) and \(T\). No uniformity is needed, because \(\beta_1\) is a number
attached to the pair \((w,T)\) by \eqref{eq:Gexp}, and the claim is that
this number is zero. By \eqref{eq:Gexp} and \eqref{eq:R1}, and since
\(\eu^{-W}=L/\log(Tt)\) at \(X=t\),
\begin{equation}\label{eq:betasplit}
 \beta(t)=\frac{\Phi(t,w)}{t}+\frac{\beta_1L}{\log(Tt)}+r(t),\qquad
 r(t)\ll\bigl(\log(Tt)\bigr)^{-3/2}\qquad(t\ge1).
\end{equation}
Let \(0<\eta\le1\). By Lemma~\ref{lem:A} and absolute convergence,
\[
 \prod_{p>w}\bigl(1+p^{-1-\eta}\bigr)^{-1}
 =\sum_{m\ge1,\ P^-(m)>w}\frac{\lambda(m)}{m^{1+\eta}}
 =\sum_{t\in\cC}\frac{\lambda(t)}{t^{1+\eta}}
 \prod_{p>\theta_t}\bigl(1+p^{-1-\eta}\bigr)^{-1}.
\]
We multiply by \(\prod_{p>w}(1+p^{-1-\eta})\), which is finite and not
zero, and recall that \(\theta_t\ge T+1\ge w\). This gives
\begin{equation}\label{eq:dirichlet}
 1=\sum_{t\in\cC}\frac{\lambda(t)}{t^{1+\eta}}\,P(\theta_t),\qquad
 P(y):=\prod_{w<p\le y}\bigl(1+p^{-1-\eta}\bigr),
\end{equation}
where \(P(y)=1\) for \(y<w\).

\emph{Step 1.} We replace \(\theta_t\) by \(Tt\) in \eqref{eq:dirichlet}.
We have
\[
 0\le P(\theta_t)-P(Tt)
 \le P(Tt)\Bigl(\exp\Bigl(\sum_{Tt<p\le\theta_t}\frac1p\Bigr)-1\Bigr).
\]
Since \(\theta_t\le Tt(\tfrac32+\log t)\), the estimate \eqref{eq:mertens}
gives
\(\sum_{Tt<p\le\theta_t}1/p\ll(1+\log(\tfrac32+\log t))/\log(Tt)\), which
is bounded, and \(P(Tt)\ll\log(3Tt)\) uniformly in \(\eta\). So
\(P(\theta_t)-P(Tt)\ll1+\log(\tfrac32+\log t)\). By \eqref{eq:B2} we have
\(N(y)\ll y/\log(\eu y)\) for \(y\ge1\). Summing over the \(t\) with
\(\eu^k<t\le\eu^{k+1}\), and treating \(t=1\) separately, we find that the
change in \eqref{eq:dirichlet} is
\[
 \ll\sum_{t\in\cC}\frac{1+\log(\tfrac32+\log t)}{t^{1+\eta}}
 \ll1+\sum_{k\ge0}\frac{(1+\log(k+3))\,\eu^{-k\eta}}{k+2}
 \ll\log^2(2/\eta).
\]

\emph{Step 2.} Put \(\psi(t)=t^{-1-\eta}P(Tt)\) for \(t\ge1\). This
function is right-continuous. Its jumps are at the points \(t=p/T\ge1\)
with \(p>w\), and the jump at such a point is
\((p/T)^{-1-\eta}\,p^{-1-\eta}P(p^-)\). The function \(D\) is
right-continuous, \(D(1^-)=0\), and \(D(y)\psi(y)\to0\) as
\(y\to\infty\). Integration by parts pairs each jump of \(\psi\) with the
left limit of \(D\), so
\begin{equation}\label{eq:stieltjes}
 \sum_{t\in\cC}\lambda(t)\,\psi(t)
 =(1+\eta)\int_1^\infty\beta(t)\,t^{-1-\eta}P(Tt)\dd t
 -\sum_{p>w,\ p\ge T}D\bigl((p/T)^-\bigr)
 \Bigl(\frac pT\Bigr)^{-1-\eta}p^{-1-\eta}P(p^-).
\end{equation}
Here \(|D(t^-)|\ll t/\log(\eu t)\), \(P(p^-)\ll\log p\), and
\(\log p\le(1+\log T)\log(\eu p/T)\) for \(p\ge T\). So the last sum in
\eqref{eq:stieltjes} is \(\ll\sum_pp^{-1-\eta}\ll\log(2/\eta)\).

\emph{Step 3.} We insert \eqref{eq:betasplit} into the integral in
\eqref{eq:stieltjes}. By \eqref{eq:sifted} and \eqref{eq:omegadecay} we
have \(|\Phi(t,w)|/t\ll\log^{-4}(3t)+1/t\) for \(t\ge1\). With
\(P(Tt)\ll\log(3Tt)\) this shows that the contribution of the first term
of \eqref{eq:betasplit} is \(O(1)\), uniformly in \(\eta\). The
contribution of \(r\) is
\[
 \ll\int_1^\infty t^{-1-\eta}(\log3t)^{-1/2}\dd t\ll\eta^{-1/2}.
\]
The contribution of the middle term is \(\beta_1L(1+\eta)I(\eta)\), where
\[
 I(\eta)=\int_1^\infty t^{-1-\eta}P(Tt)\,\frac{\dd t}{\log(Tt)} .
\]
For \(y\le\eu^{1/\eta}\) we have, by \eqref{eq:mertens},
\[
 \sum_{p\le y}\bigl(p^{-1}-p^{-1-\eta}\bigr)
 \le\eta\sum_{p\le y}\frac{\log p}{p}\le1+K\eta .
\]
Since \(\log(1+a)-\log(1+b)\le a-b\) for \(a\ge b\ge0\), this gives
\(P(y)\ge\eu^{-1-K}\prod_{w<p\le y}(1+1/p)\), which is at least a positive
constant times \(\log y\) for \(y\ge y_0(w)\). Also \(t^{-\eta}\ge1/\eu\)
for \(t\le\eu^{1/\eta}\). Integrating over the \(t\) with
\(y_0(w)\le Tt\le\eu^{1/\eta}\) we get \(I(\eta)\gg1/\eta\) for all
sufficiently small \(\eta\).

Altogether \eqref{eq:dirichlet} becomes
\[
 1=\beta_1L(1+\eta)\,I(\eta)+O\bigl(\eta^{-1/2}+\log^2(2/\eta)\bigr),
\]
where \(I(\eta)\gg1/\eta\). Letting \(\eta\to0\) we get \(\beta_1=0\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:completions}}
Part (i) was proved in Section~\ref{sec:volterra}. For (ii) we combine
\eqref{eq:Gexp}, \eqref{eq:R1} and Proposition~\ref{prop:beta1}. They give
\(G(W)=Y_0(W)+\Re[c\,\eu^{\rho_1W}]+R_1(W)\) for \(W\ge0\). We multiply by
\(X\) and recall that \(\eu^W=\cL/L\) and \(\eu^{-2W}/L=L/\cL^2\). Thus
\[
 D(X)=\Phi(X,w)+X\,\Re\Bigl[c\Bigl(\frac{\cL}{L}\Bigr)^{\rho_1}\Bigr]
 +XR_1,\qquad|XR_1|\le K_6\,\frac{XL}{\cL^2},
\]
and the bound for \(c\) is contained in \eqref{eq:R1}.

For (iii) let \(X\ge T\). Then \(\log X\ge L\), \(\cL\le2\log X\) and
\(\log w\le2L\). So \(XL/\cL^2\ge XL/(4\log^2X)\). If \(X<w\), which is
possible only when \(T\le X<w\le T+1\), then \(\Phi(X,w)=1\). If
\(X\ge w\), then by \eqref{eq:sifted} and \eqref{eq:omegadecay}
\[
 |\Phi(X,w)|\le1+K_\omega\frac{X\log^3w}{\log^4X}
 +K\Bigl(\frac{w}{\log w}+\frac{X\log^2w}{\log^4X}
 +\frac{X}{\log^{10}(3X)}\Bigr).
\]
We compare each term with \(XL/\cL^2\). First,
\(X\log^3w/\log^4X\le8LX/\log^2X\le32XL/\cL^2\). Second,
\(X\log^2w/\log^4X\le4X/\log^2X\le(16/\log2)XL/\cL^2\). Third,
\(X/\log^{10}(3X)\ll XL/\cL^2\). Fourth, the function \(t/\log^2t\) is
bounded below on \([2,\eu^2]\) and increasing for \(t\ge\eu^2\), so
\(X/\log^2X\gg T/\log^2T\) for \(X\ge T\ge2\). Since \(w\le T+1\), this
gives \(1+Kw/\log w\ll T/\log T\ll LX/\log^2X\ll XL/\cL^2\). The same
bound covers the case \(X<w\). So there is a constant \(K_7\) with
\begin{equation}\label{eq:Philarge}
 |\Phi(X,w)|\le K_7\,\frac{XL}{\cL^2}\qquad(X\ge T),
\end{equation}
and (ii) gives \(D(X)=X\Re[c(\cL/L)^{\rho_1}]+O(XL/\cL^2)\) for
\(X\ge T\). Finally
\[
 \Bigl|Xc\Bigl(\frac{\cL}{L}\Bigr)^{\rho_1}\Bigr|
 \ll\frac XL\Bigl(\frac{L}{\cL}\Bigr)^{1+\kappa},\qquad
 \frac{XL}{\cL^2}=\frac XL\Bigl(\frac{L}{\cL}\Bigr)^{2}
 \le\frac XL\Bigl(\frac{L}{\cL}\Bigr)^{1+\kappa}.
\]
This proves (iii). The assertions on the cases \(T+1<w\) and
\(1\le T<2\), and the assertions on bases, follow from
Lemma~\ref{lem:base}. Note that a practical number \(s\ge2\) is even, so
that \(\sigma(s)\ge3\). The theorem holds with \(K_0\) equal to the sum
of the constants which occurred in (ii) and (iii). \qed

\subsection{Proof of Theorem~\ref{thm:summed}}
Let \(2\le w\le x\) and \(u=\log x/\log w\ge1\). Recall the notation
\(B(y,w)\) of \eqref{eq:PWsmooth} for the number of practical \(s\le y\)
with \(P^+(s)\le w\). By \eqref{eq:PWsmooth} and \eqref{eq:PWall} there is
a constant \(K_8\) with
\begin{equation}\label{eq:K8}
 B(y,w)\le K_8\,\frac{y}{\log y}\exp\Bigl(-\frac{\log y}{3\log w}\Bigr),
 \qquad B(y)\le K_8\,\frac{y}{\log y}\qquad(y\ge2).
\end{equation}
Let \(\Sigma\) denote the left side of \eqref{eq:summed}. By
Lemma~\ref{lem:base}(c) and \(|D_{s,w}|\le N_{s,w}\) we have
\(\Sigma\le B(x)\ll x/\log x\). This proves the theorem when \(w>\sqrt x\),
since then \((\log w/\log x)^{\kappa}\ge2^{-\kappa}\). It also proves the
theorem when \(x<10^6\), since then \(\Sigma\le10^6\) and the right side
of \eqref{eq:summed} is bounded below by a positive constant times
\(K_0'\).

Assume now that \(x\ge10^6\) and \(w\le\sqrt x\). We split the practical
numbers \(s\le x\) with \(P^+(s)\le w\) into three classes, writing
\(T=\sigma(s)\).

\emph{The class \(\cS_1\):} \(s=1\), or \(T+1<w\). Then \(\cC_w(s)=\{1\}\)
by Lemma~\ref{lem:base}, so \(|D_{s,w}(x/s)|=1\). Also \(s\le T<w\). So
the contribution of this class is at most
\(w\le\sqrt x\ll x(\log w)^{\kappa}/(\log x)^{1+\kappa}\).

\emph{The class \(\cS_2\):} \(s\notin\cS_1\) and \(x/s<T\). By
Theorem~\ref{thm:completions}(i), \(D_{s,w}(x/s)=\Phi(x/s,w)\). Since
\(x/s<\sigma(s)\le s(1+\log s)\) by \eqref{eq:sigma}, we have
\[
 s>s_0:=\sqrt{\frac{x}{1+\log x}}\ge x^{2/5},
\]
where the last inequality holds for \(x\ge10^6\). By
\eqref{eq:Phitrivial} the contribution of this class is at most
\[
 \frac{K_1x}{\log w}\sum_{s_0<s\le x}\frac1s+B(x,w),
\]
where \(s\) runs over the practical numbers with \(P^+(s)\le w\). By
partial summation and \eqref{eq:K8},
\[
 \sum_{s_0<s\le x}\frac1s\le\frac{B(x,w)}{x}
 +\int_{s_0}^{x}B(y,w)\frac{\dd y}{y^2}
 \le\frac{K_8\,\eu^{-u/3}}{\log x}+K_8\,\eu^{-2u/15}\log\frac52 .
\]
For the integral we used
\(\exp(-\log y/(3\log w))\le\eu^{-2u/15}\) for \(y\ge s_0\) and
\(\int_{s_0}^x\dd y/(y\log y)=\log(\log x/\log s_0)\le\log(5/2)\). Since
\(x/\log w=u\,x/\log x\) and \(1/\log w\le1/\log2\), the contribution of
this class is
\[
 \ll\frac{x}{\log x}\bigl(u\,\eu^{-2u/15}+\eu^{-u/3}\bigr)
 \ll\frac{x}{\log x}\,u^{-\kappa}.
\]

\emph{The class \(\cS_3\):} \(s\notin\cS_1\) and \(x/s\ge T\). Here
\(s\ge2\), so \(T\ge3\) and \(T+1\ge w\), and
Theorem~\ref{thm:completions}(iii) applies with \(X=x/s\). Since
\(T\ge s\) we have \(\log(Tx/s)\ge\log x\), and \(\log T\le2\log s\) by
\eqref{eq:sigma}. So
\[
 \bigl|D_{s,w}(x/s)\bigr|
 \le K_0\,\frac xs\cdot\frac{(\log T)^{\kappa}}{(\log(Tx/s))^{1+\kappa}}
 \le K_0\,\frac{x}{s}\cdot\frac{(2\log s)^{\kappa}}{(\log x)^{1+\kappa}}.
\]
Let \(f(y)=(\log y)^{\kappa}/y\). Then
\(|f'(y)|\le\tfrac52(\log y)^{\kappa}/y^2\) for \(y\ge2\), and by partial
summation and \eqref{eq:K8}
\[
 \sum_{2\le s\le x}f(s)\le f(x)B(x,w)+\int_2^xB(y,w)\,|f'(y)|\dd y
 \ll1+\int_{\log2}^\infty v^{\kappa-1}\,\eu^{-v/(3\log w)}\dd v
 \ll(\log w)^{\kappa},
\]
where again \(s\) runs over the practical numbers with \(P^+(s)\le w\).
So the contribution of this class is
\(\ll x(\log w)^{\kappa}/(\log x)^{1+\kappa}\).

Since \((x/\log x)u^{-\kappa}=x(\log w)^{\kappa}/(\log x)^{1+\kappa}\), the
three classes together give \eqref{eq:summed}. \qed

\medskip
The size of the bound comes from the class \(\cS_3\), and within it from
the bases for which \(\log\sigma(s)\) is of the order of \(\log w\).

\subsection{Two supplements}
The results of this subsection are not used in the rest of the paper.
The first is a form of Theorems~\ref{thm:completions}
and~\ref{thm:summed} for the completions in an interval
\((X,(1+\eta)X]\).

\begin{corollary}\label{cor:dyadic}
\begin{enumerate}
\item[\textup{(a)}] Let \(w\), \(T\) and \(c=c_{w,T}\) be as in
Theorem~\ref{thm:completions}. For \(X\ge T\) and \(0<\eta\le1\),
\[
 \sum_{\substack{t\in\cC(w,T)\\X<t\le(1+\eta)X}}\lambda(t)
 =\eta X\,\Re\Bigl[c\Bigl(\frac{\cL}{L}\Bigr)^{\rho_1}\Bigr]
 +O\Bigl(\frac{XL}{\cL^2}\Bigr),
\]
with an absolute implied constant.
\item[\textup{(b)}] For \(2\le w\le x\) and \(0<\eta\le1\),
\[
 \sum_{\substack{s\in\B,\ s\le x\\P^+(s)\le w}}
 \Bigl|\sum_{\substack{t\in\cC_w(s)\\x/((1+\eta)s)<t\le x/s}}\lambda(t)\Bigr|
 \ll\frac{x\,(\log w)^{\kappa}}{(\log x)^{1+\kappa}}.
\]
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Let \(X'=(1+\eta)X\), and let \(W\) and \(W'\) be the values of the
variable of \eqref{eq:volterra} at \(X\) and \(X'\). By
Theorem~\ref{thm:completions}(ii) at \(X\) and at \(X'\), and by
\eqref{eq:Philarge} for the two values of \(\Phi\),
\[
 D(X')-D(X)=X'\,\Re\bigl[c\,\eu^{\rho_1W'}\bigr]
 -X\,\Re\bigl[c\,\eu^{\rho_1W}\bigr]+O\Bigl(\frac{XL}{\cL^2}\Bigr).
\]
The difference of the two main terms is
\(\eta X\Re[c\,\eu^{\rho_1W}]+X'\Re[c(\eu^{\rho_1W'}-\eu^{\rho_1W})]\). Now
\(0\le W'-W=\log(1+\log(1+\eta)/\cL)\le\eta/\cL\), and
\(|\eu^{\rho_1W'}-\eu^{\rho_1W}|\le|\rho_1|(W'-W)\,\eu^{\Re\rho_1W}\). With
\(|c|\le K_0/L\) and \(\eu^{\Re\rho_1W}=(L/\cL)^{1+\kappa}\) the second
term is
\[
 \ll\frac XL\Bigl(\frac{L}{\cL}\Bigr)^{1+\kappa}\frac{1}{\cL}
 =\frac{XL}{\cL^2}\cdot\frac{1}{L}\Bigl(\frac{L}{\cL}\Bigr)^{\kappa}
 \ll\frac{XL}{\cL^2}.
\]
(b) The inner sum is \(D_{s,w}(x/s)-D_{s,w}(x'/s)\) with
\(x'=x/(1+\eta)\), and \(D_{s,w}(X)=0\) for \(X<1\). So the left side is
at most the sum of the left sides of \eqref{eq:summed} at \(x\) and at
\(x'\). If \(x'\ge w\), Theorem~\ref{thm:summed} applies to both, and
\(x'\ge\max(2,x/2)\ge\sqrt x\), so that \(\log x'\ge\tfrac12\log x\). If
\(x'<w\), then \(w\ge\max(2,x/2)\ge\sqrt x\), the sum at \(x'\) is at most
\(B(x)\ll x/\log x\) by Lemma~\ref{lem:base}(c), and this is
\(\ll x(\log w)^{\kappa}/(\log x)^{1+\kappa}\) because
\(\log w\ge\tfrac12\log x\).
\end{proof}

The error term in (a) is not proportional to \(\eta\). So (a) has content
only when \(\eta\) is not small compared with \((L/\cL)^{1-\kappa}\), in
practice for \(\eta\) of order \(1\). We do not prove a version for short
intervals (Section~\ref{sec:remarks}).

The second supplement concerns the driving term \(Y_0\). Its transform
vanishes at \(-1\), and at \(\rho_1\) it is smaller than the bound
\eqref{eq:R1} for \(c\) when \(\log T/\log w\) is large.

\begin{proposition}\label{prop:E}
Let \(T\ge2\) and \(T+1\ge w\ge2\), and put
\(\widehat{Y_0}(z)=\int_0^\infty Y_0(W)\,\eu^{-zW}\dd W\) and
\(\widehat E(z)=\int_0^\infty E(W)\,\eu^{-zW}\dd W\) for \(z=-1\) and
\(z=\rho_1\). Then
\[
 \widehat{Y_0}(-1)=0,\qquad
 \bigl|\widehat{Y_0}(\rho_1)\bigr|\ll\frac{\log(2w)}{\log^2T}.
\]
Hence \(\widehat E(-1)=0\) and
\[
 c_{w,T}=\frac{2\widehat E(\rho_1)}{F'(\rho_1)}
 +O\Bigl(\frac{\log(2w)}{\log^2T}\Bigr).
\]
\end{proposition}
\begin{proof}
By the substitution of \eqref{eq:driving},
\[
 \widehat{Y_0}(z)=\frac1L\int_1^\infty\Phi(X,w)
 \Bigl(\frac{\cL}{L}\Bigr)^{-z-1}\frac{\dd X}{X^2}.
\]
At \(z=-1\) this is \((1/L)\int_1^\infty\Phi(X,w)\dd X/X^2\). For real
\(\varsigma>1\),
\[
 \int_1^\infty\Phi(X,w)\,X^{-1-\varsigma}\dd X
 =\frac1\varsigma\sum_{m\ge1,\ P^-(m)>w}\frac{\lambda(m)}{m^{\varsigma}}
 =\frac1\varsigma\prod_{p>w}\bigl(1+p^{-\varsigma}\bigr)^{-1},
\]
which tends to \(0\) as \(\varsigma\to1\), because the product over
\(p>w\) of \(1+1/p\) diverges. By \eqref{eq:sifted} and
\eqref{eq:omegadecay} we have
\(|\Phi(X,w)|/X\ll_w\log^{-4}(3X)+1/X\) for \(X\ge1\). So dominated
convergence gives \(\int_1^\infty\Phi(X,w)\dd X/X^2=0\), that is,
\(\widehat{Y_0}(-1)=0\). Consequently
\[
 \widehat{Y_0}(\rho_1)=\frac1L\int_1^\infty\Phi(X,w)
 \Bigl[\Bigl(1+\frac{\log X}{L}\Bigr)^{a}-1\Bigr]\frac{\dd X}{X^2},
 \qquad a:=-\rho_1-1 .
\]
Since \(\Re a=\kappa<1\), we have
\(|(1+y)^a-1|\le|a|\int_0^y(1+v)^{\kappa-1}\dd v\le|a|y\) for \(y\ge0\).
So
\[
 \bigl|\widehat{Y_0}(\rho_1)\bigr|
 \le\frac{|a|}{L^2}\int_1^\infty|\Phi(X,w)|\log X\,\frac{\dd X}{X^2}.
\]
The part \(X<w\) of this integral is at most \(1\). On \(X\ge w\) the
terms of \eqref{eq:sifted} give, with \(u=\log X/\log w\),
\[
 \Bigl(1+\frac{Kw}{\log w}\Bigr)\frac{\log w+1}{w}
 +\log w\int_1^\infty u\,|\omega(u)|\dd u+K\int_1^\infty\frac{\dd u}{u^3}
 +K\int_w^\infty\frac{\dd X}{X\log^{9}(3X)}\ll\log(2w).
\]
This proves the bound for \(\widehat{Y_0}(\rho_1)\). Finally
\(\widehat Y=\widehat{Y_0}+\widehat E\) at both points. At \(-1\) this
gives \(\widehat E(-1)=\beta_1-0=0\) by Proposition~\ref{prop:beta1}, and
at \(\rho_1\) it gives the formula for
\(c=2\widehat Y(\rho_1)/F'(\rho_1)\).
\end{proof}

When \(\log T/\log w\) is large, the bound for \(\widehat{Y_0}(\rho_1)\)
is small against the bound \(K_0/\log T\) for \(c\). In that range
Proposition~\ref{prop:E} says that \(c_{w,T}\) is equal to
\(2\widehat E(\rho_1)/F'(\rho_1)\) up to an error
\(O(\log(2w)/\log^2T)\). The function \(E\) collects the error terms of
Section~\ref{sec:volterra}, which come from the lower order terms
of \eqref{eq:sifted}, from the difference between \(\theta_t\) and \(Tt\),
and from the summation by parts, and the constant \(c_1\) of
\cite[Theorem 1]{AqI} is given in the same way by the transform of the
corresponding error term. We have no lower bound for
\(\widehat E(\rho_1)\), which may vanish or be smaller than this error.
When \(\log T/\log w\) is bounded, we have only the upper bounds
\(O(1/\log T)\) for \(\widehat{Y_0}(\rho_1)\) and for
\(\widehat E(\rho_1)\), and Proposition~\ref{prop:E} does not separate the
two parts.

\section{The sequence, its model, and visible functions}\label{sec:typeI}
From here on \(h\) is a fixed odd integer, \(a\) and \(a^\circ\) are the
sequences \eqref{eq:aa}, and \(x\ge|h|+3\) is a real number. The constants
\(K\) and the constants implied by \(O\) and \(\ll\) may depend on \(h\).

\subsection{The model in arithmetic progressions}
For integers \(k\ge1\) put
\[
 g(k)=\begin{cases}1/\varphi(k)&\text{if }\gcd(k,h)=1,\\
 0&\text{otherwise.}\end{cases}
\]

\begin{lemma}\label{lem:level}
For all integers \(k\ge1\) and all real \(y\ge1\),
\begin{equation}\label{eq:level}
 \sum_{n\le y,\ k\mid n}\Sing_h(n)=g(k)\,y+O(\log2y).
\end{equation}
\end{lemma}
\begin{proof}
If \(\gcd(k,h)>1\), every term vanishes. Let \(\gcd(k,h)=1\). For even
\(n\) with \(\gcd(n,h)=1\) we have, by \eqref{eq:sing},
\[
 \Sing_h(n)=\Sing_h(2)\prod_{p\mid n,\ p\nmid2h}\Bigl(1+\frac{1}{p-2}\Bigr)
 =\Sing_h(2)\sum_{e\mid n,\ \gcd(e,2h)=1}\frac{\mu^2(e)}{\varphi_2(e)} .
\]
For a positive integer \(d\) coprime to \(h\), the number of \(n\le y\)
with \(d\mid n\) and \(\gcd(n,h)=1\) is
\[
 \sum_{f\mid\rad(h)}\mu(f)\Bigl\lfloor\frac{y}{df}\Bigr\rfloor
 =\frac yd\cdot\frac{\varphi(\rad(h))}{\rad(h)}+O\bigl(2^{\nu(|h|)}\bigr).
\]
We apply this with \(d\) equal to the least common multiple \([2,k,e]\).
The left side of \eqref{eq:level} becomes
\begin{equation}\label{eq:levelproof}
 \Sing_h(2)\,\frac{\varphi(\rad(h))}{\rad(h)}\,y
 \sum_{\substack{e\le y\\ \gcd(e,2h)=1}}\frac{\mu^2(e)}{\varphi_2(e)\,[2,k,e]}
 +O\Bigl(\sum_{\substack{e\le y\\ \gcd(e,2h)=1}}\frac{\mu^2(e)}{\varphi_2(e)}\Bigr).
\end{equation}
To bound the \(O\)-term and the tail of the series, put
\(b(e)=e/\varphi_2(e)=\prod_{p\mid e}(1+2/(p-2))\) if \(e\) is squarefree
and \(\gcd(e,2h)=1\), and \(b(e)=0\) otherwise. Expanding the product we get,
for \(t\ge1\),
\[
 \sum_{e\le t}b(e)
 \le t\sum_{f\text{ odd}}\frac{\mu^2(f)\,2^{\nu(f)}}{f\,\varphi_2(f)}
 =t\prod_{p>2}\Bigl(1+\frac{2}{p(p-2)}\Bigr)\ll t .
\]
By partial summation,
\[
 \sum_{\substack{e\le y\\ \gcd(e,2h)=1}}\frac{\mu^2(e)}{\varphi_2(e)}
 =\sum_{e\le y}\frac{b(e)}{e}\ll\log2y,\qquad
 y\sum_{\substack{e>y\\ \gcd(e,2h)=1}}\frac{\mu^2(e)}{e\,\varphi_2(e)}
 =y\sum_{e>y}\frac{b(e)}{e^2}\ll1 .
\]
Without the factor \(\mu^2(e)\) the second estimate would fail in
general, since \(\varphi_2(e)=3\) for all the numbers \(e=3^i5^j\) with
\(i,j\ge1\). By the first estimate the \(O\)-term of
\eqref{eq:levelproof} is \(\ll\log2y\). Since \(1/[2,k,e]\le1/e\), the
second estimate shows that extending the sum in the main term to all
\(e\) changes \eqref{eq:levelproof} by \(O(1)\).

It remains to evaluate the complete series. With \(k_2=[2,k]\) it equals
\[
 \frac{1}{k_2}\prod_{p\nmid2h}
 \Bigl(1+\frac{\gcd(p,k_2)}{p(p-2)}\Bigr),
\]
and the factor at \(p\) is \((p-1)/(p-2)\) if \(p\mid k\), and
\((p-1)^2/(p(p-2))\) otherwise. We multiply by
\(\Sing_h(2)=2C_2\prod_{p\mid h}(p-1)/(p-2)\) and by
\(\varphi(\rad(h))/\rad(h)\) and collect the primes. Each prime
\(p\mid h\) contributes
\[
 \frac{p(p-2)}{(p-1)^2}\cdot\frac{p-1}{p-2}\cdot\frac{p-1}{p}=1 ,
\]
each odd prime \(p\nmid hk\) contributes \(1\), and each odd prime
\(p\mid k\) contributes \(p/(p-1)\). The factor \(2\) of \(\Sing_h(2)\)
and the factor \(1/k_2\) give \(2/k\) if \(k\) is even and \(1/k\) if
\(k\) is odd. So the main term is \(y/\varphi(k)\).
\end{proof}

For an interval \(I\) of positive real numbers we write
\(\int_I^{*}\) for the integral over the \(t\in I\) with \(t+h\ge3\). For
\(k\ge1\) with \(\gcd(k,h)=1\) let
\[
 \cE^*(k)=\max_{2\le y\le2x}
 \Bigl|\pi(y,k,h)-\frac{\li(y)}{\varphi(k)}\Bigr| .
\]
Only the residue class of \(h\) modulo \(k\) occurs here.

\begin{lemma}\label{lem:intervals}
Let \(k\ge1\) and let \(I=(y_1,y_2]\) be an interval contained in
\((0,x]\). Then
\begin{equation}\label{eq:intervals}
 \sum_{n\in I,\ k\mid n}a^\circ(n)
 =g(k)\int_I^{*}\frac{\dd t}{\log(t+h)}+O(\log2x).
\end{equation}
If \(\gcd(k,h)=1\), then
\[
 \Bigl|\sum_{n\in I,\ k\mid n}a(n)
 -g(k)\int_I^{*}\frac{\dd t}{\log(t+h)}\Bigr|\le2\,\cE^*(k)+2 .
\]
If \(\gcd(k,h)>1\), then \(\sum_{n\in I,\,k\mid n}a(n)\le\nu(|h|)\).
\end{lemma}
\begin{proof}
The function \(t\mapsto\ind[t+h\ge3]/\log(t+h)\) is at most \(1/\log3\),
and its total variation on \((0,\infty)\) is at most \(2/\log3\), because
it has one jump and is monotone after it. So \eqref{eq:intervals} follows
from \eqref{eq:level} by partial summation. For \(0<y<1\) the left side
of \eqref{eq:level} is \(0\), so it differs from \(g(k)y\) by at most
\(1\).

The integers \(n\) counted by \(\sum_{n\in I,\,k\mid n}a(n)\) are the
numbers \(p-h\), where \(p\ge3\) is a prime with \(y_1+h<p\le y_2+h\) and
\(p\equiv h\pmod k\). Let \(\gcd(k,h)=1\) and put
\(y_i'=\max(y_i+h,2)\le2x\). The number of these primes is
\(\pi(y_2',k,h)-\pi(y_1',k,h)\), and
\(\li(y_2')-\li(y_1')\) is the integral of \(1/\log(t+h)\) over the
\(t\in I\) with \(t+h\ge2\), which differs from \(\int_I^*\) by at most
\(\int_2^3\dd t/\log t<2\). If a prime \(q\) divides \(\gcd(k,h)\) and
\(k\mid p-h\), then \(q\) divides \(p\), so \(p=q\) divides \(h\).
\end{proof}

For \(k\ge1\) define the \emph{discrepancy}
\[
 r(k)=\sup_I\Bigl|\sum_{n\in I,\ k\mid n}\bigl(a(n)-a^\circ(n)\bigr)\Bigr|,
\]
where \(I\) runs over the intervals contained in \((0,x]\). So \(r(k)=0\)
for \(k>x\). By Lemma~\ref{lem:intervals}, and since \(a^\circ(n)=0\) when
\(\gcd(n,h)>1\),
\begin{equation}\label{eq:rk}
 r(k)\le2\,\cE^*(k)+K\log2x\quad\text{if }\gcd(k,h)=1,\qquad
 r(k)\le K\quad\text{if }\gcd(k,h)>1,
\end{equation}
and for all \(k\le x\)
\begin{equation}\label{eq:rktrivial}
 r(k)\le K\,\frac xk\,\log2x .
\end{equation}
For \eqref{eq:rktrivial} note that an interval in \((0,x]\) contains at
most \(x/k\) multiples of \(k\), that \(a\le1\), that the sum of
\(a^\circ\) over these multiples is \(\ll x/\varphi(k)+\log2x\) by
\eqref{eq:level}, and that \(k/\varphi(k)\ll\log\log3k\le\log2x\).

\begin{lemma}\label{lem:EH}
Assume Hypothesis EH. For all \(\vartheta<1\) and all \(A_1\ge0\) and
\(A\ge0\),
\[
 \sum_{k\le x^{\vartheta}}\tau(k)^{A_1}\,r(k)
 \ll_{\vartheta,A_1,A}\frac{x}{(\log x)^{A}} .
\]
\end{lemma}
\begin{proof}
By the Cauchy--Schwarz inequality the sum is at most
\[
 \Bigl(\sum_{k\le x^{\vartheta}}\tau(k)^{2A_1}r(k)\Bigr)^{1/2}
 \Bigl(\sum_{k\le x^{\vartheta}}r(k)\Bigr)^{1/2}.
\]
By \eqref{eq:rktrivial} and
\(\sum_{k\le x}\tau(k)^{2A_1}/k\ll(\log2x)^{4^{A_1}}\), the first factor is
\(\ll(x(\log2x)^{4^{A_1}+1})^{1/2}\). By \eqref{eq:rk} and by
\eqref{eq:EH}, applied with \(2x\) in place of \(x\) and with a level
between \(\vartheta\) and \(1\), the second factor is
\(\ll(x/(\log x)^{A'})^{1/2}\) for every \(A'\).
\end{proof}

\subsection{Visible functions}
\begin{definition}\label{def:visible}
Let \(s\ge1\) be an integer and \(I\) an interval contained in
\([1,x/s]\). Let \(D\ge1\), \(A_0\ge0\) and \(A_1\ge0\). A function
\(V\) from \(I\) to the real numbers is \emph{visible of level \(D\) with
bound \((A_0,A_1)\)} if it has a representation
\[
 V(m)=\sum_{d\mid m,\ d\le D}\ \sum_{i=1}^{n_d}c_i(d)\,\psi_{d,i}(m)
 \qquad(m\in I),
\]
in which, for every \(d\), the \(c_i(d)\) are finitely many real numbers
with \(\sum_i|c_i(d)|\le A_0\,\tau(d)^{A_1}\), and each \(\psi_{d,i}\) is
a monotone function from \(I\) to \([0,1]\). It is \emph{plain visible}
if all the functions \(\psi_{d,i}\) are equal to \(1\), in which case we
write \(V(m)=\sum_{d\mid m,\,d\le D}c(d)\).
\end{definition}

Several weights are allowed at each modulus so that sums of visible
functions are visible. More precisely, a sum of visible functions of
levels \(D_1\) and \(D_2\) with bounds \((A_0,A_1)\) and \((A_0',A_1)\) is
visible of level \(\max(D_1,D_2)\) with bound \((A_0+A_0',A_1)\). A
visible function is always understood together with a representation, and
the quantity \(\Rem_s(V)\) below refers to it.

\begin{lemma}\label{lem:visible}
Let \(V\) be visible of level \(D\) with bound \((A_0,A_1)\), as in
Definition~\ref{def:visible}. Then
\begin{equation}\label{eq:Rem}
 \Bigl|\sum_{m\in I}\bigl(a(sm)-a^\circ(sm)\bigr)V(m)\Bigr|
 \le\Rem_s(V):=A_0\sum_{d\le D}\tau(d)^{A_1}\,r(sd).
\end{equation}
Assume Hypothesis EH, and let \(\vartheta<1\). Suppose that for every
pair \((s,j)\) of an index set, with at most \(\log x\) values of \(j\)
for each \(s\), a function \(V_{s,j}\) is given on an interval
\(I_{s,j}\subset[1,x/s]\) which is visible of a level \(D_{s,j}\) with
\(sD_{s,j}\le x^{\vartheta}\) and with bound \((A_0,A_1)\). Then, for
every \(A\ge0\),
\begin{equation}\label{eq:Remsum}
 \sum_{(s,j)}\Rem_s(V_{s,j})\ll_{\vartheta,A_1,A}A_0\,\frac{x}{(\log x)^{A}}.
\end{equation}
\end{lemma}
\begin{proof}
For fixed \(d\), the integers \(n=sm\) with \(m\in I\) and \(d\mid m\) are
the multiples of \(sd\) in the interval \(sI\subset(0,x]\). By
Lemma~\ref{lem:abel},
\[
 \Bigl|\sum_{m\in I,\ d\mid m}\bigl(a(sm)-a^\circ(sm)\bigr)\psi_{d,i}(m)\Bigr|
 \le r(sd)
\]
for each \(i\). Summing over \(i\) with the weights \(|c_i(d)|\) and then
over \(d\) gives \eqref{eq:Rem}. For \eqref{eq:Remsum}, each
\(k\le x^{\vartheta}\) is of the form \(k=sd\) for at most \(\tau(k)\)
pairs \((s,d)\), and \(\tau(d)\le\tau(k)\). So the left side of
\eqref{eq:Remsum} is at most
\(A_0\log x\sum_{k\le x^{\vartheta}}\tau(k)^{A_1+1}r(k)\), and
Lemma~\ref{lem:EH} applies.
\end{proof}

\subsection{Densities}
From now on \(s\) denotes an even positive integer with \(\gcd(s,h)=1\).
For integers \(d\ge1\) and intervals \(I\subset[1,x/s]\) put
\begin{equation}\label{eq:gs}
 g_s(d)=\frac{g(sd)}{g(s)}=\begin{cases}\varphi(s)/\varphi(sd)
 &\text{if }\gcd(d,h)=1,\\ 0&\text{otherwise,}\end{cases}\qquad
 m_s(I)=g(s)\int_{sI}^{*}\frac{\dd t}{\log(t+h)} .
\end{equation}
For the intervals \(I=(X/2,X]\) with \(X\ge x^{1/2}\) which occur below,
and for \(x\) large in terms of \(h\), the condition \(t+h\ge3\) holds on
all of \(sI\). In
particular \eqref{eq:gs} agrees with \eqref{eq:Amb} for the intervals
\(I_{s,j}\). The function \(g_s\) is multiplicative, with
\[
 g_s(p^a)=p^{-a}\quad(p\mid s),\qquad
 g_s(p^a)=\frac{1}{p^{a-1}(p-1)}\quad(p\nmid sh),\qquad
 g_s(p^a)=0\quad(p\mid h).
\]
In particular \(g_s(2)=1/2\), and \(g_s(p)\le1/(p-1)\) and
\(g_s(p^a)\le g_s(p)^a\) for all \(p\ge3\) and \(a\ge1\). Hence
\((1-g_s(p))^{-1}\) is at most \((p-1)/(p-2)\) for odd \(p\) and equal to
\(2\) for \(p=2\). By \eqref{eq:mertens}, and because the product of
\((p-1)^2/(p(p-2))\) over the primes \(p>\max(2,y_1)\) is \(1+O(1/y_1)\),
there is
an absolute constant \(C\ge2\) such that, for every \(s\),
\begin{equation}\label{eq:gsaxiom}
 \prod_{y_1<p\le y_2}(1-g_s(p))^{-1}
 \le\Bigl(1+\frac{C}{\log y_1}\Bigr)\frac{\log y_2}{\log y_1}
 \qquad(3/2\le y_1\le y_2).
\end{equation}
So \(g_s\) satisfies \eqref{eq:axiom2} for every set of primes, with a
constant which does not depend on \(s\). The multiplicative function
with the value \(1/p\) at every prime \(p\) satisfies \eqref{eq:gsaxiom}
as well, since \((1-1/p)^{-1}\le(p-1)/(p-2)\) for odd \(p\). The same
computation gives
\eqref{eq:iw13}, for the products over \(z_1\le p<z_2\) and with an
absolute constant \(K\ge2\), since the inclusion or exclusion of an
endpoint prime changes such a product by a factor \(1+O(1/z_1)\). For
real \(z\ge2\) put
\[
 V_s(z)=\prod_{p\le z}(1-g_s(p)),\qquad
 V_s(z^-)=\prod_{p<z}(1-g_s(p)),\qquad
 \Sing_h^*(s)=\frac{\varphi(s)}{s}\,\Sing_h(s).
\]
If \(z\ge\max(P^+(s),|h|,3)\), then by \eqref{eq:twinproduct} and
\eqref{eq:sing}
\begin{equation}\label{eq:Vs}
 V_s(z)=\frac{\varphi(s)}{s}\prod_{\substack{2<p\le z\\p\nmid sh}}
 \frac{p-2}{p-1}
 =\frac{\eu^{-\gamma}\,\Sing_h^*(s)}{\log z}
 \Bigl(1+O\Bigl(\frac{1}{\log z}\Bigr)\Bigr),
\end{equation}
and the asymptotic formula holds for \(V_s(z^-)\) as well. The first
expression shows that
\(V_s(w)\) is the product of \eqref{eq:Amb} when \(P^+(s)\le w\). We
note that
\begin{equation}\label{eq:Sstar}
 C_2\le\Sing_h^*(s)\le K,\qquad
 \Sing_h(s)\le K\Bigl(\frac{\sigma(s)}{s}\Bigr)^3,
\end{equation}
because the factor of \(\Sing_h^*(s)\) at \(p=2\) is \(C_2\), its factors
at the odd primes \(p\mid s\) are \((1-1/p)(p-1)/(p-2)=1+1/(p(p-2))\), and
\((p-1)/(p-2)\le(1+1/p)^3\) for \(p\ge3\). By \eqref{eq:gsaxiom}, for
\(2\le z'\le z\),
\begin{equation}\label{eq:Vratio}
 V_s(z')\le K\,\frac{\log z}{\log z'}\,V_s(z),\qquad
 \sum_{\substack{d\ge1\\p\mid d\,\Rightarrow\,z'<p\le z}}g_s(d)
 \le\prod_{z'<p\le z}(1-g_s(p))^{-1}\le K\,\frac{\log z}{\log z'} .
\end{equation}
For the sum we used \(\sum_{a\ge0}g_s(p^a)\le(1-g_s(p))^{-1}\).

\begin{lemma}\label{lem:plainmass}
Let \(V^+(m)=\sum_{d\mid m,\,d\le D}c(d)\) be plain visible on an interval
\(I\subset[1,x/s]\). Then
\begin{equation}\label{eq:plainmass}
 \sum_{m\in I}a^\circ(sm)\,V^+(m)
 =m_s(I)\sum_{d\le D}c(d)\,g_s(d)
 +O\Bigl(\log2x\sum_{d\le D}|c(d)|\Bigr).
\end{equation}
\end{lemma}
\begin{proof}
Apply \eqref{eq:intervals} with \(k=sd\) and the interval \(sI\), and use
\(g(sd)=g(s)g_s(d)\).
\end{proof}

\subsection{Sieve weights}
Let \(D_0\) be the constant of the fundamental lemma in
Section~\ref{sec:prelim} for the constant \(C\) of \eqref{eq:gsaxiom}.
For real \(z\ge2\) and \(u\ge4\) with \(z^u\ge D_0\) let
\(\xi^{\pm}_{z,u}\) be the functions \(\xi^\pm\) of that lemma for the set
of all primes \(p\le z\) and \(D=z^u\), and put
\[
 \Theta^{\pm}_{z,u}=1*\xi^{\pm}_{z,u}.
\]
Then \(\Theta^-_{z,u}(n)\le\ind[P^-(n)>z]\le\Theta^+_{z,u}(n)\) for all
\(n\). Moreover \(\Theta^{\pm}_{z,u}(n)=1\) if \(P^-(n)>z\), and
\(\Theta^-_{z,u}(n)\le0\le\Theta^+_{z,u}(n)\) otherwise. All the \(z\) used
below are at least a fixed positive power of \(x\), so the condition
\(z^u\ge D_0\)
holds when \(x\) is large in terms of the exponent.

\begin{lemma}\label{lem:sievemass}
Let \(I\subset[1,x/s]\) be an interval, let \(z\ge2\) and \(u\ge4\) with
\(z^u\ge D_0\), and let \(d'\) be a positive integer without prime
factors \(p\le z\). Then
\begin{align}
 \sum_{m\in I,\ d'\mid m}a^\circ(sm)\,\Theta^+_{z,u}(m)
 &\le4.9\,m_s(I)\,g_s(d')\,V_s(z)+O\bigl(z^u\log2x\bigr),\label{eq:sieveupper}\\
 \sum_{m\in I,\ d'\mid m}a^\circ(sm)\,
 \bigl(\Theta^+_{z,u}-\Theta^-_{z,u}\bigr)(m)
 &\le K\,u^{-u/2}\,m_s(I)\,g_s(d')\,V_s(z)+O\bigl(z^u\log2x\bigr).
 \label{eq:sievediff}
\end{align}
The same holds for the weights attached to the set of the primes
\(p<z\), if \(d'\) has no prime factor \(p<z\), with \(V_s(z^-)\) in place
of \(V_s(z)\).
\end{lemma}
\begin{proof}
Let \(\xi\) be one of \(\xi^+_{z,u}\) and \(\xi^-_{z,u}\). An integer
\(e\) in the support of \(\xi\) is coprime to \(d'\), so the conditions
\(e\mid m\) and \(d'\mid m\) together mean \(d'e\mid m\). By
\eqref{eq:intervals} with \(k=sd'e\) and by the multiplicativity of
\(g_s\),
\[
 \sum_{m\in I,\ d'\mid m}a^\circ(sm)\,(1*\xi)(m)
 =m_s(I)\,g_s(d')\sum_{e}\xi(e)\,g_s(e)+O\bigl(z^u\log2x\bigr).
\]
The claims now follow from \eqref{eq:FL}, which applies because of
\eqref{eq:gsaxiom}.
\end{proof}

\subsection{The normalisation}
For an interval \(I\subset[1,x/s]\) put
\begin{equation}\label{eq:fA}
 \fA=\fA_s(I)=m_s(I)\,V_s(w),\qquad w=x^{\varepsilon}.
\end{equation}
For \(s\in\cS\) and \(I=I_{s,j}\) this is the number \(\fA_{s,j}\) of
\eqref{eq:Amb}. If \(w\ge\max(P^+(s),|h|,3)\), then by \eqref{eq:Vs}
\begin{equation}\label{eq:fAasymp}
 \fA=\Bigl(1+O\Bigl(\frac{1}{\log w}\Bigr)\Bigr)
 \frac{\eu^{-\gamma}\,\Sing_h^*(s)\,m_s(I)}{\log w}.
\end{equation}

\section{The sandwich principle}\label{sec:sandwich}
Let \(s\) be an even positive integer with \(\gcd(s,h)=1\), and let
\(I=(X/2,X]\) be an interval contained in \([1,x/s]\) with
\(X\ge x^{1/2}\). Put \(\ell=\log X\) and
\begin{equation}\label{eq:tL}
 \tL(m)=\frac{\Lambda(m)}{\ell}\quad(m\in I),\qquad
 N_1=\sum_{m\in I}a^\circ(sm)\,\tL(m).
\end{equation}
For a real function \(f\) on \(I\) write
\[
 M(f)=\sum_{m\in I}a^\circ(sm)\,f(m)
\]
for its sum in the model. So \(M(\lambda f)\) is the sum of \(f\) in the
model against the Liouville function, and \(N_1=M(\tL)\). Recall the
quantity \(\Rem_s\) of \eqref{eq:Rem}.

\begin{proposition}[Sandwich principle]\label{prop:sandwich}
Let \(s\), \(I\), \(\tL\) and \(N_1\) be as above. Suppose that
\(\varpi\ge0\), \(R^U\ge0\) and \(N_2\ge0\) are numbers such that
\begin{align}
 \Bigl|\sum_{m\in I}\bigl(a(sm)-a^\circ(sm)\bigr)\tL(m)\Bigr|
 &\le(1+\varpi)N_1+R^U,\tag{U}\label{eq:U}\\
 \bigl|M(\lambda\tL)+N_1\bigr|&\le N_2 .\tag{N}\label{eq:N}
\end{align}
Let \(f\) be a real function on \(I\) of the form
\[
 f=c\,\tL+V+\Delta ,
\]
where \(c\) is a real number, \(V\) is a visible function on \(I\), and
\(|\Delta|\le V^+\) pointwise for a plain visible function \(V^+\ge0\) on
\(I\). Then
\begin{equation}\label{eq:sandwich}
\begin{aligned}
 \Bigl|\sum_{m\in I}\bigl(a(sm)-a^\circ(sm)\bigr)f(m)\Bigr|
 \le{}&(1+\varpi)\,\bigl|M(\lambda f)\bigr|+(3+\varpi)\,M(V^+)\\
 &+(1+\varpi)\bigl(|M(\lambda V)|+|c|\,N_2\bigr)+|c|\,R^U\\
 &+\Rem_s(V)+\Rem_s(V^+).
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
We have
\[
 \sum_{m\in I}(a-a^\circ)(sm)f(m)
 =c\sum_{m\in I}(a-a^\circ)(sm)\tL(m)
 +\sum_{m\in I}(a-a^\circ)(sm)V(m)
 +\sum_{m\in I}(a-a^\circ)(sm)\Delta(m).
\]
By \eqref{eq:U} the first term on the right is at most
\(|c|((1+\varpi)N_1+R^U)\) in modulus. By Lemma~\ref{lem:visible} the
second is at most \(\Rem_s(V)\). Since \(a\ge0\) and \(a^\circ\ge0\), the
third is at most
\[
 \sum_{m\in I}(a+a^\circ)(sm)V^+(m)
 =\sum_{m\in I}(a-a^\circ)(sm)V^+(m)+2M(V^+)\le\Rem_s(V^+)+2M(V^+).
\]
Now we use the same decomposition in the model, against \(\lambda\). We
have \(M(\lambda f)=c\,M(\lambda\tL)+M(\lambda V)+M(\lambda\Delta)\) and
\(|M(\lambda\Delta)|\le M(V^+)\). So by \eqref{eq:N}
\[
 |c|\,N_1\le|c|\,\bigl|M(\lambda\tL)\bigr|+|c|\,N_2
 \le\bigl|M(\lambda f)\bigr|+\bigl|M(\lambda V)\bigr|+M(V^+)+|c|\,N_2 .
\]
Inserting this into the bound for the first term gives
\eqref{eq:sandwich}.
\end{proof}

\begin{remark}\label{rem:sandwich}
(a) The proposition asserts nothing about the sizes of \(R^U\), \(N_2\),
\(M(\lambda V)\), \(\Rem_s(V)\) and \(\Rem_s(V^+)\). They are terms of the
inequality, and they have to be bounded in each application. In
particular \(M(\lambda V)\) need not be small for a visible function
\(V\). For example \(\lambda=1*(\mu*\lambda)\) and
\(|(\mu*\lambda)(d)|=2^{\nu(d)}\le\tau(d)\), so the function \(V=\lambda\)
is plain visible of level \(X\) with bound \((1,1)\), and
\(M(\lambda V)=M(1)\) is the whole model sum.

(b) The constant \(c\) is never computed. The identity in the model, taken
against \(\lambda\), eliminates it. This is possible because
\(\lambda=-1\) on the primes, so that \(M(\lambda\tL)\) is close to
\(-N_1\).

(c) In Section~\ref{sec:transfer} the proposition is applied to a
function which differs from \(f_s\) only on a set of
\(\ll z_0+X^{3/4}\) integers. Up to this set, the left side of
\eqref{eq:sandwich} is then the left side of \eqref{eq:transfer}, and
\(|M(\lambda f_s)|=|\cD_{s,j}|\). The condition \eqref{eq:U} will come
from the linear sieve at its own level \(X^{1-\varpi/8}\), and
\eqref{eq:N} from the prime number theorem (Lemma~\ref{lem:reference}).
The only terms which refer to primes in arithmetic progressions are
\(R^U\) and the two terms \(\Rem_s\). In Lemma~\ref{lem:reference},
\(R^U\) is a sum of discrepancies \(r(k)\) over moduli
\(k<sX^{1-\varpi/8}\) plus terms which do not involve primes in
progressions, and the terms \(\Rem_s\) are sums of \(r(k)\) over
\(k\le sD\), where \(D\) is the level of \(V\) and \(V^+\). So the
uniformity in the base is a matter of Lemma~\ref{lem:visible} and of
computations in the model with the densities \(g_s\), which satisfy
\eqref{eq:gsaxiom} with one constant. The sum \(M(\lambda V)\) will be
small for the functions \(V\) which we use because their divisors leave a
long cofactor (Lemma~\ref{lem:orth}).

(d) The inequality \eqref{eq:sandwich} can be read as a form of the
duality of sieve theory for a single test function. The functions
\(V-V^+\) and \(V+V^+\) are a lower and an upper bound for
\(f-c\,\tL\) by divisor sums.
\end{remark}

\section{Generalised von Mangoldt functions on rough integers}\label{sec:vonmangoldt}

\subsection{The algebra}
For integers \(k\ge1\) let \(\Lambda_k=\mu*\log^k\), so that
\(\Lambda_1=\Lambda\). For a tuple \(\bk=(k_1,\ldots,k_r)\) of positive
integers put
\[
 \Lambda_{\bk}=\Lambda_{k_1}*\cdots*\Lambda_{k_r},\qquad
 |\bk|=k_1+\cdots+k_r,\qquad
 \mu_{\bk}=\Lambda_{k_1}*\cdots*\Lambda_{k_{r-1}}*\mu,
\]
where \(\mu_{\bk}=\mu\) if \(r=1\). Thus
\(\Lambda_{\bk}=\mu_{\bk}*\log^{k_r}\). We write \(\Lambda^{*r}\) for the
\(r\)-fold convolution of \(\Lambda\) with itself, where \(\Lambda^{*0}\)
is the indicator function of \(n=1\), and \((1^{r-1},2)\) for
the tuple which consists of \(r-1\) entries \(1\) followed by an entry
\(2\). For integers \(j_1,\ldots,j_r\ge0\) and \(\bj=(j_1,\ldots,j_r)\) let
\[
 \Lambda^{[\bj]}=(\Lambda\log^{j_1})*\cdots*(\Lambda\log^{j_r}).
\]
The functions \(\Lambda_k\) and their convolutions are the weights of
Bombieri's asymptotic sieve \cite{Bombieri1,Bombieri2}. The identities and
bounds of the next lemma are elementary. Our presentation follows the
notes of Tao \cite{Tao}, which contain the bound for \(\mu_{\bk}\) in (a)
as Lemma 2, the identity (b) as (30), and the first identity of (f). We
include the short proofs.

\begin{lemma}\label{lem:algebra}
\begin{enumerate}
\item[\textup{(a)}] We have \(\Lambda_k\ge0\), \(\Lambda_k*1=\log^k\) and
\(\Lambda^{*k}\le\Lambda_k\le\log^k\). For every tuple \(\bk\) of length
\(r\),
\[
 |\mu_{\bk}|\le\log^{|\bk|-k_r},\qquad0\le\Lambda_{\bk}\le\log^{|\bk|}.
\]
\item[\textup{(b)}] \(\log\cdot\Lambda_k=\Lambda_{k+1}-\Lambda*\Lambda_k\)
for \(k\ge1\).
\item[\textup{(c)}] \(\log\cdot(f*g)=(\log\cdot f)*g+f*(\log\cdot g)\) for
arithmetic functions \(f\) and \(g\).
\item[\textup{(d)}] Let \(\bA_J\) be the linear span over the rational
numbers of the functions \(\Lambda_{\bk}\) with \(|\bk|=J\). Then
\(\log\cdot f\in\bA_{J+1}\) for \(f\in\bA_J\), and \(f*f'\in\bA_{J+J'}\)
for \(f\in\bA_J\) and \(f'\in\bA_{J'}\).
\item[\textup{(e)}] The function \(\Lambda^{[\bj]}\) lies in \(\bA_J\) with
\(J=r+j_1+\cdots+j_r\).
\item[\textup{(f)}] For \(r\ge1\),
\[
 \Lambda^{*(r+1)}=\Lambda_{(1^{r-1},2)}-\frac1r\,\log\cdot\Lambda^{*r}.
\]
Hence for every \(J\ge1\) there are rational numbers \(c_{J,r}\) with
\[
 \Lambda^{*J}=\frac{(-1)^{J-1}}{(J-1)!}\,\log^{J-1}\cdot\Lambda
 +\sum_{r=1}^{J-1}c_{J,r}\,\log^{J-1-r}\cdot\Lambda_{(1^{r-1},2)} .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(c) This is \(\log n=\log d+\log(n/d)\).

(b) Applying (c) to \(\mu*1\), which is the indicator function of
\(n=1\), gives \((\log\cdot\mu)*1=-\mu*\log=-\Lambda\), so
\(\log\cdot\mu=-\Lambda*\mu\). Then
\(\log\cdot\Lambda_k=(\log\cdot\mu)*\log^k+\mu*\log^{k+1}
=-\Lambda*\Lambda_k+\Lambda_{k+1}\).

(a) We have \(\Lambda_1=\Lambda\ge0\), and
\(\Lambda_{k+1}=\log\cdot\Lambda_k+\Lambda*\Lambda_k\ge\Lambda*\Lambda_k\)
by (b). By induction this gives \(\Lambda_k\ge0\) and
\(\Lambda_k\ge\Lambda^{*k}\). Further
\(\Lambda_k*1=\mu*1*\log^k=\log^k\), so \(\Lambda_k\le\log^k\). If
\(|f|\le\log^a\) and \(k\ge1\), then
\[
 |(\Lambda_k*f)(n)|\le\sum_{d\mid n}\Lambda_k(d)\,(\log(n/d))^a
 \le(\log n)^a\,(\Lambda_k*1)(n)=(\log n)^{a+k}.
\]
Induction over the factors, starting from \(|\mu|\le1\) and from
\(0\le\Lambda_{k_r}\le\log^{k_r}\), gives the two bounds for tuples.

(d) By (c) and (b),
\[
 \log\cdot\Lambda_{\bk}
 =\sum_{i=1}^r\Lambda_{k_1}*\cdots*(\log\cdot\Lambda_{k_i})*\cdots*\Lambda_{k_r}
 =\sum_{i=1}^r\bigl(\Lambda_{(k_1,\ldots,k_i+1,\ldots,k_r)}
 -\Lambda_{(1,k_1,\ldots,k_r)}\bigr),
\]
which is a combination of functions \(\Lambda_{\bk'}\) with
\(|\bk'|=|\bk|+1\). The second assertion is clear from the definition.

(e) Since \(\Lambda\in\bA_1\), we have \(\log^j\cdot\Lambda\in\bA_{j+1}\) by
(d), and the convolution of these functions lies in \(\bA_J\) by (d).

(f) By (b) with \(k=1\), \(\Lambda_2=\log\cdot\Lambda+\Lambda*\Lambda\).
Convolving with \(\Lambda^{*(r-1)}\) we get
\(\Lambda_{(1^{r-1},2)}=\Lambda^{*(r-1)}*(\log\cdot\Lambda)+\Lambda^{*(r+1)}\).
By (c) and symmetry,
\(\log\cdot\Lambda^{*r}=r\,\Lambda^{*(r-1)}*(\log\cdot\Lambda)\). This gives
the first identity. The expansion follows by induction on \(J\), with
\(c_{J+1,J}=1\) and \(c_{J+1,r}=-c_{J,r}/J\) for \(r<J\).
\end{proof}

\begin{corollary}\label{cor:expansion}
Let \(\bj=(j_1,\ldots,j_r)\) with all \(j_i\ge0\), and put
\(J=r+j_1+\cdots+j_r\). Let \(\cG_J\) be the finite set of all pairs
\((\bk,i)\) of a tuple \(\bk\) of positive integers whose last entry is at
least \(2\) and an integer \(i\ge0\) with \(i+|\bk|=J\). There are rational
numbers \(c_*(\bj)\) and \(c_{\bj}(\bk,i)\), for \((\bk,i)\in\cG_J\), such
that
\begin{equation}\label{eq:expansion}
 \Lambda^{[\bj]}=c_*(\bj)\,\frac{(-1)^{J-1}}{(J-1)!}\,\log^{J-1}\cdot\Lambda
 +\sum_{(\bk,i)\in\cG_J}c_{\bj}(\bk,i)\,\log^{i}\cdot\Lambda_{\bk}.
\end{equation}
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:algebra}(e), \(\Lambda^{[\bj]}\) is a rational
combination of the functions \(\Lambda_{\bk}\) with \(|\bk|=J\). We fix
the combination which
the proof of Lemma~\ref{lem:algebra}(d) and (e) produces. Convolution is
commutative, so every tuple other than \((1,\ldots,1)\) may be reordered
so that its last entry is at least \(2\). The tuple \((1,\ldots,1)\) of
length \(J\) gives a multiple of \(\Lambda^{*J}\), to which we apply
Lemma~\ref{lem:algebra}(f).
\end{proof}

\subsection{Auxiliary parameters}\label{sub:parameters}
Let \(0<\varepsilon\le1/100\), \(w=x^{\varepsilon}\), and let \(\delta\)
be a real number with
\[
 0<\delta\le\frac{\varepsilon^2}{100}.
\]
Put
\begin{equation}\label{eq:parameters}
 u_0=\delta^{-1/4},\qquad z_0=x^{\delta},\qquad
 \cM=\{m\ge1:\ P^-(m)>z_0\},\qquad
 Y=z_0^{u_0}\,x^{2\delta}=x^{\delta(u_0+2)},
\end{equation}
and \(\Theta^{\pm}=\Theta^{\pm}_{z_0,u_0}\), with the notation of
Section~\ref{sec:typeI}. Note that \(u_0\ge4\). These weights exist when
\(z_0\ge2\) and \(z_0^{u_0}=x^{\delta^{3/4}}\ge D_0\), which we assume.

In the rest of this section and in Section~\ref{sec:transfer}, \(s\) is an
even positive integer with \(\gcd(s,h)=1\) and \(s\le x^{\sqrt\varepsilon}\),
and \(I=(X/2,X]\) is an interval with
\[
 X\ge x^{1-2\sqrt\varepsilon},\qquad sX\le x,\qquad\ell=\log X .
\]
Thus \(\ell\ge\tfrac12\log x\), and the number
\(\delta_1:=\log Y/\ell\) satisfies \(\delta_1\le2\delta(u_0+2)\le1\).
We use the notation \(M(\cdot)\) of Section~\ref{sec:sandwich} and the
normalisation \(\fA=m_s(I)V_s(w)\) of \eqref{eq:fA}. Since
\(\log w/\log z_0=\varepsilon/\delta\), the first part of
\eqref{eq:Vratio} gives
\begin{equation}\label{eq:Vz0}
 m_s(I)\,V_s(z_0)\le K\,\frac{\varepsilon}{\delta}\,\fA .
\end{equation}

\subsection{Convolutions which end in
\texorpdfstring{\(\Lambda_k\)}{Lambda\_k} with
\texorpdfstring{\(k\ge2\)}{k at least 2}}
\begin{lemma}\label{lem:rough}
Let \(\bk=(k_1,\ldots,k_r)\) be a tuple of positive integers with
\(k_r\ge2\), let \(J=|\bk|\), and let \(i\ge0\) be an integer. Define, for
\(m\in I\),
\begin{align*}
 \Upsilon(m)&=\frac{(\log m)^i\,\Lambda_{\bk}(m)\,\ind_{\cM}(m)}{\ell^{\,i+J}},\\
 V(m)&=\Theta^+(m)\sum_{\substack{d\mid m,\ d\in\cM\\dY\le m}}
 \frac{\mu_{\bk}(d)\,(\log m)^i\,(\log(m/d))^{k_r}}{\ell^{\,i+J}},\\
 V^+(m)&=\bigl(\Theta^+-\Theta^-\bigr)(m)\,\tau'(m)
 +\delta_1^{k_r}\,\Theta^+(m)\,\tau''(m),
\end{align*}
where \(\tau'(m)\) is the number of divisors \(d\in\cM\) of \(m\) with
\(d\le X/Y\), and \(\tau''(m)\) is the number of divisors \(f\in\cM\) of
\(m\) with \(f<Y\). Then, for \(x\ge x_0(\delta)\),
\begin{enumerate}
\item[\textup{(a)}] \(|\Upsilon-V|\le V^+\) on \(I\),
\item[\textup{(b)}] \(V\) is visible of level \(Xx^{-2\delta}\) with bound
\((1,0)\), and \(V^+\) is nonnegative and plain visible of level at most
\(Xx^{-2\delta}\) with bound \((3,0)\),
\item[\textup{(c)}] we have
\[
 M(V^+)\le K\varepsilon\bigl(u_0^{-u_0/2}\delta^{-2}
 +\delta(u_0+2)^3\bigr)\fA+O\bigl(Xx^{-\delta}\bigr).
\]
\end{enumerate}
The constants in \textup{(c)} depend only on \(h\).
\end{lemma}
\begin{proof}
(a) Let \(m\in\cM\). Then \(\Theta^+(m)=\Theta^-(m)=1\), all divisors of
\(m\) are in \(\cM\), and
\[
 \Lambda_{\bk}(m)=\sum_{d\mid m}\mu_{\bk}(d)\,(\log(m/d))^{k_r}
 =\sum_{d\mid m,\ dY\le m}\ +\sum_{d\mid m,\ m/d<Y}.
\]
In the second sum \(|\mu_{\bk}(d)|\,(\log(m/d))^{k_r}
\le\ell^{\,J-k_r}(\log Y)^{k_r}\) by Lemma~\ref{lem:algebra}(a), and
\(f=m/d\) runs over the divisors \(f<Y\) of \(m\). So
\[
 |\Upsilon(m)-V(m)|\le\Bigl(\frac{\log Y}{\ell}\Bigr)^{k_r}\tau''(m)
 =V^+(m).
\]
Let \(m\in I\) be outside \(\cM\). Then \(\Upsilon(m)=0\) and
\(\Theta^-(m)\le0\le\Theta^+(m)\). Each term of the sum which defines
\(V(m)\) is at most \(1\) in modulus and has \(d\le m/Y\le X/Y\). So
\[
 |V(m)|\le\Theta^+(m)\,\tau'(m)\le\bigl(\Theta^+-\Theta^-\bigr)(m)\,\tau'(m)
 \le V^+(m).
\]

(b) Write \(\xi^\pm=\xi^\pm_{z_0,u_0}\). We have
\[
 V(m)=\sum_{e\mid m}\ \sum_{\substack{d\mid m,\ d\in\cM\\d\le X/Y}}
 \xi^+(e)\,\frac{\mu_{\bk}(d)}{\ell^{\,J-k_r}}\,\psi_d(m),\qquad
 \psi_d(m)=\ind[m\ge dY]\,
 \frac{(\log m)^i\,(\log(m/d))^{k_r}}{\ell^{\,i+k_r}},
\]
where \(e\) runs over the integers composed of primes up to \(z_0\) with
\(e\le z_0^{u_0}\). The function \(\psi_d\) is nondecreasing on \(I\) with
values in \([0,1]\). The integers \(e\) and \(d\) are coprime, so the two
divisibility conditions mean that \(q=de\) divides \(m\), and \(e\) and
\(d\) are determined by \(q\). The modulus satisfies
\(q\le(X/Y)z_0^{u_0}=Xx^{-2\delta}\), and the coefficient is at most \(1\)
in modulus. So \(V\) is visible as stated. The function \(V^+\) is the sum
of the two plain visible functions
\[
 \sum_{\substack{d\in\cM\\d\le X/Y}}\ \sum_{e:\ de\mid m}(\xi^+-\xi^-)(e),
 \qquad
 \delta_1^{k_r}\sum_{\substack{f\in\cM\\f<Y}}\ \sum_{e:\ ef\mid m}\xi^+(e),
\]
in which \(e\) runs over the same integers as before and is not required
to lie in \(\cM\). These are the two terms in the definition of \(V^+\),
because \(e\) is coprime to \(d\) and to \(f\). Their levels are
\(Xx^{-2\delta}\) and \(z_0^{u_0}Y=x^{2\delta(u_0+1)}\),
and their coefficients are at most \(2\) and at most \(1\) in modulus.
The second level is smaller than the first. Both functions are
nonnegative, because \(\Theta^+-\Theta^-\ge0\) and \(\Theta^+\ge0\).

(c) By \eqref{eq:sievediff} with \(d'=d\), then by \eqref{eq:Vratio} and
\eqref{eq:Vz0},
\begin{align*}
 M\bigl((\Theta^+-\Theta^-)\tau'\bigr)
 &\le K\,u_0^{-u_0/2}\,m_s(I)\,V_s(z_0)
 \sum_{d\in\cM,\ d\le X}g_s(d)+O\bigl(Xx^{-2\delta}\log2x\bigr)\\
 &\le K\,u_0^{-u_0/2}\cdot\frac1\delta\cdot\frac{\varepsilon}{\delta}\,\fA
 +O\bigl(Xx^{-2\delta}\log2x\bigr).
\end{align*}
By \eqref{eq:sieveupper} with \(d'=f\), by \eqref{eq:Vratio} and
\eqref{eq:Vz0}, and since \(k_r\ge2\) and
\(\delta_1\le2\delta(u_0+2)\le1\),
\begin{align*}
 M\bigl(\delta_1^{k_r}\Theta^+\tau''\bigr)
 &\le\delta_1^2\cdot4.9\,m_s(I)\,V_s(z_0)\cdot K\,\frac{\log Y}{\log z_0}
 +O\bigl(z_0^{u_0}\,Y\log2x\bigr)\\
 &\le K\,\delta^2(u_0+2)^3\cdot\frac{\varepsilon}{\delta}\,\fA
 +O\bigl(x^{2\delta(u_0+1)}\log2x\bigr).
\end{align*}
Both \(O\)-terms are \(O(Xx^{-\delta})\) when \(x\) is large in terms of
\(\delta\).
\end{proof}

\begin{remark}\label{rem:barrier}
Lemma~\ref{lem:rough} is the mechanism of Bombieri's sieve in the form
which we need. For \(k_r\ge2\), cutting the divisor sum at the cofactor
\(Y\) costs \((\log Y/\log X)^{k_r}\) for each small divisor. The small
divisors of an integer without prime factors up to \(z_0\) cost a factor
\(\log Y/\log z_0\), and the density of such integers costs \(1/\delta\)
against \(1/\ell\). The product \((\delta u_0)^{k_r+1}\delta^{-2}\) tends
to zero with \(\delta\) exactly when \(k_r\ge2\), given that
\(u_0^3\delta\to0\). For \(k_r=1\) the same computation gives
\((\delta u_0)^2/\delta^2=u_0^2\), and there is no gain. This is the
parity phenomenon.
\end{remark}

\subsection{Polynomial test functions}\label{sub:polynomials}
Let \(r_{\max}\ge1\) be an integer and, for \(1\le r\le r_{\max}\), let
\(P_r\) be a real symmetric polynomial in \(u_1,\ldots,u_r\) which is
divisible by \((u_1\cdots u_r)^2\). We write
\[
 P_r(u)=\sum_{\bj\in\cJ_r}c_{r,\bj}\prod_{i=1}^{r}u_i^{\,j_i+1},
\]
where \(\cJ_r\) is a finite set of tuples \(\bj=(j_1,\ldots,j_r)\) of
integers \(j_i\ge1\). Put \(J(\bj)=r+j_1+\cdots+j_r\) and
\(C_P=\sum_r\sum_{\bj}|c_{r,\bj}|\), and define on \(I\)
\begin{equation}\label{eq:fP}
 f_P(m)=\sum_{r\le r_{\max}}\frac{1}{r!}\sum_{\bj\in\cJ_r}c_{r,\bj}\,
 \frac{\Lambda^{[\bj]}(m)}{\ell^{\,J(\bj)}} .
\end{equation}
The letter \(P\) stands for the family \((P_r)_{r\le r_{\max}}\).

\begin{lemma}\label{lem:fP}
\begin{enumerate}
\item[\textup{(a)}] If \(m\in I\) is squarefree with exactly \(r\) prime
factors \(p_1,\ldots,p_r\) and \(r\le r_{\max}\), then
\[
 f_P(m)=P_r\Bigl(\frac{\log p_1}{\ell},\ldots,\frac{\log p_r}{\ell}\Bigr).
\]
If \(m\in I\) is squarefree with more than \(r_{\max}\) prime factors,
then \(f_P(m)=0\).
\item[\textup{(b)}] \(|f_P(m)|\le C_P\) for all \(m\in I\).
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By definition \(\Lambda^{[\bj]}(m)\) is the sum, over the ordered
factorisations \(m=n_1\cdots n_r\), of
\(\prod_i\Lambda(n_i)(\log n_i)^{j_i}\). If \(m\) is squarefree, the
\(n_i\) in a nonzero term are the primes of \(m\) in some order. So
\(\Lambda^{[\bj]}(m)=0\) unless \(m\) has exactly \(r\) prime factors, and
in that case, with \(u_i=\log p_i/\ell\),
\[
 \frac{\Lambda^{[\bj]}(m)}{\ell^{\,J(\bj)}}
 =\sum_{\pi}\prod_{i=1}^{r}u_{\pi(i)}^{\,j_i+1},
\]
where \(\pi\) runs over the permutations of \(\{1,\ldots,r\}\). Multiplying
by \(c_{r,\bj}\) and summing over \(\bj\) gives the sum of \(P_r\) over the
permutations of the coordinates of \(u\), which is \(r!\,P_r(u)\).

(b) By Lemma~\ref{lem:algebra}(a),
\(0\le\Lambda^{[\bj]}\le\log^{j_1+\cdots+j_r}\cdot\Lambda^{*r}
\le\log^{J(\bj)}\), and \(\log m\le\ell\) on \(I\).
\end{proof}

\begin{proposition}\label{prop:fP}
Let the polynomials \(P_r\) be given. There are a real number \(c_P\) and
a constant \(C_P'\ge1\), which depend only on the polynomials, with the
following property. Let \(\varepsilon\), \(\delta\), \(s\) and \(I\) be as
in Subsection~\ref{sub:parameters}, and let \(x\ge x_0(\delta)\). Then
there are a function \(V_P\) on \(I\) which is visible of level
\(Xx^{-2\delta}\) with bound \((C_P',0)\), and a nonnegative function
\(V_P^+\) on \(I\) which is plain visible of level at most
\(Xx^{-2\delta}\) with bound \((4C_P',0)\), such that
\begin{align}
 \bigl|f_P\,\ind_{\cM}-c_P\,\tL-V_P\bigr|
 &\le V_P^++C_P'\,\ind_{\cZ}\qquad\text{on }I,\label{eq:fPapprox}\\
 M(V_P^+)&\le K\,C_P'\,\varepsilon\Bigl(u_0^{-u_0/2}\delta^{-2}
 +\delta(u_0+2)^3+\frac{1}{\delta\ell}\Bigr)\fA
 +O\bigl(C_P'\,Xx^{-\delta}\bigr),\label{eq:fPmass}
\end{align}
where \(\cZ\) is the set of the \(m\in I\) which are powers of a prime
\(p\le z_0\). The set \(\cZ\) has at most \(z_0\) elements. The constants
\(K\) and the constant implied in \eqref{eq:fPmass} depend only on \(h\).
\end{proposition}
\begin{proof}
We insert \eqref{eq:expansion} into \eqref{eq:fP} and multiply by
\(\ind_{\cM}\). With \(J=J(\bj)\) this gives
\[
 f_P\,\ind_{\cM}=\sum_{r,\bj}\frac{c_{r,\bj}}{r!}\Bigl[
 c_*(\bj)\,\frac{(-1)^{J-1}}{(J-1)!}
 \Bigl(\frac{\log}{\ell}\Bigr)^{J-1}\frac{\Lambda\,\ind_{\cM}}{\ell}
 +\sum_{(\bk,i)\in\cG_J}c_{\bj}(\bk,i)\,\Upsilon_{\bk,i}\Bigr],
\]
where \(\Upsilon_{\bk,i}\) is the function \(\Upsilon\) of
Lemma~\ref{lem:rough} for the tuple \(\bk\) and the integer \(i\). Put
\[
 c_P=\sum_{r,\bj}\frac{c_{r,\bj}}{r!}\,c_*(\bj)\,\frac{(-1)^{J-1}}{(J-1)!},
\]
and let \(V_P\) be the combination of the functions \(V\) of
Lemma~\ref{lem:rough} with the coefficients which the functions
\(\Upsilon_{\bk,i}\) have in the display. Let \(C_P'\) be the sum of the
moduli of all the coefficients in the display, multiplied by the largest
value of \(J(\bj)\), or \(1\) if this is smaller. By
Lemma~\ref{lem:rough}(a) the second part of the display differs from
\(V_P\) by at most the combination of the functions \(V^+\) of
Lemma~\ref{lem:rough} with the moduli of the coefficients. For the first
part note that on \(I\) we have
\(0\le1-(\log m/\ell)^{J-1}\le(J-1)\log2/\ell\) and
\(0\le\Lambda/\ell\le1\), and that \(\Lambda(m)\ind_{\cM}(m)\) differs from
\(\Lambda(m)\) only if \(m\) is a power of a prime \(p\le z_0\). So
\[
 \Bigl|\Bigl(\frac{\log}{\ell}\Bigr)^{J-1}\frac{\Lambda\,\ind_{\cM}}{\ell}
 -\tL\Bigr|\le\frac J\ell\,\ind_{\cM}+\ind_{\cZ}
 \le\frac J\ell\,\Theta^++\ind_{\cZ}.
\]
Hence \eqref{eq:fPapprox} holds if \(V_P^+\) is defined as the combination
of the functions \(V^+\) just mentioned plus \(C_P'\,\Theta^+/\ell\). The
assertions on the levels and bounds follow from
Lemma~\ref{lem:rough}(b), since \(\Theta^+\) is plain visible of level
\(z_0^{u_0}\) with bound \((1,0)\) and \(\ell\ge1\). The bound
\eqref{eq:fPmass} follows from Lemma~\ref{lem:rough}(c) and from
\[
 M(\Theta^+)\le4.9\,m_s(I)\,V_s(z_0)+O\bigl(z_0^{u_0}\log2x\bigr)
 \le K\,\frac{\varepsilon}{\delta}\,\fA+O\bigl(z_0^{u_0}\log2x\bigr),
\]
which holds by \eqref{eq:sieveupper} and \eqref{eq:Vz0}. A prime
\(p\le z_0\) has at most one power in \((X/2,X]\), so \(\cZ\) has at most
\(z_0\) elements.
\end{proof}

The number \(c_P\) is not evaluated anywhere in the paper. What matters is
the structure of \eqref{eq:fPapprox}, in which \(\tL\) is the only function
which is not visible, apart from the term \(C_P'\ind_{\cZ}\) on a set of
at most \(z_0\) integers, and the fact that \(c_P\) and \(C_P'\) do not
depend on \(s\), \(I\), \(x\) or \(\delta\).

\section{The completions of a base on a dyadic shell}\label{sec:region}
In this section \(0<\varepsilon\le1/100\), \(w=x^{\varepsilon}\),
\(s\in\cS\), and \(I=(X/2,X]\) is one of the intervals \(I_{s,j}\) with
\(j<j_0\) of Section~\ref{sec:intro}. So \(s\) and \(I\) are as in
Subsection~\ref{sub:parameters}, \(P^+(s)\le w\), and
\(\ell=\log X\ge\tfrac12\log x\). The aim is
Proposition~\ref{prop:decomposition}, which writes the function \(f_s\) on
\(I\) in the form required by the sandwich principle.

\subsection{The region and its polynomial approximation}
Put
\[
 \alpha=\frac{\log w}{\ell}\in[\varepsilon,2\varepsilon],\qquad
 \beta=\frac{\log\sigma(s)}{\ell}\in[0,4\sqrt\varepsilon\,].
\]
The second range follows from \(\sigma(s)\le s^2\) and
\(s\le x^{\sqrt\varepsilon}\). Let \(\varepsilon_1\) and \(\varepsilon_2\)
be real numbers with
\[
 0<\varepsilon_1\le\frac{\varepsilon}{8},\qquad0<\varepsilon_2\le1,
\]
and put
\[
 r_{\max}=\Bigl\lfloor\frac2\varepsilon\Bigr\rfloor,\qquad
 w_-=x^{\varepsilon/4},\qquad z_2=x^{\varepsilon^2/64},\qquad
 \Theta_2^+=\Theta^+_{z_2,4}.
\]
The weight \(\Theta_2^+\) has level \(z_2^4=x^{\varepsilon^2/16}\). Let
\(\Gamma\) be the finite set of the pairs \((\beta_0,\alpha_0)\) of
integer multiples of \(\varepsilon_1\) with
\[
 -\varepsilon_1\le\beta_0\le4\sqrt\varepsilon+\varepsilon_1,\qquad
 \varepsilon-\varepsilon_1\le\alpha_0\le2\varepsilon+\varepsilon_1 .
\]
For the pair \((s,I)\) we fix a point \((\beta_0,\alpha_0)\in\Gamma\) with
\(|\beta-\beta_0|\le\varepsilon_1/2\) and
\(|\alpha-\alpha_0|\le\varepsilon_1/2\). Let \(\chi\) be the function on
the real line with
\[
 \chi(y)=0\quad(y\le-\varepsilon_1),\qquad
 \chi(y)=\frac{y+\varepsilon_1}{2\varepsilon_1}\quad(|y|\le\varepsilon_1),
 \qquad\chi(y)=1\quad(y\ge\varepsilon_1).
\]
For \(1\le r\le r_{\max}\) and \(u\in[0,1]^r\), with the coordinates in
increasing order \(u_{(1)}\le\cdots\le u_{(r)}\), put
\begin{equation}\label{eq:tfr}
 \tf_r(u)=\chi\bigl(u_{(1)}-\alpha_0\bigr)\prod_{j=1}^{r}
 \chi\bigl(\beta_0+u_{(1)}+\cdots+u_{(j-1)}-u_{(j)}\bigr).
\end{equation}
The function \(\tf_r\) is continuous and symmetric, with values in
\([0,1]\). It vanishes when \(u_{(1)}\le\alpha_0-\varepsilon_1\), and in
particular when \(\min_iu_i\le\varepsilon/2\). So the function
\(\tf_r(u)/(u_1\cdots u_r)^2\), extended by \(0\), is continuous on
\([0,1]^r\). By Weierstrass' approximation theorem, and after averaging
over the permutations of the coordinates, there is a symmetric polynomial
\(Q_r\) with
\(|\tf_r(u)/(u_1\cdots u_r)^2-Q_r(u)|\le\varepsilon_2\) on \([0,1]^r\).
Put \(P_r=Q_r\cdot(u_1\cdots u_r)^2\). Then the \(P_r\) are polynomials of
the kind considered in Subsection~\ref{sub:polynomials}, and
\begin{equation}\label{eq:weierstrass}
 \bigl|\tf_r(u)-P_r(u)\bigr|\le\varepsilon_2\,(u_1\cdots u_r)^2
 \le\varepsilon_2\min_iu_i^2\qquad(u\in[0,1]^r).
\end{equation}
For every point of \(\Gamma\) we fix such polynomials \(P_r\),
\(1\le r\le r_{\max}\), once and for all. They depend only on
\(\varepsilon\), \(\varepsilon_1\), \(\varepsilon_2\) and the point. Let
\begin{equation}\label{eq:Cstar}
 C^*=C^*(\varepsilon,\varepsilon_1,\varepsilon_2)
 =\max_{\Gamma}\bigl(C_P'+C_P+|c_P|\bigr)\ge1,
\end{equation}
with the constants of Subsection~\ref{sub:polynomials}. For \(m\in I\)
define
\[
 \tf(m)=\tf_r\Bigl(\frac{\log p_1}{\ell},\ldots,\frac{\log p_r}{\ell}\Bigr)
\]
if \(m=p_1\cdots p_r\) is squarefree with \(r\le r_{\max}\) prime factors,
and \(\tf(m)=0\) otherwise. If \(0<\delta\le\varepsilon^2/100\) and
\(z_0=x^{\delta}\), then \(\tf(m)=0\) for all \(m\) with a prime factor
\(p\le z_0\), because \(\log z_0/\ell\le\varepsilon/2\).

\begin{lemma}\label{lem:offlayers}
Let \(x\) be so large that \(4/\ell\le\varepsilon_1\) and
\(w\ge r_{\max}\). Let \(m=p_1\cdots p_r\in I\) be squarefree with primes
\(p_1<\cdots<p_r\) and \(r\le r_{\max}\), and put \(u_i=\log p_i/\ell\).
If
\[
 |u_1-\alpha_0|>2\varepsilon_1\qquad\text{and}\qquad
 \bigl|u_j-\beta_0-(u_1+\cdots+u_{j-1})\bigr|>2\varepsilon_1
 \quad(1\le j\le r),
\]
then \(f_s(m)=\tf(m)\). If \(m\in I\) is squarefree with more than
\(r_{\max}\) prime factors, then \(f_s(m)=0=\tf(m)\).
\end{lemma}
\begin{proof}
If \(u_1<\alpha_0-2\varepsilon_1\), then \(P^-(m)<w\), because
\(\alpha\ge\alpha_0-\varepsilon_1/2\). So \(f_s(m)=0\), and \(\tf(m)=0\).
Otherwise \(u_1>\alpha_0+2\varepsilon_1>\alpha\), that is,
\(P^-(m)>w\ge P^+(s)\). By Lemma~\ref{lem:base} the integer \(sm\) is
practical if and only if
\[
 p_j\le\sigma(s)\prod_{i<j}(p_i+1)+1\qquad(1\le j\le r).
\]
The logarithm of the right side is
\(\log\sigma(s)+\sum_{i<j}\log p_i+\eta_j\) with
\(0<\eta_j\le r/w+1\le2\). So the \(j\)-th condition reads
\(u_j\le\beta+\sum_{i<j}u_i+\eta_j/\ell\). The number
\(\beta+\eta_j/\ell-\beta_0\) lies in
\([-\varepsilon_1/2,\varepsilon_1/2+2/\ell]\), hence in
\([-\varepsilon_1,\varepsilon_1]\). By hypothesis the number
\(\beta_0+\sum_{i<j}u_i-u_j\) has modulus greater than \(2\varepsilon_1\).
So it has the sign of \(\beta+\sum_{i<j}u_i+\eta_j/\ell-u_j\), and the
value of \(\chi\) at it is \(1\) or \(0\) accordingly. Likewise
\(\chi(u_1-\alpha_0)=1\). Hence \(\tf(m)=f_s(m)\). For the last assertion
note that an integer \(m\le X\) with \(P^-(m)>w\) has at most
\(\log X/\log w=1/\alpha\le r_{\max}\) prime factors.
\end{proof}

\subsection{Majorants for the layers}
Let \(\cY\) be the set of the squarefree \(m\in I\) with at most
\(r_{\max}\) prime factors for which \(f_s(m)\ne\tf(m)\). By
Lemma~\ref{lem:offlayers} and its proof, every \(m=p_1\cdots p_r\in\cY\)
has \(u_1\ge\alpha_0-2\varepsilon_1\ge\varepsilon/2\), so that all its
prime factors are at least \(X^{\varepsilon/2}\ge w_-\), and it satisfies
one of the conditions
\begin{equation}\label{eq:layers}
 |u_1-\alpha_0|\le2\varepsilon_1,\qquad
 \bigl|u_j-\beta_0-(u_1+\cdots+u_{j-1})\bigr|\le2\varepsilon_1
 \quad\text{for some }j\le r .
\end{equation}
Let \(0<\delta\le\varepsilon^2/100\), and let \(z_0\) and \(\cM\) be as in
\eqref{eq:parameters}. We define five nonnegative functions on \(I\). In
these definitions \(p\) and \(q_i\) denote primes, and \(m'\) and \(d\)
positive integers. First,
\begin{align*}
 W_0(m)&=\sum_{\substack{p\mid m\\|\log p/\ell-\alpha_0|\le2\varepsilon_1}}
 \Theta_2^+(m/p),\\
 W'(m)&=\sum_{m'\mid m,\ m'\in\cU}\Theta_2^+(m/m'),\qquad
 W''(m)=\sum_{d\mid m,\ d\in\cT}\Theta_2^+(m/d),
\end{align*}
where \(\cU\) is the set of the squarefree \(m'\le X^{1-\varepsilon/4}\)
with \(P^-(m')\ge w_-\) such that, for some \(j\le\nu(m')\), the \(j\)
smallest prime factors \(q_1<\cdots<q_j\) of \(m'\) satisfy
\[
 \bigl|\log q_j-\beta_0\ell-\log(q_1\cdots q_{j-1})\bigr|
 \le2\varepsilon_1\ell,
\]
and \(\cT\) is the set of the squarefree \(d>1\) with \(P^-(d)\ge w_-\)
and
\[
 \Bigl|\frac{\log d}{\ell}-\frac{1-\beta_0}{2}\Bigr|\le2\varepsilon_1 .
\]
Second,
\begin{align*}
 W_{\mathrm{sq}}(m)&=\#\{p:\ z_0<p\le X^{1/4},\ p^2\mid m\},\\
 W_2(m)&=\varepsilon_2\Bigl[\Theta_2^+(m)
 +\sum_{\substack{p\mid m\\z_0<p\le z_2}}
 \Bigl(\frac{\log p}{\ell}\Bigr)^2\Theta^+_{(p)}(m/p)\Bigr],
\end{align*}
where \(\Theta^+_{(p)}=1*\xi^+\) for the weight \(\xi^+\) of the
fundamental lemma in Section~\ref{sec:prelim} with the set of all primes
\(q<p\), with \(y=p\) and \(u=4\). These weights exist when
\(z_0^4\ge D_0\) and \(z_2^4\ge D_0\). Finally let \(\cQ\) be the set of
the \(m\in I\) which are divisible by \(p^2\) for some prime
\(p>X^{1/4}\). Then \(\#\cQ\ll X^{3/4}\).

Each of the five functions is plain visible. Indeed, if \(m'\) has no
prime factor up to \(z_2\), then
\(\Theta_2^+(m/m')\ind[m'\mid m]=\sum_e\xi^+_{z_2,4}(e)\ind[m'e\mid m]\),
where \(e\) is coprime to \(m'\), and \(m'\) and \(e\) are determined by
their product. The same applies to \(\Theta^+_{(p)}(m/p)\). The primes
\(p\) in \(W_0\) and the elements of \(\cU\) and \(\cT\) have all their
prime factors greater than \(z_2\). The levels of \(W_0\), \(W'\), \(W''\),
\(W_{\mathrm{sq}}\) and \(W_2\) are at most
\(X^{1-\varepsilon/4}x^{\varepsilon^2/16}\le Xx^{-\varepsilon/16}\), and
their bounds are \((1,1)\) for the first four and \((\varepsilon_2,1)\)
for \(W_2\).

\begin{lemma}\label{lem:pointwise}
Let \(x\ge x_0(\varepsilon,\varepsilon_1,\delta)\).
\begin{enumerate}
\item[\textup{(a)}] \(\ind_{\cY}\le W_0+W'+W''\) on \(I\).
\item[\textup{(b)}] If \(m\in I\cap\cM\) is squarefree, then
\(|\tf(m)-f_P(m)|\le W_2(m)\), where \(f_P\) is the function
\eqref{eq:fP} for the polynomials of the point of \(\Gamma\) fixed for
\((s,I)\).
\item[\textup{(c)}] If \(m\in I\cap\cM\) is not squarefree, then
\(m\in\cQ\) or \(W_{\mathrm{sq}}(m)\ge1\).
\end{enumerate}
\end{lemma}
\begin{proof}
We take \(x\) so large that Lemma~\ref{lem:offlayers} applies and the
sieve weights exist.

(a) Let \(m=p_1\cdots p_r\in\cY\) with \(p_1<\cdots<p_r\). All prime
factors of \(m\) exceed \(z_2\). If \(|u_1-\alpha_0|\le2\varepsilon_1\),
then the term \(p=p_1\) of \(W_0(m)\) is \(\Theta_2^+(m/p_1)=1\).
Otherwise, by \eqref{eq:layers}, the condition
\(|u_j-\beta_0-(u_1+\cdots+u_{j-1})|\le2\varepsilon_1\) holds for some
\(j\le r\). Suppose first that \(j<r\), and put \(m'=m/p_r\). The \(j\)
smallest prime factors of \(m'\) are \(p_1,\ldots,p_j\), and
\(p_r\ge m^{1/r}\ge(X/2)^{\varepsilon/2}\ge X^{\varepsilon/4}\), so that
\(m'\le X^{1-\varepsilon/4}\). So \(m'\in\cU\), and the term \(m'\) of
\(W'(m)\) is \(\Theta_2^+(p_r)=1\).
Suppose now that \(j=r\), and put \(d=m/p_r\) and \(v=\log d/\ell\). Then
\(u_r=\log m/\ell-v\), where \(\log m/\ell\) lies in \([1-1/\ell,1]\), and
the condition \(|u_r-\beta_0-v|\le2\varepsilon_1\) gives
\[
 \Bigl|v-\frac{1-\beta_0}{2}\Bigr|\le\varepsilon_1+\frac1\ell
 \le2\varepsilon_1 .
\]
This forces \(d>1\), because \((1-\beta_0)/2\ge1/4>2\varepsilon_1\). So
\(d\in\cT\), and the term \(d\) of \(W''(m)\) is \(\Theta_2^+(p_r)=1\).

(b) Let \(r\) be the number of prime factors of \(m\). If \(r>r_{\max}\),
both \(\tf(m)\) and \(f_P(m)\) vanish, by the definition of \(\tf\) and
by Lemma~\ref{lem:fP}(a). If
\(r\le r_{\max}\), then by Lemma~\ref{lem:fP}(a) and
\eqref{eq:weierstrass}, \(|\tf(m)-f_P(m)|\le\varepsilon_2u_1^2\) with
\(u_1=\log P^-(m)/\ell\). Let \(p=P^-(m)\), so that \(p>z_0\). If
\(p\le z_2\), then the term \(p\) of \(W_2(m)\) is
\(\varepsilon_2u_1^2\,\Theta^+_{(p)}(m/p)=\varepsilon_2u_1^2\), since
\(m/p\) has no prime factor less than \(p\), and the other terms are
nonnegative. If \(p>z_2\), then \(\Theta_2^+(m)=1\ge u_1^2\).

(c) This is clear from the definitions.
\end{proof}

\begin{lemma}\label{lem:masses}
Let \(x\ge x_0(\varepsilon,\varepsilon_1,\delta)\). Then
\begin{align*}
 M(W_0+W'+W'')&\le K\Bigl(\frac{\varepsilon_1}{\varepsilon^{4}}
 +\frac{1}{\varepsilon^{4}\log x}\Bigr)\fA
 +O\bigl(X^{1-\varepsilon/16}\bigr),\\
 M(W_{\mathrm{sq}})&\le K\,\frac{m_s(I)}{z_0}+O\bigl(X^{1/2}\bigr),\qquad
 M(W_2)\le K\,\frac{\varepsilon_2}{\varepsilon}\,\fA
 +O\bigl(x^{\varepsilon^2/8}\bigr),
\end{align*}
with constants which depend only on \(h\).
\end{lemma}
\begin{proof}
By \eqref{eq:Vratio}, \(V_s(z_2)\le K(64/\varepsilon)V_s(w)\), so that
\begin{equation}\label{eq:Vz2}
 m_s(I)\,V_s(z_2)\le\frac{K}{\varepsilon}\,\fA .
\end{equation}
A squarefree integer \(m'\le X\) with \(P^-(m')\ge w_-\) has at most
\(4/\varepsilon\) prime factors. Since \(g_s(p)\le1/(p-1)\) for every
prime \(p\), we have for such \(m'\)
\begin{equation}\label{eq:gsrough}
 g_s(m')\le\prod_{p\mid m'}\frac{1}{p-1}\le\frac{2}{m'},
\end{equation}
when \(x\) is so large that \((1+2/w_-)^{4/\varepsilon}\le2\). If \(m'\)
has no prime factor up to \(z_2\), then
\(\Theta_2^+(m/m')=\Theta_2^+(m)\) for all multiples \(m\) of \(m'\). So
\eqref{eq:sieveupper} with \(d'=m'\) gives
\begin{equation}\label{eq:Wprime}
 M(W')\le4.9\,m_s(I)\,V_s(z_2)\sum_{m'\in\cU}\frac{2}{m'}
 +O\bigl(X^{1-\varepsilon/4}z_2^4\log2x\bigr).
\end{equation}
Every \(m'\in\cU\) can be written as \(m'=d'q_jm''\), where
\(d'=q_1\cdots q_{j-1}\) and \(m''\) are squarefree integers up to \(X\)
with all prime factors at least \(w_-\), and where \(q_j\ge w_-\) is a
prime in the interval
\(|\log q_j-\beta_0\ell-\log d'|\le2\varepsilon_1\ell\). We drop the
conditions which relate the sizes of the primes of \(d'\), \(q_j\) and
\(m''\), which enlarges the sum. By \eqref{eq:mertens},
\begin{align*}
 \sum_{m'\in\cU}\frac{1}{m'}
 &\le\Bigl(\sum_{\substack{d'\le X\text{ squarefree}\\P^-(d')\ge w_-}}
 \frac{1}{d'}\Bigr)^{2}\ \sup_{A\ge1}
 \sum_{\substack{A\le q\le A\eu^{4\varepsilon_1\ell}\\q\ge w_-}}\frac1q\\
 &\le\Bigl(\frac{K\log X}{\log w_-}\Bigr)^{2}
 \Bigl(\frac{4\varepsilon_1\ell}{\log w_-}+\frac{K}{\log w_-}\Bigr)
 \le\frac{K}{\varepsilon^{2}}
 \Bigl(\frac{\varepsilon_1}{\varepsilon}
 +\frac{1}{\varepsilon\log x}\Bigr).
\end{align*}
With \eqref{eq:Vz2} and \eqref{eq:Wprime} this gives
\(M(W')\le K(\varepsilon_1\varepsilon^{-4}+\varepsilon^{-4}/\log x)\fA
+O(X^{1-\varepsilon/8})\).

For \(W_0\) the primes \(p\) lie in the interval
\([X^{\alpha_0-2\varepsilon_1},X^{\alpha_0+2\varepsilon_1}]\), whose lower
end is at least \(w_-\). So \(\sum_pg_s(p)\le
K(\varepsilon_1/\varepsilon+1/(\varepsilon\log x))\), and by
\eqref{eq:sieveupper} and \eqref{eq:Vz2}
\[
 M(W_0)\le K\Bigl(\frac{\varepsilon_1}{\varepsilon^{2}}
 +\frac{1}{\varepsilon^{2}\log x}\Bigr)\fA+O\bigl(x^{3\varepsilon}\bigr).
\]

For \(W''\), the elements of \(\cT\) lie in an interval
\([A,A\eu^{4\varepsilon_1\ell}]\) with
\(A=X^{(1-\beta_0)/2-2\varepsilon_1}\ge X^{1/5}\ge w_-^5\). For
\(B\ge w_-^5\) the number of integers in \((B,2B]\) without prime factors
less than \(w_-\) is \(\ll B/\log w_-\). This follows from the fundamental
lemma of Section~\ref{sec:prelim} for the set of the primes \(p<w_-\),
with \(g(p)=1/p\) and \(u=4\), since the remainder is at most
\(w_-^4\le B/w_-\). Covering the interval by intervals \((B,2B]\) we get
\(\sum_{d\in\cT}1/d\le K(4\varepsilon_1\ell+1)/\log w_-\). With
\eqref{eq:gsrough}, \eqref{eq:sieveupper} and \eqref{eq:Vz2},
\[
 M(W'')\le K\Bigl(\frac{\varepsilon_1}{\varepsilon^{2}}
 +\frac{1}{\varepsilon^{2}\log x}\Bigr)\fA+O\bigl(X^{0.7}\bigr).
\]
The three bounds together give the first assertion.

For \(W_{\mathrm{sq}}\) we use Lemma~\ref{lem:plainmass} and
\(\sum_{p>z_0}g_s(p^2)\le4/z_0\). The number of moduli \(p^2\) is at most
\(X^{1/4}\).

For \(W_2\), the first term contributes at most
\(\varepsilon_2(K/\varepsilon)\fA+O(z_2^4\log2x)\), by
\eqref{eq:sieveupper} and \eqref{eq:Vz2}. In the second term
\(\Theta^+_{(p)}(m/p)=\Theta^+_{(p)}(m)\) for the multiples \(m\) of
\(p\). By Lemma~\ref{lem:sievemass} for the set of the primes \(q<p\),
with \(d'=p\), and by \(V_s(p^-)\le K(\log w/\log p)V_s(w)\), which follows
from \eqref{eq:Vratio}, the second term contributes at most
\[
 \varepsilon_2\,K\,\fA\sum_{z_0<p\le z_2}
 \Bigl(\frac{\log p}{\ell}\Bigr)^2\frac2p\cdot\frac{\log w}{\log p}
 +O\bigl(z_2^5\log2x\bigr)
 \le K\,\varepsilon_2\,\varepsilon^{3}\,\fA+O\bigl(z_2^5\log2x\bigr).
\]
Here we used \eqref{eq:mertens} in the form
\(\sum_{p\le z_2}\log p/p\ll\log z_2\), and
\(\log w\log z_2/\ell^2\le\varepsilon^3/16\). Since
\(z_2^5\log2x\le x^{\varepsilon^2/8}\) for large \(x\), the last assertion
follows.
\end{proof}

\subsection{The decomposition}
\begin{proposition}\label{prop:decomposition}
Fix \(\varepsilon\), \(\varepsilon_1\), \(\varepsilon_2\) and \(\delta\)
with \(0<\varepsilon\le1/100\), \(0<\varepsilon_1\le\varepsilon/8\),
\(0<\varepsilon_2\le1\) and \(0<\delta\le\varepsilon^2/100\), and let
\(u_0=\delta^{-1/4}\). There are a constant \(K_9\ge1\), which depends
only on \(h\) and not on the four parameters, and a number
\(x_0=x_0(h,\varepsilon,\varepsilon_1,\varepsilon_2,\delta)\) such that the
following holds for all \(x\ge x_0\), all \(s\in\cS\) and all \(j<j_0\).
Let \(I=I_{s,j}\), let \(c_P\), \(V_P\) and \(V_P^+\) be the objects of
Proposition~\ref{prop:fP} for the polynomials of the point of \(\Gamma\)
fixed for \((s,I)\), and put
\[
 V^+=V_P^++W_0+W'+W''+(C^*+1)\,W_{\mathrm{sq}}+W_2 .
\]
Then on \(I\)
\begin{equation}\label{eq:decomposition}
 f_s=c_P\,\tL+V_P+\Delta,\qquad
 |\Delta|\le V^++(C^*+2)\,\ind_{\cZ\cup\cQ},
\end{equation}
and
\begin{equation}\label{eq:massVplus}
\begin{aligned}
 M(V^+)\le K_9\Bigl[&C^*\varepsilon\Bigl(u_0^{-u_0/2}\delta^{-2}
 +\delta(u_0+2)^3+\frac{1}{\delta\ell}\Bigr)
 +\frac{\varepsilon_1}{\varepsilon^{4}}
 +\frac{\varepsilon_2}{\varepsilon}
 +\frac{1}{\varepsilon^{4}\log x}\Bigr]\fA\\
 &+K_9\,C^*\,Xx^{-\delta}.
\end{aligned}
\end{equation}
The function \(V^+\) is nonnegative and plain visible of level at most
\(Xx^{-2\delta}\) with bound \((5C^*+5,1)\).
\end{proposition}
\begin{proof}
The first relation of \eqref{eq:decomposition} defines \(\Delta\). Write
\[
 \Delta=(f_s-\tf)+(\tf-f_P\,\ind_{\cM})
 +(f_P\,\ind_{\cM}-c_P\,\tL-V_P).
\]
By \eqref{eq:fPapprox} the third bracket is at most
\(V_P^++C^*\ind_{\cZ}\) in modulus. Outside \(\cM\) the function \(f_s\)
vanishes because \(z_0<w\), the function \(\tf\) vanishes by the remark
which follows its definition, and \(f_P\ind_{\cM}\) vanishes trivially. On
the
squarefree \(m\in\cM\) we have
\(|f_s-\tf|\le\ind_{\cY}\le W_0+W'+W''\) by
Lemmas~\ref{lem:offlayers} and~\ref{lem:pointwise}(a), and
\(|\tf-f_P|\le W_2\) by Lemma~\ref{lem:pointwise}(b). On the \(m\in\cM\)
which are not squarefree we have \(\tf=0\), \(|f_s|\le1\) and
\(|f_P|\le C_P\le C^*\) by Lemma~\ref{lem:fP}(b), and
\(W_{\mathrm{sq}}\ge1\) or \(m\in\cQ\) by Lemma~\ref{lem:pointwise}(c).
The sets \(\cZ\) and \(\cQ\) are disjoint. This proves
\eqref{eq:decomposition}.

The bound \eqref{eq:massVplus} follows from \eqref{eq:fPmass} and
Lemma~\ref{lem:masses}. For the term with \(W_{\mathrm{sq}}\) note that
\(\fA\ge m_s(I)/(K\log w)\) by \eqref{eq:fAasymp} and \eqref{eq:Sstar},
so that \(m_s(I)/z_0\le\fA/\log x\) for large \(x\), and that
\((C^*+1)/\log x\le C^*\varepsilon/(\delta\ell)\). The terms
\(X^{1-\varepsilon/16}\), \(C^*X^{1/2}\) and \(x^{\varepsilon^2/8}\) are
at most \(C^*Xx^{-\delta}\). The last assertion follows from the levels
and bounds stated in Proposition~\ref{prop:fP} and before
Lemma~\ref{lem:pointwise}, since \(2\delta\le\varepsilon/16\).
\end{proof}

The threshold \(x_0\) of Proposition~\ref{prop:decomposition} cannot be
chosen independently of \(\delta\). The proof needs \(z_0=x^{\delta}\) to
be large, it needs \(z_0^{u_0}=x^{\delta^{3/4}}\ge D_0\) and
\(z_0^4\ge D_0\) for the sieve weights, and it needs \(x^{\delta}\) to
exceed a multiple of \(\log x\log w\) for the term with
\(W_{\mathrm{sq}}\). On the other hand the polynomials and the constant
\(C^*\) do not depend on \(\delta\). In the proof of
Theorem~\ref{thm:transfer} they are fixed before \(\delta\) is chosen, and
\(x\) is taken large after \(\delta\).

\section{Proof of the transfer theorem}\label{sec:transfer}

\subsection{The reference function}
The next lemma supplies the hypotheses \eqref{eq:U} and \eqref{eq:N} of
the sandwich principle. The factor \(1+\varpi\) in \eqref{eq:U} comes from
the upper bound of the linear sieve at the level \(X^{1-\varpi/8}\), which
exceeds the expected number of primes by a factor close to \(2\).

\begin{lemma}\label{lem:reference}
Assume Hypothesis EH. Let \(0<\varepsilon\le1/100\) and
\(0<\varpi\le1\). There is a number \(x_0=x_0(h,\varpi)\) such that the
following holds for \(x\ge x_0\). Let \(s\le x^{\sqrt\varepsilon}\) be an
even positive integer with \(\gcd(s,h)=1\), and let \(I=(X/2,X]\) with
\(X\ge x^{1/2}\) and \(sX\le x\). Then the conditions \eqref{eq:U} and
\eqref{eq:N} of Proposition~\ref{prop:sandwich} hold with this
\(\varpi\), with \(N_2=KX^{1/2}\log x\) and with
\begin{equation}\label{eq:RU}
 R^U=R^U_{s,I}=\sum_{d<X^{1-\varpi/8}}\bigl(r(sd)+K\log2x\bigr)+2X^{1/2}.
\end{equation}
For every family of such pairs \((s,I)\) with at most \(\log x\)
intervals \(I\) for each \(s\), and every \(A\ge0\),
\begin{equation}\label{eq:RUsum}
 \sum_{(s,I)}R^U_{s,I}\ll_{\varpi,A}\frac{x}{(\log x)^{A}} .
\end{equation}
Moreover
\begin{equation}\label{eq:N1}
 N_1=\Bigl(1+O\Bigl(\frac{1}{\log x}\Bigr)\Bigr)
 \frac{\Sing_h^*(s)\,m_s(I)}{\ell},
\end{equation}
and if \(P^+(s)\le w\) and \(x\ge x_0(h,\varepsilon)\), then
\(K^{-1}(\log w/\ell)\fA\le N_1\le K(\log w/\ell)\fA\).
\end{lemma}
\begin{proof}
A prime \(p\in I\) satisfies \(p>X/2>\max(w,|h|,s)\), so \(p\nmid sh\) and
\[
 a^\circ(sp)=\Sing_h(s)\,\frac{p-1}{p-2}\cdot\frac{1}{\log(sp+h)} .
\]
By the prime number theorem \eqref{eq:pnt},
\[
 \sum_{p\in I}\frac{\log p}{\ell}\,a^\circ(sp)
 =\Bigl(1+O\Bigl(\frac{1}{\log x}\Bigr)\Bigr)
 \frac{\Sing_h(s)\,X/2}{\ell\,\log(sX)},
 \qquad
 m_s(I)=\Bigl(1+O\Bigl(\frac{1}{\log x}\Bigr)\Bigr)
 \frac{s}{\varphi(s)}\cdot\frac{X/2}{\log(sX)} .
\]
There are at most \(2X^{1/2}\) prime powers \(p^k\in I\) with \(k\ge2\),
and \(a^\circ(n)\le K\log\log x\) for \(n\le x\). This gives
\eqref{eq:N1}. It also gives \eqref{eq:N} with \(N_2=KX^{1/2}\log x\),
since \(\lambda(p)=-1\), so that the primes do not contribute to
\(M(\lambda\tL)+N_1\). The last assertion of the lemma follows from
\eqref{eq:N1}, \eqref{eq:fAasymp} and \eqref{eq:Sstar}, when \(x\) is so
large that \(w\ge\max(|h|,3)\) and the factor \(1+O(1/\log w)\) of
\eqref{eq:fAasymp} lies between \(1/2\) and \(2\).

We turn to \eqref{eq:U}. Since \(a\ge0\), the sum on the left of
\eqref{eq:U} is at least \(-N_1\). For the upper bound let \(\cA\) be the
list of the \(m\in I\) for which \(sm+h\) is prime. For squarefree \(d\)
composed of primes which do not divide \(h\), the number of elements of
\(\cA\) divisible by \(d\) is \(\sum_{m\in I,\,d\mid m}a(sm)\), and by
Lemma~\ref{lem:intervals} and the definition of \(r\) it equals
\[
 g_s(d)\,m_s(I)+R_d,\qquad|R_d|\le r(sd)+K\log2x .
\]
We apply \eqref{eq:iwupper} to \(\cA\) with the set of the primes which
do not divide \(h\), with \(X_0=m_s(I)\) and the density \(g_s\). On these
primes \(0<g_s(p)<1\), and \eqref{eq:iw13} holds with an absolute
constant, as was noted after \eqref{eq:gsaxiom}. We take
\[
 y=X^{1-\varpi/8},\qquad z=y^{1/2}.
\]
Every prime \(p\in I\) exceeds \(z\). So the number of primes \(p\in I\)
with \(sp+h\) prime is at most \(S^{<}(\cA,z)\), and since
\(g_s(p)=0\) for \(p\mid h\),
\[
 S^{<}(\cA,z)<m_s(I)\,V_s(z^-)
 \bigl\{F_1(2)+\eu^{\sqrt K}Q(2)(\log y)^{-1/3}\bigr\}
 +\sum_{d<y}|R_d| .
\]
Here \(F_1(2)=\eu^{\gamma}\), and
\(V_s(z^-)=\eu^{-\gamma}\Sing_h^*(s)(1+O(1/\log z))/\log z\) by
\eqref{eq:Vs}, which applies because \(z>\max(s,|h|,3)\). With
\(\log z=(1-\varpi/8)\ell/2\), with \eqref{eq:N1}, and with the bound for
the number of prime powers in \(I\), we get
\[
 \sum_{m\in I}a(sm)\,\tL(m)
 \le2X^{1/2}+\Bigl(\frac{2}{1-\varpi/8}+o(1)\Bigr)N_1+\sum_{d<y}|R_d|
 \le\Bigl(2+\frac\varpi2\Bigr)N_1+R^U
\]
for \(x\ge x_0(h,\varpi)\), where the term \(o(1)\) tends to zero as
\(x\to\infty\) uniformly in \(s\) and \(I\). Subtracting \(N_1\) gives
\eqref{eq:U}.

It remains to prove \eqref{eq:RUsum}. The moduli \(sd\) in \eqref{eq:RU}
satisfy \(sd<sX^{1-\varpi/8}\le xX^{-\varpi/8}\le x^{1-\varpi/16}\). So
the sum of the terms \(r(sd)\) over the family is
\(\ll_{\varpi,A}x/(\log x)^A\) by \eqref{eq:Remsum}, applied to the plain
visible functions with all coefficients equal to \(1\). The remaining
terms of \(R^U_{s,I}\) are \(\ll(x/s)^{1-\varpi/8}\log2x\), and
\[
 \sum_{s\le x^{\sqrt\varepsilon}}\log x\cdot
 \Bigl(\frac xs\Bigr)^{1-\varpi/8}\log2x
 \ll x^{1-\varpi/8+\sqrt\varepsilon\,\varpi/8}\log^3x
 \ll_{\varpi}x^{1-\varpi/16} .
\]
\end{proof}

\subsection{Visible functions and the Liouville function in the model}
\begin{lemma}\label{lem:lambdaAP}
There is an absolute constant \(c>0\) such that for every even positive
integer \(k\) with \(\gcd(k,h)=1\), every interval \((M_1,M_2]\) with
\(M_1\ge0\) and \(M_2\ge2\), and every monotone function \(\psi\) from
\((M_1,M_2]\) to \([0,1]\),
\[
 \Bigl|\sum_{M_1<m\le M_2}\lambda(m)\,\Sing_h(km)\,\psi(m)\Bigr|
 \le K\,\Sing_h(k)\,M_2\exp\bigl(-c\sqrt{\log M_2}\,\bigr).
\]
The same bound holds with a product of two monotone functions with values
in \([0,1]\) in place of \(\psi\).
\end{lemma}
\begin{proof}
For such \(k\) we have \(\Sing_h(km)=\Sing_h(k)\,\varkappa_k(m)\), where
\[
 \varkappa_k(m)=\ind[\gcd(m,h)=1]
 \prod_{p\mid m,\ p\nmid2kh}\frac{p-1}{p-2}.
\]
Further \(\varkappa_k=1*\varrho_k\), where \(\varrho_k\) is the
multiplicative function supported on the squarefree integers with
\(\varrho_k(p)=-1\) for \(p\mid h\), \(\varrho_k(p)=1/(p-2)\) for
\(p\nmid2kh\), and \(\varrho_k(p)=0\) for the other primes. Since
\(\lambda\) is completely multiplicative, for \(M\ge1\)
\[
 \sum_{m\le M}\lambda(m)\,\varkappa_k(m)
 =\sum_{f\ge1}\varrho_k(f)\,\lambda(f)\sum_{m'\le M/f}\lambda(m').
\]
By \eqref{eq:pnt} the inner sum is
\(\ll(M/f)\exp(-c\sqrt{\log(2M/f)})\) for \(f\le M^{1/2}\), and it is at
most \(M/f\) in modulus for all \(f\). The Euler product of
\(\sum_f|\varrho_k(f)|f^{-1/2}\) is bounded in terms of \(h\), uniformly in
\(k\). So \(\sum_f|\varrho_k(f)|/f\le K\) and
\(\sum_{f>M^{1/2}}|\varrho_k(f)|/f\le KM^{-1/4}\). Hence
\[
 \Bigl|\sum_{m\le M}\lambda(m)\,\varkappa_k(m)\Bigr|
 \le K\,M\exp\bigl(-c\sqrt{\log2M}\,\bigr)\qquad(M\ge1),
\]
with a smaller constant \(c\), uniformly in \(k\). The assertions for
intervals and for monotone weights follow from Lemma~\ref{lem:abel},
because the right side of the last display is, up to a constant factor,
an increasing function of \(M\).
\end{proof}

\begin{lemma}\label{lem:orth}
Let \(\varepsilon\), \(\delta\), \(s\) and \(I\) be as in
Subsection~\ref{sub:parameters}, let \(x\ge x_0(\delta)\), and let \(V_P\)
and \(C_P'\) be the function and the constant of
Proposition~\ref{prop:fP} for a family of polynomials. Then
\[
 \bigl|M(\lambda V_P)\bigr|
 \le K\,C_P'\,X\,(\log x)^{3}\exp\bigl(-c\sqrt{\delta\log x}\,\bigr).
\]
\end{lemma}
\begin{proof}
The function \(V_P\) is a combination, with coefficients whose moduli
have sum at most \(C_P'\), of functions \(V\) of Lemma~\ref{lem:rough}. For
such a function, with the notation of the proof of
Lemma~\ref{lem:rough}(b),
\[
 M(\lambda V)=\sum_{e}\ \sum_{d\in\cM,\ d\le X/Y}\xi^+(e)\,
 \frac{\mu_{\bk}(d)}{\ell^{\,J-k_r}}
 \sum_{m\in I,\ de\mid m}a^\circ(sm)\,\lambda(m)\,\psi_d(m).
\]
In the inner sum write \(m=dem'\). Then
\(\lambda(m)=\lambda(de)\lambda(m')\), and \(a^\circ(sm)\) is the quotient
of \(\Sing_h(sdem')\) by \(\log(sdem'+h)\). The terms with
\(\psi_d(m)\ne0\) have \(m\ge dY\), that is,
\(m'\ge Y/e\ge x^{2\delta}\). On the interval of these \(m'\) the weight
\(\psi_d(dem')/\log(sdem'+h)\) is the product of a nondecreasing and a
nonincreasing function with values in \([0,1]\). If \(\gcd(sde,h)>1\) the
inner sum vanishes. Otherwise Lemma~\ref{lem:lambdaAP}, with the even
integer \(sde\) in place of \(k\), bounds the inner sum by
\[
 K\,\Sing_h(sde)\,\frac{X}{de}\exp\bigl(-c\sqrt{2\delta\log x}\,\bigr).
\]
Finally \(|\xi^+(e)|\le1\), \(|\mu_{\bk}(d)|\le\ell^{\,J-k_r}\),
\(\Sing_h(n)\le K\log\log x\) for \(n\le x\), and
\(\sum_{d\le X}\sum_{e\le x}1/(de)\ll(\log x)^2\).
\end{proof}

\subsection{The sum of the normalisations}
\begin{lemma}\label{lem:ambient}
For \(0<\varepsilon\le1/100\) and \(x\ge x_0(h,\varepsilon)\),
\[
 \sum_{s\in\cS}\ \sum_{j<j_0}\fA_{s,j}
 \le K\,\frac{x}{\varepsilon\,(\log x)^2}.
\]
\end{lemma}
\begin{proof}
By \eqref{eq:fAasymp} and \eqref{eq:Sstar},
\[
 \fA_{s,j}\le K\,\frac{m_s(I_{s,j})}{\log w}
 \le K\,\frac{x_j}{\varphi(s)\,\log x\,\log w}.
\]
For \(s\in\cS\) the inequalities \(\sigma(s)+1\ge w\) and
\(\sigma(s)\le s^2\) give \(s>w^{0.49}\) when \(x\) is large, and
\(1/\varphi(s)\ll\sigma(s)/s^2\). By \eqref{eq:PWtail} with \(\alpha=1\),
\(y=w\) and \(y_0=w^{0.49}\),
\[
 \sum_{\substack{s\in\B,\ P^+(s)\le w\\s>w^{0.49}}}
 \frac{1}{s}\cdot\frac{\sigma(s)}{s}
 \ll\int_{0.49}^{\infty}\eu^{-v/3}\,\frac{\dd v}{v}\ll1 .
\]
Since \(\sum_jx_j\le2x\) and \(\log w=\varepsilon\log x\), the lemma
follows.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:transfer}}
Let \(h\), \(\varepsilon\) and \(\varpi\) be given, with
\(0<\varepsilon\le1/100\) and \(0<\varpi\le1\). We choose the remaining
parameters in the following order.

\emph{First}, with the constant \(K_9\ge1\) of
Proposition~\ref{prop:decomposition}, which depends only on \(h\), put
\[
 \varepsilon_1=\min\Bigl(\frac{\varepsilon}{8},\,
 \frac{\varpi\,\varepsilon^{4}}{100K_9}\Bigr),\qquad
 \varepsilon_2=\frac{\varpi\,\varepsilon}{100K_9}.
\]
This fixes the set \(\Gamma\), the polynomials attached to its points, and
the constant \(C^*\) of \eqref{eq:Cstar}. They depend only on \(h\),
\(\varepsilon\) and \(\varpi\).

\emph{Second}, choose \(\delta\) with \(0<\delta\le\varepsilon^2/100\) so
small that, with \(u_0=\delta^{-1/4}\),
\[
 K_9\,C^*\,\varepsilon\bigl(u_0^{-u_0/2}\delta^{-2}+\delta(u_0+2)^3\bigr)
 \le\frac{\varpi}{100}.
\]
This is possible, because both terms in the bracket tend to zero with
\(\delta\). The number \(\delta\) depends only on \(h\), \(\varepsilon\)
and \(\varpi\).

\emph{Third}, let \(x\ge x_0\), where \(x_0=x_0(h,\varepsilon,\varpi)\) is
so large that Proposition~\ref{prop:decomposition} applies, that
Lemma~\ref{lem:reference} applies with \(\varpi/4\) in place of
\(\varpi\), that Lemmas~\ref{lem:orth} and~\ref{lem:ambient} apply, and
that for all \(s\in\cS\) and \(j<j_0\)
\[
 K_9\Bigl[\frac{C^*\varepsilon}{\delta\ell}
 +\frac{1}{\varepsilon^{4}\log x}\Bigr]\fA_{s,j}+K_9\,C^*\,Xx^{-\delta}
 \le\frac{\varpi}{100}\,\fA_{s,j},\qquad
 a^\circ(n)\le1\quad(n>x^{1/2}).
\]
The first condition can be met because
\(\fA_{s,j}\ge X/(K\log x\log w)\), by \eqref{eq:fAasymp} and
\eqref{eq:Sstar}. Further conditions on \(x_0\) will be imposed at the end
of the proof. With these choices \eqref{eq:massVplus} gives
\begin{equation}\label{eq:Vplussmall}
 M(V^+)\le\frac{4\varpi}{100}\,\fA_{s,j}\le\frac{\varpi}{16}\,\fA_{s,j}
 \qquad(s\in\cS,\ j<j_0).
\end{equation}

Fix \(s\in\cS\) and \(j<j_0\), and write \(I=I_{s,j}\). By
Proposition~\ref{prop:decomposition},
\(f_s=c_P\tL+V_P+\Delta\) with
\(|\Delta|\le V^++(C^*+2)\ind_{\cZ\cup\cQ}\). We truncate \(\Delta\). Put
\[
 \Delta'=\max\bigl(-V^+,\min(V^+,\Delta)\bigr),\qquad
 \Delta''=\Delta-\Delta' .
\]
Then \(|\Delta'|\le V^+\) on \(I\) and
\(|\Delta''|\le(C^*+2)\ind_{\cZ\cup\cQ}\). Note that \(\Delta\) itself
need not be bounded on \(\cQ\), because \(V_P\) is not. Let
\[
 f'=f_s-\Delta''=c_P\,\tL+V_P+\Delta' .
\]
We apply Proposition~\ref{prop:sandwich} to \(f'\), with \(V=V_P\), with
the function \(V^+\) of Proposition~\ref{prop:decomposition}, and with
\(\varpi/4\) in place of \(\varpi\), where \(N_2\) and \(R^U=R^U_{s,I}\)
are the quantities of Lemma~\ref{lem:reference} for \(\varpi/4\). Since
\(|c_P|\le C^*\), this gives
\begin{align*}
 \Bigl|\sum_{m\in I}(a-a^\circ)(sm)f'(m)\Bigr|
 \le{}&\Bigl(1+\frac\varpi4\Bigr)\bigl|M(\lambda f')\bigr|
 +\Bigl(3+\frac\varpi4\Bigr)M(V^+)
 +2\bigl(|M(\lambda V_P)|+C^*N_2\bigr)\\
 &+C^*R^U+\Rem_s(V_P)+\Rem_s(V^+).
\end{align*}
Since \(0\le a\le1\) and \(0\le a^\circ\le1\) on the integers \(sm\) with
\(m\in I\), and since \(\cZ\cup\cQ\) has \(\ll z_0+X^{3/4}\) elements,
\[
 \Bigl|\sum_{m\in I}(a-a^\circ)(sm)\Delta''(m)\Bigr|
 +2\,\bigl|M(\lambda\Delta'')\bigr|\le K\,C^*\bigl(z_0+X^{3/4}\bigr).
\]
Now \(M(\lambda f_s)=\cD_{s,j}\) by \eqref{eq:PF}. Hence
\begin{equation}\label{eq:shellbound}
 \Bigl|\sum_{m\in I}(a-a^\circ)(sm)f_s(m)\Bigr|
 \le\Bigl(1+\frac\varpi4\Bigr)\bigl|\cD_{s,j}\bigr|+4M(V^+)+R_{s,j},
\end{equation}
where
\[
 R_{s,j}=2\bigl(|M(\lambda V_P)|+C^*N_2\bigr)+C^*R^U_{s,I}
 +\Rem_s(V_P)+\Rem_s(V^+)+K\,C^*\bigl(z_0+X^{3/4}\bigr).
\]
By \eqref{eq:Vplussmall}, \(4M(V^+)\le\varpi\,\fA_{s,j}\). So
\eqref{eq:shellbound} implies \eqref{eq:transfer}.

It remains to bound the sum of the \(R_{s,j}\). The functions \(V_P\) and
\(V^+\) are visible of levels at most \(Xx^{-2\delta}\), with bounds
\((C^*,0)\) and \((5C^*+5,1)\). So the moduli \(sd\) in \(\Rem_s(V_P)\)
and \(\Rem_s(V^+)\) are at most \(sXx^{-2\delta}\le x^{1-2\delta}\). For
each \(s\) there are at most \(j_0\le\log x\) values of \(j\). By
\eqref{eq:Remsum} with \(\vartheta=1-2\delta\),
\[
 \sum_{s\in\cS}\ \sum_{j<j_0}\bigl(\Rem_s(V_P)+\Rem_s(V^+)\bigr)
 \ll_{\delta,A}C^*\,\frac{x}{(\log x)^{A}}
\]
for every \(A\). By \eqref{eq:RUsum} the sum of the terms \(C^*R^U_{s,I}\)
is \(\ll_{\varpi,A}C^*x/(\log x)^A\). By Lemma~\ref{lem:orth}, by
\(C_P'\le C^*\) and by
\[
 \sum_{s\in\cS}\ \sum_{j<j_0}X_{s,j}
 \le2x\sum_{s\le x}\frac1s\ll x\log x,
\]
the terms \(2|M(\lambda V_P)|\) contribute
\(\ll C^*x(\log x)^{4}\exp(-c\sqrt{\delta\log x})\). Finally the number of
pairs \((s,j)\) is at most \(x^{\sqrt\varepsilon}\log x\), so
\[
 \sum_{s\in\cS}\ \sum_{j<j_0}
 \bigl(C^*N_2+C^*z_0+C^*X^{3/4}\bigr)
 \ll C^*\,x^{3/4+\sqrt\varepsilon}\log^2x .
\]
All these bounds are \(o(x/(\log x)^3)\) as \(x\to\infty\), for fixed
\(h\), \(\varepsilon\) and \(\varpi\). We enlarge \(x_0\) so that their sum
is at most \(x/(\log x)^3\) for \(x\ge x_0\). This proves the first part of
the theorem. The inequality \eqref{eq:transfersum} follows by summing
\eqref{eq:transfer} over \(s\in\cS\) and \(j<j_0\) and using
Lemma~\ref{lem:ambient}. \qed

\section{The parity functional, the exceptional set, and the proof of
Theorem~\ref{thm:main}}\label{sec:main}
In this section \(0<\varepsilon\le1/100\) and \(w=x^{\varepsilon}\). No
hypothesis on primes in arithmetic progressions is used before the proof
of Theorem~\ref{thm:main}.

\subsection{The parity functional}
\begin{lemma}\label{lem:weightedD}
For all real numbers \(2\le w\le y\),
\[
 \sum_{\substack{s\in\B,\ s\le y\\P^+(s)\le w}}\Sing_h(s)\,
 \bigl|D_{s,w}(y/s)\bigr|
 \le K\,\frac{y}{\log y}\Bigl(\frac{\log w}{\log y}\Bigr)^{\kappa/2}.
\]
\end{lemma}
\begin{proof}
By the Cauchy--Schwarz inequality and \(|D_{s,w}|\le N_{s,w}\), the left
side is at most
\[
 \Bigl(\sum_s\Sing_h(s)^2\,N_{s,w}(y/s)\Bigr)^{1/2}
 \Bigl(\sum_s\bigl|D_{s,w}(y/s)\bigr|\Bigr)^{1/2},
\]
where both sums are over the practical \(s\le y\) with \(P^+(s)\le w\).
By \eqref{eq:Sstar} we have
\(\Sing_h(s)^2\le K(\sigma(s)/s)^6\le K(\sigma(n)/n)^6\) for every
multiple \(n\) of \(s\). The products \(st\) with \(s\) as in the sum and
\(t\in\cC_w(s)\), \(t\le y/s\), are distinct practical numbers up to
\(y\), by Lemma~\ref{lem:base}. So the first sum is at most
\(K\sum_{n\le y,\,n\in\B}(\sigma(n)/n)^6\ll y/\log y\), by
\eqref{eq:PWall}. The second sum is bounded by
Theorem~\ref{thm:summed}.
\end{proof}

\begin{proposition}\label{prop:parity}
For \(0<\varepsilon\le1/100\) and \(x\ge x_0(h,\varepsilon)\),
\[
 \cD(x,\varepsilon)\le K\,\varepsilon^{\kappa/2}\,\frac{x}{(\log x)^2}.
\]
\end{proposition}
\begin{proof}
Let \(s\in\cS\) and \(j<j_0\), and write \(I=I_{s,j}=(X/2,X]\). For
\(m\in I\) we have \(f_s(m)=1\) if and only if \(m\in\cC_w(s)\), by
Lemma~\ref{lem:base}. Let \(m\in I\cap\cC_w(s)\). Then
\(\gcd(m,h)=1\), because \(w>|h|\), and
\[
 a^\circ(sm)=\frac{\Sing_h(s)}{\log(sm+h)}
 \prod_{p\mid m}\frac{p-1}{p-2}.
\]
The integer \(m\) has at most \(1/\varepsilon\) prime factors, all greater
than \(w\), so the product lies between \(1\) and
\(1+4/(\varepsilon w)\). Also \(sm\in J_j\), so
\(1/\log(sm+h)=(1+O(1/\log x))/\log x_j\). Hence, for
\(x\ge x_0(\varepsilon)\),
\[
 \cD_{s,j}=\frac{\Sing_h(s)}{\log x_j}
 \bigl(D_{s,w}(X)-D_{s,w}(X/2)\bigr)
 +O\Bigl(\frac{\Sing_h(s)\,\#(I\cap\cC_w(s))}{(\log x)^2}\Bigr).
\]
We sum over \(s\) and \(j\). For the \(O\)-terms we use
\(\Sing_h(s)\le K(\sigma(s)/s)^3\le K(\sigma(sm)/(sm))^3\) and the fact
that the integers \(sm\) are distinct practical numbers up to \(x\). By
\eqref{eq:PWall} their total is
\[
 \ll\frac{1}{(\log x)^2}\sum_{n\le x,\ n\in\B}
 \Bigl(\frac{\sigma(n)}{n}\Bigr)^3\ll\frac{x}{(\log x)^3}.
\]
For the main terms note that \(X=x_j/s\) and \(X/2=x_{j+1}/s\), and that
\(s\le x^{\sqrt\varepsilon}\le x_{j+1}\) and \(w\le x_{j+1}\). So
Lemma~\ref{lem:weightedD}, applied with \(y=x_j\) and with \(y=x_{j+1}\),
gives
\[
 \sum_{s\in\cS}\frac{\Sing_h(s)}{\log x_j}
 \bigl|D_{s,w}(X)-D_{s,w}(X/2)\bigr|
 \le\frac{K}{\log x_j}\sum_{i\in\{j,\,j+1\}}\frac{x_i}{\log x_i}
 \Bigl(\frac{\log w}{\log x_i}\Bigr)^{\kappa/2}
 \le K\,\varepsilon^{\kappa/2}\,\frac{x_j}{(\log x)^2}.
\]
Here we used \(\log x_{j+1}\ge(1-\sqrt\varepsilon)\log x\). Since
\(\sum_jx_j\le2x\), the proposition follows.
\end{proof}

\begin{remark}\label{rem:weighted}
Only the bound of Theorem~\ref{thm:summed} at the two ends of each dyadic
shell is used here, through the Cauchy--Schwarz inequality, and this is
why the exponent is \(\kappa/2\). If one repeats the proof of
Theorem~\ref{thm:summed} with the weight \((\sigma(s)/s)^3\) attached to
\(s\), using \eqref{eq:PWsmooth} with \(\alpha=3\) in the partial
summations, one obtains the bound of Lemma~\ref{lem:weightedD} with the
exponent \(\kappa\) in place of \(\kappa/2\), and then
Proposition~\ref{prop:parity} with \(\varepsilon^{\kappa}\). We do not
need this and omit the details.
\end{remark}

\subsection{The exceptional set}
Let \(\cX=\cX(x,\varepsilon)\) be the set of the practical numbers
\(n\le x\) which are not of the form \(n=sm\) with \(s\in\cS\),
\(m\in I_{s,j}\) for some \(j<j_0\), and \(P^-(m)>w\).

\begin{proposition}\label{prop:exceptional}
For \(0<\varepsilon\le1/100\) and \(x\ge x_0(h,\varepsilon)\),
\[
 \sum_{n\in\cX}\bigl(a(n)+a^\circ(n)\bigr)
 \le K\Bigl(\eu^{-1/(21\varepsilon)}
 +\varepsilon^{-3/2}\,\eu^{-1/(12\sqrt\varepsilon)}\Bigr)
 \frac{x}{(\log x)^2}+K\,\frac{x}{(\log x)^3}.
\]
\end{proposition}

The proof occupies the rest of this subsection. It follows the proof of
the upper bound in \cite[Theorem 1]{PW}, with one more constraint on the
integers which are counted. For a positive integer \(n\) we write
\(n_w\) for its \(w\)-smooth part.

\emph{Reduction.} We claim that
\begin{equation}\label{eq:Xsets}
 \cX\subset\{n\le2x^{1-\sqrt\varepsilon}\}\cup\{n:\ \gcd(n,h)>1\}\cup\cX_1,
 \qquad\cX_1=\{n\in\B:\ n\le x,\ n_w>x^{\sqrt\varepsilon}\}.
\end{equation}
Let \(n\in\cX\) with \(n>2x^{1-\sqrt\varepsilon}\) and \(\gcd(n,h)=1\).
Then \(n>x_{j_0}\), so \(n\in J_j\) for some \(j<j_0\). The integer
\(n_w\) is practical, by Lemma~\ref{lem:base}. If \(n=n_w\), then
\(n_w>x^{\sqrt\varepsilon}\). If \(n>n_w\), then \(m=n/n_w\) is an element
of \(\cC_w(n_w)\) other than \(1\), so \(\sigma(n_w)+1\ge w\) by
Lemma~\ref{lem:base}, and \(m\in I_{n_w,j}\). Since \(n\in\cX\), the
integer \(n_w\) is not in \(\cS\), and the only condition of
\eqref{eq:bases} which can fail is \(n_w\le x^{\sqrt\varepsilon}\). This
proves \eqref{eq:Xsets}.

The integers \(n\le2x^{1-\sqrt\varepsilon}\) contribute
\(O(x^{1-\sqrt\varepsilon})\) to the sum of the proposition. If
\(\gcd(n,h)>1\), then \(a^\circ(n)=0\), and \(a(n)=1\) only if \(n+h\) is
a prime which divides \(h\). So these \(n\) contribute \(O(1)\). It
remains to bound the sums of \(a\) and of \(a^\circ\) over \(\cX_1\).

\emph{The sequence \(a\) on \(\cX_1\).} The \(n\le x/(\log x)^3\)
contribute at most \(x/(\log x)^3\). Let \(n\in\cX_1\) with
\(n>x/(\log x)^3\), and write \(n=mq\) with \(q=P^+(n)\). Then
\(m\in\B\) and \(P^+(m)\le q\le\theta(m)\), by \eqref{eq:criterion}. So
\(n\le m\theta(m)\), which gives \(m>x^{1/3}\) by \eqref{eq:sigma}, and
\(m_w\ge n_w/w>x^{\sqrt\varepsilon/2}\). Given \(m\), the prime \(q\)
satisfies \(q\le x/m\), and \(mq+h\) is prime if \(a(n)=1\). By
\eqref{eq:PWpairs} the number of such \(q\) is at most
\[
 K\,\frac{m|h|}{\varphi(m|h|)}\cdot\frac{x/m}{\log^2(x/m)}
 \le K\,\frac{\sigma(m)}{m}\cdot\frac{x}{m\,\log^2P^+(m)},
\]
because \(x/m\ge q\ge P^+(m)\). Now write \(m=kp\) with \(p=P^+(m)\). As
before \(k\in\B\) and \(P^+(k)\le p\le\theta(k)\), hence \(k>x^{1/7}\) and
\(k_w\ge m_w/w>x^{\sqrt\varepsilon/4}\), and
\(\sigma(m)/m\le2\sigma(k)/k\). The \(m\) with \(p=2\) are powers of
\(2\), and since \(m>x^{1/3}\) they contribute \(O(x^{2/3})\). So
\begin{equation}\label{eq:Xa}
 \sum_{n\in\cX_1}a(n)\le K\,x\sum_{p\ge3}\frac{\Sigma(p)}{p\,\log^2p}
 +O\Bigl(\frac{x}{(\log x)^3}\Bigr),\qquad
 \Sigma(p)=\sum_{\substack{k\in\B,\ P^+(k)\le p\\k>x^{1/7},\
 k_w>x^{\sqrt\varepsilon/4}}}\frac1k\cdot\frac{\sigma(k)}{k}.
\end{equation}

Let \(p\le w\). We drop the condition on \(k_w\) and apply
\eqref{eq:PWtail} with \(\alpha=1\), \(y=p\) and \(y_0=x^{1/7}\). This
gives
\[
 \Sigma(p)\ll\frac{\log p}{\log x}\exp\Bigl(-\frac{\log x}{21\log p}\Bigr).
\]
To sum over \(p\) we group the primes \(3\le p\le w\) according to the
integer \(i\ge1\) with \(i<\log p\le i+1\). By \eqref{eq:mertens} the sum
of \(1/(p\log p)\) over the primes of one group is \(\ll1/i^2\). The
factor \(\exp(-\log x/(21\log p))\) increases with \(p\). So the
contribution of each group is majorised by a constant times the integral
of \(\exp(-\log x/(21t))\,t^{-2}\) over \(i+1\le t\le i+2\), and
\[
 \sum_{3\le p\le w}\frac{1}{p\log p}
 \exp\Bigl(-\frac{\log x}{21\log p}\Bigr)
 \ll\int_0^{\log w+2}\exp\Bigl(-\frac{\log x}{21t}\Bigr)\frac{\dd t}{t^2}
 =\frac{21}{\log x}\exp\Bigl(-\frac{\log x}{21(\log w+2)}\Bigr).
\]
If \(\log x\ge\varepsilon^{-2}\), the last exponential is at most
\(\eu\cdot\eu^{-1/(21\varepsilon)}\). So the primes \(p\le w\) contribute
\(\ll\eu^{-1/(21\varepsilon)}\,x/(\log x)^2\) to \eqref{eq:Xa}.

Let \(p>w\). We write \(k=k_wk'\), where \(k_w\) is practical with
\(P^+(k_w)\le w\) and \(k_w>x^{\sqrt\varepsilon/4}\), and \(k'\) is
composed of primes in \((w,p]\). Since \(\sigma(k)/k\) is multiplicative,
\[
 \Sigma(p)\le\Bigl(\sum_{k_w}\frac{1}{k_w}\cdot\frac{\sigma(k_w)}{k_w}\Bigr)
 \prod_{w<q\le p}\Bigl(1+\frac1q+\frac{K}{q^2}\Bigr)
 \ll\sqrt\varepsilon\,\eu^{-1/(12\sqrt\varepsilon)}\cdot\frac{\log p}{\log w},
\]
by \eqref{eq:PWtail} with \(\alpha=1\), \(y=w\) and
\(y_0=x^{\sqrt\varepsilon/4}\) for the first factor, and by
\eqref{eq:mertens} for the second. Since
\(\sum_{p>w}1/(p\log p)\ll1/\log w\), the primes \(p>w\) contribute
\[
 \ll x\,\sqrt\varepsilon\,\eu^{-1/(12\sqrt\varepsilon)}\,\frac{1}{\log^2w}
 =\varepsilon^{-3/2}\,\eu^{-1/(12\sqrt\varepsilon)}\,\frac{x}{(\log x)^2}
\]
to \eqref{eq:Xa}.

\emph{The model \(a^\circ\) on \(\cX_1\).} The \(n\le x^{1/2}\) contribute
\(O(x^{1/2})\). For \(n>x^{1/2}\) we have
\(a^\circ(n)\le K(\sigma(n)/n)^3/\log x\), by \eqref{eq:Sstar}. Write
\(n=sm\) with \(s=n_w>x^{\sqrt\varepsilon}\) and \(P^-(m)>w\). Then \(s\)
is practical, and \((\sigma(n)/n)^3\le2(\sigma(s)/s)^3\) for
\(x\ge x_0(\varepsilon)\), since \(m\) has at most \(1/\varepsilon\) prime
factors, all greater than \(w\). The number of integers \(m\le x/s\) with
\(P^-(m)>w\) is at most \(K(x/s)/\log w+1\). Indeed, if \(x/s<w\), only
\(m=1\) occurs. If \(T=x/s\ge w\), we apply the fundamental lemma of
Section~\ref{sec:prelim} to the integers up to \(T\), with the set of the
primes below \(z=\min(w,T^{1/5})\), with \(g(p)=1/p\) and \(u=4\). The
remainder is at most \(z^4\le T^{4/5}\), and \(\log z\ge\tfrac15\log w\).
Hence
\[
 \sum_{n\in\cX_1}a^\circ(n)\ll x^{1/2}+\frac{1}{\log x}
 \Bigl(\frac{x}{\log w}
 \sum_{\substack{s\in\B,\ P^+(s)\le w\\s>x^{\sqrt\varepsilon}}}
 \frac1s\Bigl(\frac{\sigma(s)}{s}\Bigr)^3
 +\sum_{\substack{s\in\B,\ P^+(s)\le w\\s\le x}}
 \Bigl(\frac{\sigma(s)}{s}\Bigr)^3\Bigr).
\]
By \eqref{eq:PWtail} with \(\alpha=3\), \(y=w\) and
\(y_0=x^{\sqrt\varepsilon}\), the first sum over \(s\) is
\(\ll\sqrt\varepsilon\,\eu^{-1/(3\sqrt\varepsilon)}\). By
\eqref{eq:PWsmooth} with \(\alpha=3\), the second is
\(\ll(x/\log x)\,\eu^{-1/(3\varepsilon)}\). So
\[
 \sum_{n\in\cX_1}a^\circ(n)\ll x^{1/2}
 +\Bigl(\varepsilon^{-1/2}\,\eu^{-1/(3\sqrt\varepsilon)}
 +\eu^{-1/(3\varepsilon)}\Bigr)\frac{x}{(\log x)^2},
\]
which is smaller than the bound of the proposition. This completes the
proof of Proposition~\ref{prop:exceptional}. \qed

\subsection{Proof of Theorem~\ref{thm:main}}
Assume Hypothesis EH. Let \(0<\varepsilon\le1/100\) and
\(0<\varpi\le1\), and let \(x\) be large in terms of \(h\),
\(\varepsilon\) and \(\varpi\). By Lemma~\ref{lem:base}, every practical
\(n\le x\) outside \(\cX\) has exactly one representation \(n=sm\) with
\(s\in\cS\), \(j<j_0\), \(m\in I_{s,j}\) and \(f_s(m)=1\), and conversely
every such product is a practical number up to \(x\) outside \(\cX\). So
by \eqref{eq:SP}
\[
 S_h(x+h)-P_h(x+h)=\sum_{s\in\cS}\ \sum_{j<j_0}\ \sum_{m\in I_{s,j}}
 \bigl(a(sm)-a^\circ(sm)\bigr)f_s(m)
 +\sum_{n\in\cX}\bigl(a(n)-a^\circ(n)\bigr)+O(1).
\]
By \eqref{eq:transfersum}, Proposition~\ref{prop:parity} and
Proposition~\ref{prop:exceptional},
\begin{equation}\label{eq:final}
 \bigl|S_h(x+h)-P_h(x+h)\bigr|
 \le K\Bigl((1+\varpi)\,\varepsilon^{\kappa/2}+\frac{\varpi}{\varepsilon}
 +\eu^{-1/(21\varepsilon)}
 +\varepsilon^{-3/2}\,\eu^{-1/(12\sqrt\varepsilon)}\Bigr)
 \frac{x}{(\log x)^2}+K\,\frac{x}{(\log x)^3},
\end{equation}
where \(K\) depends only on \(h\). We take \(\varpi=\varepsilon^2\),
divide by \(x/(\log x)^2\) and let \(x\to\infty\). This gives
\[
 \limsup_{x\to\infty}\frac{|S_h(x)-P_h(x)|\,(\log x)^2}{x}
 \le K\bigl(2\varepsilon^{\kappa/2}+\varepsilon
 +\eu^{-1/(21\varepsilon)}
 +\varepsilon^{-3/2}\,\eu^{-1/(12\sqrt\varepsilon)}\bigr).
\]
The right side tends to zero with \(\varepsilon\). So
\(S_h(x)-P_h(x)=o(x/(\log x)^2)\), and the theorem follows from
\eqref{eq:PhCh}. \qed

\section{Remarks and open problems}\label{sec:remarks}

\begin{remark}[A level below one does not suffice for the method]\label{rem:level}
Let \(0<\vartheta<1\), and suppose that \eqref{eq:EH} is known only for
this one value of \(\vartheta\). Then the proof of
Theorem~\ref{thm:transfer} breaks down, and it does so in the
approximation of \(f_s\) and not only in the reference sieve. The
hypothesis now bounds the remainders only for the moduli
\(sd\le x^{\vartheta}\). This is a condition on the modulus \(sd\), and it
is not the same as a level \(X^{\vartheta}\) in the variable \(m\). On the
shell \(j=0\) we have \(sX^{\vartheta}=x^{\vartheta}s^{1-\vartheta}\),
which exceeds \(x^{\vartheta}\) for \(s>1\). In the reference sieve of
Lemma~\ref{lem:reference} one can take the level \(X^{\vartheta'}\) with
\(\vartheta'=(\vartheta-\sqrt\varepsilon)/(1-\sqrt\varepsilon)\) in place
of \(X^{1-\varpi/8}\), when \(\varepsilon\) is so small in terms of
\(\vartheta\) that \(\sqrt\varepsilon<\vartheta\) and
\(X^{\vartheta'/2}>w\) on every shell. The second condition is wanted for
\eqref{eq:Vs} at \(z=X^{\vartheta'/2}\). Then
\(sX^{\vartheta'}\le x^{\vartheta'}s^{1-\vartheta'}\le x^{\vartheta}\) for
all bases and shells, and the factor \(1+\varpi\) of \eqref{eq:transfer}
is replaced by a bounded factor, about \(2/\vartheta'-1\), in front of a
parity functional which is small. This factor tends to
\(2/\vartheta-1\) as \(\varepsilon\to0\). By itself this would do no harm.
But the functions \(V\) of Lemma~\ref{lem:rough} involve the moduli
\(sde\) with \(d\) up to \(X/Y\), and on the shell \(j=0\) these moduli
reach \(x/Y\). The mass of the majorant \(V^+\) is small only because
\(\log Y/\log X\) is small, and in the proof of
Theorem~\ref{thm:transfer} the number
\(\log Y/\log x=\delta^{3/4}+2\delta\) tends to zero with \(\varpi\). With
moduli restricted to \(x^{\vartheta}\) one would have to take
\(Y\ge x^{1-\vartheta}\), and the factor \((\log Y/\log X)^{k_r}\) in the
proof of Lemma~\ref{lem:rough}(a) could not be made small.

This is in accordance with a theorem of Ford \cite[Theorem 1]{Ford}. For
every fixed \(\nu\) with \(0<\nu<1\) he constructs sequences \((a_n)\)
whose remainders are small on average over the moduli up to \(x^{\nu}\),
with the density \(g(d)=1/d\), and for which the asymptotic formula of
Bombieri's sieve for \(\sum_{n\le x}a_n\Lambda_k(n)\) fails for every
\(k\ge1\). These are statements about general sequences. We do not know
whether the asymptotic formula for \(S_h(x)\) follows from
\eqref{eq:EH} at some fixed level \(\vartheta<1\) by other means. What is
known at a fixed level is the upper bound \((2/\vartheta)C_h\) for the
upper limit of \(S_h(x)(\log x)^2/x\) \cite[Theorem 3]{AqI}, which gives
the upper bound \(4C_h\) unconditionally, and the lower
bound \(S_h(x)\gg_hx/(\log x)^2\) of \cite[Theorem 1]{Aq}.
\end{remark}

\begin{remark}[The parity functional cannot be dropped]\label{rem:control}
Propositions~\ref{prop:parity} and~\ref{prop:exceptional} have the
following unconditional consequence. For every fixed odd \(h\),
\begin{equation}\label{eq:lambdamodel}
 \sum_{n\in\B,\ n\le x}\lambda(n)\,a^\circ(n)
 =o\Bigl(\frac{x}{(\log x)^2}\Bigr)\qquad(x\to\infty).
\end{equation}
Indeed the left side is
\(\sum_{s\in\cS}\sum_{j<j_0}\lambda(s)\,\cD_{s,j}
+\sum_{n\in\cX}\lambda(n)a^\circ(n)\), which is at most
\(\cD(x,\varepsilon)+\sum_{n\in\cX}a^\circ(n)\) in modulus, and we let
\(x\to\infty\) and then \(\varepsilon\to0\). By \eqref{eq:SP},
\eqref{eq:PhCh} and \eqref{eq:lambdamodel}, the practical numbers with an
odd number of prime factors carry half of the model,
\begin{equation}\label{eq:halfmodel}
 \sum_{\substack{n\in\B,\ n\le x\\ \lambda(n)=-1}}a^\circ(n)
 =\Bigl(\frac{C_h}{2}+o(1)\Bigr)\frac{x}{(\log x)^2}.
\end{equation}
Now consider the sequence
\[
 b(n)=a^\circ(n)\,\bigl(1+\lambda(n)\bigr)\ge0 .
\]
It has the same behaviour in arithmetic progressions as the model, at
every level below one and without any hypothesis. To see this, let
\(k\le x^{\vartheta}\) with \(\vartheta<1\), and let \(I\subset(0,x]\) be an
interval. The sum of \(b(n)-a^\circ(n)=\lambda(n)a^\circ(n)\) over the
\(n\in I\) divisible by \(k\) is a sum over the multiples \(n=k_2m\) of
\(k_2=[2,k]\), and it vanishes if \(\gcd(k_2,h)>1\). Otherwise
Lemma~\ref{lem:lambdaAP}, with \(k_2\) in place of \(k\) and with the
weight \(1/\log(k_2m+h)\), bounds it by
\(K\,\Sing_h(k_2)(x/k_2)\exp(-c\sqrt{\log(x/k_2)})\). So the analogue of
Lemma~\ref{lem:EH} holds for \(b\) in place of \(a\). On the other hand
\(b(n)=0\) whenever \(\lambda(n)=-1\). So the sum of \(b\) over the
practical numbers \(n\le x\) with \(\lambda(n)=-1\) is zero, while the
sum of the model over the same numbers is given by \eqref{eq:halfmodel}.

Two conclusions can be drawn. First, an inequality of the type
\eqref{eq:transfer} without the term \(|\cD_{s,j}|\) cannot hold for
general test functions in place of \(f_s\) if it is to be derived from
the nonnegativity of the sequence and from estimates of the kind of
Lemma~\ref{lem:EH} alone. For the test function
\(f_s(m)(1-\lambda(sm))/2\), which selects the completions \(m\) with
\(\lambda(sm)=-1\), the signed sum in the model is, up to the sign
\(-\lambda(s)\), the whole sum in the model, and the discrepancy shown by
\(b\) is of exactly this size. Second, information of this kind does not
determine how the primes counted by \(S_h(x)\) are divided between even
and odd values of \(\Omega(p-h)\). Theorem~\ref{thm:main} gives the
asymptotic formula for their total number only, and we do not obtain,
under Hypothesis EH, an asymptotic formula for the number of primes
\(p\le x\) for which \(p-h\) is practical and \(\Omega(p-h)\) is odd.
\end{remark}

\begin{remark}[A restriction to a residue class]\label{rem:residue}
Let \(h=1\). If \(n\equiv2\pmod3\), then \(n+1\) is divisible by \(3\), so
\(a(n)=0\) for all such \(n>2\). The model does not vanish on this class.
By a theorem of Weingartner \cite[Corollary 3]{WSW}, the number of
practical \(n\le x\) with \(n\equiv2\pmod3\) is asymptotic to a constant
times \(x/\log x\), and the constant is positive because the class
contains more than one practical number, for instance \(2\) and \(8\).
Since \(\Sing_1(n)\ge2C_2\) for even \(n\), the sum of \(a^\circ\) over
the practical \(n\le x\) in this class is \(\gg x/(\log x)^2\). So the
analogue of Theorem~\ref{thm:main} for the practical numbers in the class
\(2\) modulo \(3\) is false, as it must be, since \(a^\circ\) is a model
for \(a\) only on the progressions \(n\equiv0\pmod k\).

The proof does not apply to this class. By Lemma~\ref{lem:offlayers} the
function \(f_s\) is given on the squarefree \(m\), away from thin layers,
by the functions
\(\tf_r\) of the numbers \(\log p/\ell\), \(p\mid m\). These functions are
continuous, and they belong to a finite set which depends only on
\(\varepsilon\) and \(\varepsilon_1\). The indicator function of the \(m\)
with \(f_s(m)=1\) and \(sm\equiv2\pmod3\) has no description of this kind,
as the following example shows. Let \(\varepsilon=1/100\), let \(s\) be
the largest power of \(2\) with \(s\le x^{1/16}\), and consider the shell
\(J_0\), so that \(X=x/s\), \(I=I_{s,0}=(X/2,X]\) and \(\ell=\log X\). When
\(x\) is large, \(s\) is a base, since a power of \(2\) is practical,
\(P^+(s)=2\le w\), \(\gcd(s,h)=1\),
\(s\le x^{\sqrt\varepsilon}\) and \(\sigma(s)+1=2s>x^{1/16}>w\). We use the
notation of Section~\ref{sec:region}. Since
\(\tfrac{15}{16}\log x\le\ell<\tfrac{15}{16}\log x+\log2\) and
\(\sigma(s)=2s-1\), we have
\[
 \alpha=\frac{\log w}{\ell}\le\frac{4}{375},\qquad
 \Bigl|\beta-\frac{1}{15}\Bigr|\le\frac1\ell .
\]
Put \(y_1=(0.6X)^{1/20}\) and \(y_2=(0.9X)^{1/20}\). By the prime number
theorem for arithmetic progressions, when \(x\) is large there are primes
\(p_1<\cdots<p_{19}\) in the lower half of the interval \((y_1,y_2)\), and
primes \(p_{20}\equiv1\pmod3\) and \(p_{20}'\equiv2\pmod3\) in its upper
half. Put
\[
 m=p_1\cdots p_{19}\,p_{20},\qquad m'=p_1\cdots p_{19}\,p_{20}' .
\]
Both integers are squarefree with \(20\) prime factors, and
\(20\le r_{\max}\). They lie in \((0.6X,0.9X)\subset I\). Their prime
factors exceed \(w\) and
are less than \(s\), because \(y_1>x^{1/100}\) and \(y_2<x^{1/16}/2<s\)
for large \(x\). Since \(s\le\sigma(s)\), the conditions \eqref{eq:Cset}
hold with \(T=\sigma(s)\), so that \(sm\) and \(sm'\) are practical by
Lemma~\ref{lem:base}, that is, \(f_s(m)=f_s(m')=1\). Let
\(u_i=\log p_i/\ell\) for \(i\le20\) and \(u_{20}'=\log p_{20}'/\ell\) be
the coordinates of \(m\) and \(m'\).
These numbers lie in the interval \([1/20-1/\ell,1/20]\). Since
\(|\alpha-\alpha_0|\le\varepsilon_1/2\),
\(|\beta-\beta_0|\le\varepsilon_1/2\) and \(\varepsilon_1\le1/800\), we
get for large \(x\), for \(m\) and in the same way for \(m'\),
\[
 u_1-\alpha_0\ge\frac{1}{30},\qquad
 \beta_0+u_1+\cdots+u_{j-1}-u_j\ge\frac{1}{70}\quad(1\le j\le20),
\]
whereas \(2\varepsilon_1\le1/400\). So none of the conditions
\eqref{eq:layers} holds for \(m\) or for \(m'\), and both integers stay
away from the layers by a fixed amount. Their coordinates differ only in
the last one, and there by at most \(1/\ell\), which tends to zero as
\(x\to\infty\). But \(sm'\equiv2sm\pmod3\), and \(3\nmid sm\) because
\(s\) is a power of \(2\) and the primes \(p_i\) exceed \(3\). So exactly
one of \(sm\) and \(sm'\) lies in the class \(2\) modulo \(3\), and the
indicator function takes both of its values at two points, both away
from the layers, whose coordinates are arbitrarily close when \(x\) is
large.
Finitely many continuous functions on \([0,1]^{20}\) are uniformly
equicontinuous. Hence the indicator function is not given, away from the
layers \eqref{eq:layers}, by continuous functions of the coordinates from
a finite set which does not depend on \(x\), and
Lemma~\ref{lem:offlayers} has no analogue for it.
\end{remark}

\subsection*{Open problems}
\emph{A rate of convergence.} Theorem~\ref{thm:main} comes without a rate,
for three reasons. The polynomials of Section~\ref{sec:region} are supplied
by Weierstrass' theorem, with no control of their degrees and
coefficients, the constant in \eqref{eq:EH} is an unspecified function
of \(\vartheta\), and the asymptotic formula \eqref{eq:PhCh} for the
prediction is quoted without a rate. To quantify the proof, with
\(\varepsilon\) tending to
zero as \(x\to\infty\), one would have to control the degrees and the
coefficients of the approximating polynomials, for instance by an
explicit smoothing in place of the approximation step, to make the
thresholds \(x_0\) of Sections~\ref{sec:vonmangoldt}
to~\ref{sec:main} explicit, to assume a form of the Elliott--Halberstam
conjecture with an explicit dependence on \(\vartheta\), and to supply a
rate in \eqref{eq:PhCh}. The
present proof does not show that a rate would need estimates for the
completions in short intervals. Proposition~\ref{prop:parity} uses
Theorem~\ref{thm:summed}, which is uniform in \(w\), only at the two ends
of each shell, together with
\(\log x_{j+1}\ge(1-\sqrt\varepsilon)\log x\) and \(\sum_jx_j\le2x\).

\emph{Completions in short intervals.} The error term of
Corollary~\ref{cor:dyadic}(a) is independent of the relative length
\(\eta\) of the interval. A form of Theorem~\ref{thm:completions} for
short intervals, with an error term proportional to the length of the
interval, is a separate problem. For such a form one would
need \eqref{eq:sifted} for short intervals and a treatment of the terms
of Section~\ref{sec:volterra} in which \(\theta_t\) is close to \(X/t\),
or smooth weights in place of intervals. We have not attempted this.

\emph{The constants \(c_{w,T}\).} The method does not compute the
constants \(c_{w,T}\). Some lower bounds are trivial. We
have \(D_{w,T}(1)=1\), the term \(s=1\) of the left side of
\eqref{eq:summed} is equal to \(1\), and for \(w=x\) the left side of
\eqref{eq:summed} is equal to \(B(x)\), because an element of
\(\cC_w(s)\) other than \(1\) exceeds \(w\). If \(c_{w,T}\ne0\) for a
pair \((w,T)\), then the modulus of \(D_{w,T}(X)\)
reaches the order of magnitude \(X/(\log X)^{1+\kappa}\) of the
oscillating term of Theorem~\ref{thm:completions}\textup{(ii)} along an
unbounded sequence of \(X\), by
Theorem~\ref{thm:completions}\textup{(iii)}, because the modulus of the
oscillating term is then equal to \(|c_{w,T}|\,X(L/\cL)^{1+\kappa}\) for
an unbounded sequence of \(X\), with \(L=\log T\) and \(\cL=\log(TX)\),
and the error term \(O(XL/\cL^2)\) is of smaller order. We do not know
whether the factor \((\log w/\log x)^{\kappa}\) in
Theorem~\ref{thm:summed} is best possible as \(\log w/\log x\to0\). A
nonzero constant \(c_{w,T}\) for one pair would not decide this
question.

\emph{The unconditional problem.} We have no unconditional approach to
\cite[Conjecture 1.4]{AqI}. By Remark~\ref{rem:control}, an asymptotic
formula for the number of primes \(p\le x\) for which \(p-h\) is practical
and \(\Omega(p-h)\) is odd would need information which distinguishes the
sequence \(a\) from sequences such as \(b\). This is open even under
Hypothesis EH.

\emph{Twin practical numbers.} Margenstern conjectured that the number of
\(n\le x\) for which \(n\) and \(n+2\) are both practical is asymptotic to
a constant times \(x/(\log x)^2\), and Pomerance and Weingartner proved
the corresponding upper bound and a lower bound \(x/(\log x)^{9.5367}\)
(see \cite[\S1]{PW}). Weingartner \cite[Corollary 5]{W22} improved the
exponent of the lower bound to \(8.32231\), and the order of magnitude
\(x/(\log x)^2\) is proved in \cite[Theorem 2]{Aq}. Cui
\cite[Theorem 1.1]{Cui} proved Margenstern's asymptotic formula at the
shift \(2\) and determined a second term. The proof uses a zero-free
half-plane \(\Re s>7/8\) for Dirichlet \(L\)-functions. The sandwich
principle of
Section~\ref{sec:sandwich} is not tied to shifted primes. Does the
asymptotic formula for twin practical numbers follow, by the method of
this paper, from a suitable hypothesis on the distribution of the
practical numbers in arithmetic progressions to large moduli, and does
an asymptotic formula for the pairs \(n\),~\(n+h\) of practical numbers
with a fixed even \(h\ne0\) follow in the same way?

\end{document}